\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxbibnames=99,maxalphanames=4,
  giveninits=true,doi=true,url=false,eprint=true,isbn=false]{biblatex}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black,
  pdfauthor={Asbj\o rn B\ae kgaard Lauritsen},
  pdftitle={The Gell-Mann--Brueckner formula for spinless jellium in the thermodynamic limit}]{hyperref}
\DeclareFieldFormat{doi}{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareFieldFormat[article,unpublished,misc]{title}{%
  \iffieldundef{doi}{\mkbibquote{#1\isdot}}{\href{https://doi.org/\thefield{doi}}{\mkbibquote{#1\isdot}}}}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\kF}{k_{\mathrm F}}
\newcommand{\BF}{B_{\mathrm F}}
\newcommand{\QF}{Q_{\mathrm F}}
\newcommand{\lk}{\log\kF}
\newcommand{\lkp}[1]{(\log\kF)^{#1}}
\newcommand{\dm}[1]{\frac{\mathrm d^3#1}{(2\pi)^3}}
\newcommand{\dmm}[2]{\frac{\mathrm d^3#1\,\mathrm d^3#2}{(2\pi)^6}}
\newcommand{\dmi}[1]{\,\mathrm d^3#1/(2\pi)^3}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cX}{\mathcal X}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cN}{\mathcal N}
\newcommand{\cW}{\mathcal W}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}
\newcommand{\cG}{\mathcal G}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\FS}{\mathrm{FS}}
\newcommand{\ring}{\mathrm{ring}}
\newcommand{\sex}{\mathrm{2x}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vac}{\Omega}
\newcommand{\low}{\mathrm{low}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\Hil}{\mathfrak h}
\newcommand{\st}{\mathfrak s}
\newcommand{\HS}{\mathrm{HS}}

\title{The Gell-Mann--Brueckner formula for spinless jellium\\ in the thermodynamic limit}
\author{Asbj{\o}rn B{\ae}kgaard Lauritsen\thanks{CNRS \& CEREMADE, Universit\'e Paris-Dauphine, PSL.
\newline This is an AI-generated report; see the statement
on the use of artificial intelligence following the table of contents.}}
\date{AI generated report\\[2pt] 2026-12-18}

\begin{document}
\maketitle

\begin{abstract}
We consider spinless jellium in three dimensions, with kinetic energy $-\Delta$ and Coulomb repulsion
$1/|x|$, and take the thermodynamic limit before the high-density limit. We prove that the ground-state
energy per unit volume is the Fermi-sea energy plus the sum of the Bohm--Pines--Sawada ring functional
and the second-order exchange functional, up to $o(\rho)$, and we evaluate both functionals. With
$k_{\mathrm F}=(6\pi^2\rho)^{1/3}$ the result reads
\[
 \frac{e(\rho)}{\rho}=\frac{3}{5}k_{\mathrm F}^2-\frac{3k_{\mathrm F}}{4\pi}-A_1\log k_{\mathrm F}+B_{\mathrm{ring}}+B_{\mathrm{2x}}+o(1)\qquad(\rho\to\infty),
\]
with $A_1=(1-\log2)/(4\pi^2)$, $B_{\mathrm{ring}}=-0.0234831791$ and
$B_{\mathrm{2x}}=\frac{\log 2}{12}-\frac{3\zeta(3)}{8\pi^2}$. The lower bound holds with an error
$O(\rho/\log\rho)$. The proof rests on a splitting identity which separates screening (transfers of order
$k_{\mathrm F}^{1/2}$) from exchange (transfers of order $k_{\mathrm F}$), on a single fermionic completion of squares in
which a quasi-bosonic low-transfer square and a high-transfer four-form share the kinetic energy, and on a
trial state built from wave packets in momentum tiles and localized in cells larger than the screening
length. Section 2 explains the idea of the proof, its key steps and its relation to earlier
rigorous work. Appendix A states the corresponding result for any fixed number $q$ of spin states and
describes the changes in the proof; for spin $1/2$ the correlation energy per particle in Hartree units is
$\frac{1-\log2}{\pi^2}\log r_s-0.0469203+o(1)$.
\end{abstract}


\tableofcontents

\section*{AI statement}
This report is AI-generated. The mathematical arguments and the text were produced by two large
language models, and no part of the argument has been checked line by line by a human. All statements should be
read as unrefereed and unverified.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Human contributor.} Asbj{\o}rn B{\ae}kgaard Lauritsen posed the problem (spinless jellium at fixed
coupling, with the thermodynamic limit taken before the high-density limit), chose the form of the result, the
notation and the structure of the report, asked for the comparison with the literature and for the extension to
several spin states, and directed the revisions. He did not verify the proofs.
\item \emph{ChatGPT 6.3 Astra} (OpenAI) produced the mathematical notes on which the argument is based: the original
derivation, detailed proofs of four steps that were left open as hypotheses in an earlier, conditional version of
this report, a review of that version, whose corrections are incorporated here, and a derivation for $q$ spin
states on which Appendix~\ref{app:spin} is based.
\item \emph{Claude Opus 5.5} (Anthropic) wrote this report from these notes. It rewrote all proofs in their present
form, wrote the overview in Section~\ref{sec:overview} and Appendix~\ref{app:spin}, searched the literature, and
checked the numerical constants and several finite-dimensional operator identities by computer. These checks are
not part of the argument.
\item References marked ``(not read in full)'' were cited on the basis of their abstracts only. All DOIs were
resolved against Crossref.
\end{itemize}

\section*{Acknowledgment}
This work has benefited from French State support managed by ANR under the France 2030 program through the MaQuI
CNRS Risky and High-Impact Research program (RI)$^2$ (grant agreement ANR-24-RRII-0001).

\section{Introduction and main results}\label{sec:intro}

\subsection{Background}
Jellium is the simplest model of a metal: electrons with Coulomb repulsion in a uniform neutralizing
background. At high density the kinetic energy dominates and the ground state is close to the filled
Fermi sea. The Fermi sea gives the kinetic and exchange energies; everything beyond it is the
correlation energy. Perturbation theory in the Coulomb interaction diverges logarithmically at small
momentum transfers, and the divergence is removed only by resumming the ring diagrams, which describe
screening and plasma oscillations \cite{BohmPines1953,GellMannBrueckner1957,SawadaBruecknerFukudaBrout1957}.
The outcome is the Gell-Mann--Brueckner formula: the correlation energy per particle is
$A\log r_s+C+o(1)$ as the Wigner--Seitz radius $r_s\to0$. The coefficient $A$ comes from the ring sum
alone. The constant $C$ has two parts, the finite part of the ring sum and the second-order exchange
term, which was evaluated in closed form by Onsager, Mittag and Stephen \cite{OnsagerMittagStephen1966}.

Mathematically, the thermodynamic limit of jellium exists by the work of Lieb and Narnhofer
\cite{LiebNarnhofer1975}. At high density, the kinetic energy of the Fermi sea and the exchange energy, the
first two terms of the expansion, were justified by Graf and Solovej \cite{GrafSolovej1994}, building on a
correlation estimate of Bach \cite{Bach1992}; their bounds on the correlation energy are far from its true
size $\rho\log\rho$. The correlation energy became accessible through approximate bosonization of
particle--hole pairs. In the mean-field scaling, where $N$ fermions live on a fixed torus and the
interaction carries a factor $N^{-1/3}$ relative to the kinetic energy, this was developed for regular
potentials by Hainzl, Porta and Rexze \cite{HainzlPortaRexze2020} at second order and by Benedikter, Nam,
Porta, Schlein and Seiringer
\cite{BenedikterNamPortaSchleinSeiringer2020,BenedikterNamPortaSchleinSeiringer2021,BenedikterPortaSchleinSeiringer2023}
for the full random-phase energy. Christiansen, Hainzl and Nam extended it to singular potentials
\cite{ChristiansenHainzlNam2022,ChristiansenHainzlNam2023a} and proved the analogue of the
Gell-Mann--Brueckner formula for the Coulomb potential in that scaling: an upper bound
\cite{ChristiansenHainzlNam2023b} and a lower bound \cite{ChristiansenHainzlNam2027}. With the thermodynamic
limit taken first, Benedikter, Lill, Porta and Schlein proved the random-phase upper bound for a weakly
interacting dense Fermi gas with a smooth potential whose Fourier transform has compact support
\cite{BenedikterLillPortaSchlein2026}. For jellium itself, with fixed coupling and the thermodynamic limit
taken first, the mean-field results reduce to the formula only formally, as stated in
\cite{ChristiansenHainzlNam2027}. Here we prove it for spinless jellium; Appendix~\ref{app:spin} extends the result to any fixed number of
spin states. Section~\ref{sec:novelty} compares
the methods in detail.

\subsection{The model}
Throughout, the coupling constant is fixed to one and $\Lambda^*=(2\pi/L)\Z^3$.

\begin{definition}[Periodic spinless jellium]\label{def:model}
Let $L>0$ and $\Lambda_L=[0,L)^3$ with periodic boundary conditions. Put
\begin{equation}\label{eq:v}
 v(k)=\frac{4\pi}{|k|^2}\quad(k\ne0),\qquad v(0)=0,\qquad
 V_L(x)=\frac1{L^3}\sum_{k\in\Lambda^*}v(k)e^{ik\cdot x}.
\end{equation}
$V_L$ is the periodic Coulomb potential; omitting the zero mode accounts for the neutralizing background.
On the antisymmetric subspace $\bigwedge^N L^2(\Lambda_L)$ let
\begin{equation}\label{eq:H}
 H_{N,L}=\sum_{j=1}^N(-\Delta_{x_j})+\sum_{1\le j<l\le N}V_L(x_j-x_l),
 \qquad E_{N,L}=\inf\sigma(H_{N,L}),
\end{equation}
defined as the Friedrichs extension of the quadratic form on finite linear combinations of Slater
determinants of plane waves, which we denote by $\cD_N$. (The Coulomb potential is form bounded with
respect to $-\Delta$ with relative bound zero, so the form is closable and bounded below.)
\end{definition}

\begin{definition}[Fermi ball, density and energies]\label{def:FS}
Fix $\kF>0$ and let $\rho=\kF^3/(6\pi^2)$. For $L>0$ the \emph{Fermi ball} is
\[
 \BF=\{p\in\Lambda^*:\ |p|\le\kF\},\qquad N=N_L=\#\BF,
\]
and $\Phi$ denotes the Slater determinant of the plane waves with momenta in $\BF$, with energy
$E_{\FS}=\av{\Phi,H_{N,L}\Phi}$. Then $N_L/L^3\to\rho$ as $L\to\infty$. The ground-state energy per unit
volume in the thermodynamic limit,
\[
 e(\rho)=\lim_{L\to\infty}\frac{E_{N_L,L}}{L^3},
\]
exists and depends only on $\rho$ \cite{LiebNarnhofer1975}. All estimates below are proved for the upper
and the lower limit separately, so this fact is used only to speak of a single function $e(\rho)$.
\end{definition}

The Fermi-sea energy per unit volume has the limit (Lemma~\ref{lem:EFS})
\begin{equation}\label{eq:eFS}
 e_{\FS}(\rho)=\lim_{L\to\infty}\frac{E_{\FS}}{L^3}=\rho\Big(\frac35\kF^2-\frac{3\kF}{4\pi}\Big).
\end{equation}

\subsection{The two correlation functionals}
\begin{definition}[Ring and exchange functionals]\label{def:functionals}
For $k\in\R^3\setminus\{0\}$ let
\[
 \cL_k=\{p\in\R^3:\ |p-k|\le\kF<|p|\},\qquad \lambda_{k,p}=\tfrac12\big(|p|^2-|p-k|^2\big)>0
 \quad(p\in\cL_k).
\]
For $t>0$ and $f(z)=\log(1+z)-z$ define
\begin{align}
 \QF(k,t)&=v(k)\int_{\cL_k}\frac{\lambda_{k,p}}{\lambda_{k,p}^2+t^2}\dm p,\label{eq:resp}\\
 e_{\ring}&=\frac1\pi\int_{\R^3}\dm k\int_0^\infty f\big(\QF(k,t)\big)\dd t,\label{eq:ring}\\
 e_{\sex}&=\frac14\int_{\R^3}\dm k\iint_{\cL_k\times\cL_k}
   \frac{v(k)\,v(p+q-k)}{\lambda_{k,p}+\lambda_{k,q}}\dmm pq.\label{eq:exchange}
\end{align}
For a nonnegative multiplier $m$ we write $e_{\ring}[m]$, $e_{\sex}[m]$ for the same expressions with $v$
replaced by $m$ (in $\QF$ and in both factors of \eqref{eq:exchange}).
\end{definition}

These are the thermodynamic-limit versions of the functionals $E_{\mathrm{corr,bos}}$ and
$E_{\mathrm{corr,ex}}$ of Christiansen, Hainzl and Nam \cite{ChristiansenHainzlNam2023b,ChristiansenHainzlNam2027}.
Expanding $f(z)=-z^2/2+O(z^3)$ and using $\frac1\pi\int_0^\infty\frac{ab}{(a^2+t^2)(b^2+t^2)}\dd t=\frac1{2(a+b)}$,
the quadratic part of $e_{\ring}$ is the direct second-order energy
$-\frac14\int v(k)^2\iint(\lambda_{k,p}+\lambda_{k,q})^{-1}$, and $e_{\sex}$ is the second-order exchange
energy. The logarithm in $f$ resums the ring diagrams.

\subsection{Main results}
Throughout, $C$ denotes absolute constants, which may change from line to line.

\begin{theorem}[Gell-Mann--Brueckner formula]\label{thm:GMB}
As $\rho\to\infty$,
\begin{equation}\label{eq:GMBfunctional}
 e(\rho)=e_{\FS}(\rho)+e_{\ring}+e_{\sex}+o(\rho).
\end{equation}
More precisely, $e(\rho)-e_{\FS}(\rho)-e_{\ring}-e_{\sex}\ge-C\kF^3/\log\kF$ for $\kF\ge C$. Consequently
\begin{equation}\label{eq:GMB}
 \frac{e(\rho)}{\rho}=\frac35\kF^2-\frac{3\kF}{4\pi}-A_1\log\kF+B_{\ring}+B_{\sex}+o(1),
\end{equation}
with the constants of Theorem~\ref{thm:functionals}.
\end{theorem}

\begin{theorem}[Evaluation of the functionals]\label{thm:functionals}
The integrals \eqref{eq:ring} and \eqref{eq:exchange} converge absolutely, and as $\kF\to\infty$
\begin{align*}
 \frac{e_{\ring}}{\rho}&=-A_1\log\kF+B_{\ring}+o(1),\qquad A_1=\frac{1-\log 2}{4\pi^2},\\
 B_{\ring}&=-A_1\log(4\pi)+\frac3{4\pi^3}\int_0^\infty F^2\Big(\log F-\frac12\Big)\dd u-\frac{3J}{2\pi^3},\\
 \frac{e_{\sex}}{\rho}&=B_{\sex}=\frac{\log2}{12}-\frac{3\zeta(3)}{8\pi^2}\qquad\text{(exactly, for every $\kF>0$).}
\end{align*}
Here $F(u)=1-u\arctan(1/u)$ and $J$ is the absolutely convergent double integral \eqref{eq:Cstar}
of the imaginary-frequency Lindhard function. Numerically
$A_1=0.0077726727$, $B_{\ring}=-0.0234831791$, $B_{\sex}=0.0120895795$.
\end{theorem}

\begin{theorem}[Splitting of momentum transfers]\label{thm:split}
For $0<Q\le\kF$ put $v_{>Q}=v\one_{\{|k|>Q\}}$. Then
\begin{equation}\label{eq:split}
\begin{split}
 e_{\ring}+e_{\sex}
 ={}&e_{\ring}[v\one_{\{|k|\le Q\}}]\\
 &-\frac18\int\dm k\iint_{\cL_k\times\cL_k}
 \frac{\big|v_{>Q}(k)-v_{>Q}(p+q-k)\big|^2}{\lambda_{k,p}+\lambda_{k,q}}\dmm pq
 +O\big(\kF^4Q^{-2}+\kF^2Q\big),
\end{split}
\end{equation}
where the implied constant is absolute. In particular the error is $o(\kF^3)$ whenever $Q/\kF^{1/2}\to\infty$ and
$Q/\kF\to0$.
\end{theorem}

The integral in \eqref{eq:split} is the second-order energy computed with the \emph{antisymmetrized}
matrix element of the interaction restricted to transfers above $Q$. Thus, up to $o(\kF^3)$, the
correlation functional is the full random-phase energy of the transfers below $Q$ plus ordinary
second-order perturbation theory, direct and exchange, above $Q$. This identity organizes the whole proof.

\begin{corollary}[Other variables]\label{cor:units}
As $\rho\to\infty$,
\[
 e(\rho)-e_{\FS}(\rho)=\rho\Big[-\frac{A_1}3\log\rho+B_{\ring}+B_{\sex}-\frac{A_1}{3}\log(6\pi^2)\Big]+o(\rho),
\]
with $-A_1/3=-0.0025908909$ and constant $-0.0219675935$. In Hartree units
(Remark~\ref{rem:hartree}) the correlation energy per particle of the fully polarized electron gas is
$\frac{1-\log2}{2\pi^2}\log r_s+\eps_0+o(1)$ with $\eps_0=-0.0499166873+0.0241791589=-0.0257375283$.
\end{corollary}

The first term of $\eps_0$ is the ring constant and agrees with the value $-0.0499167$ for the fully
polarized gas in \cite[Table~I]{LoosGill2011}; the second is twice $B_{\sex}$, i.e.\ the
Onsager--Mittag--Stephen value $\frac{\log2}6-\frac{3\zeta(3)}{4\pi^2}$ in Hartree units.

\subsection{Organization and conventions}
Section~\ref{sec:overview} explains the idea of the proof, the steps of both bounds, the key insights and
the relation to earlier rigorous work. Section~\ref{sec:functionals} proves
Theorem~\ref{thm:functionals} and Section~\ref{sec:split} Theorem~\ref{thm:split}. Section~\ref{sec:sq}
sets up the particle--hole formalism and the kinetic field estimates. Sections~\ref{sec:lower1}
and~\ref{sec:lower2} prove the lower bound, with the two fermionic corrections to the bosonic square
estimated in Section~\ref{sec:fermcorr}. Sections~\ref{sec:cells}, \ref{sec:H3} and~\ref{sec:trial} prove
the upper bound, and Section~\ref{sec:conclusion} combines the bounds. Appendix~\ref{app:spin} treats several spin
states.

All limits in $L$ are taken at fixed $\kF$ (and fixed auxiliary parameters), and only then $\kF\to\infty$.
Statements of the form ``for $L\ge L_0(\kF)$'' allow $L_0$ to depend on $\kF$ and on the auxiliary
parameters. Logarithms are natural, and powers of $\lk$ are written $\lkp{n}$. Lebesgue measure of a set
$S\subset\R^3$ is written $|S|$; all momentum integrals carry the measure $\mathrm d^3k/(2\pi)^3$, which is
the limit of $L^{-3}$ times counting measure on $\Lambda^*$.
\section{Overview of the proof and key insights}\label{sec:overview}

\subsection{The idea of the proof}\label{sec:idea}
This subsection explains, at a heuristic level, where the two functionals come from, what makes a proof
difficult, and how the argument deals with the difficulties. The later subsections list the steps of both
bounds, collect the key insights and compare with earlier work.

\paragraph{Particle--hole pairs and the logarithm.}
All momenta in $\BF$ are occupied in the Fermi sea, so the interaction can act on $\Phi$ only by moving a
fermion from $h\in\BF$ to $p=h+k\notin\BF$. This creates a particle--hole pair of transfer $k$, with $p\in\cL_k$
and excitation energy $|p|^2-|p-k|^2=2\lambda_{k,p}$. The interaction creates two pairs, of transfers $k$ and
$-k$, with matrix element $v(k)/L^3$, and the corresponding direct second-order energy per unit volume is
$-\frac14\int v(k)^2\iint(\lambda_{k,p}+\lambda_{k,q})^{-1}$, the quadratic part of $e_{\ring}$. For
$|k|\ll\kF$ the lune $\cL_k$ is a shell of thickness about $|k|\cos\theta$ over the half of the Fermi sphere on
which the angle $\theta$ between $p$ and $k$ is acute, and there $\lambda_{k,p}\approx\kF|k|\cos\theta$. Hence,
for functions $g$,
\[
 \int_{\cL_k}g(\lambda_{k,p})\dm p\approx\frac{\kF^2|k|}{4\pi^2}\int_0^1c\,g(\kF|k|c)\,\mathrm dc .
\]
For $g(\lambda)=1/\lambda$ this gives $\QF(k,0)\approx\kF/(\pi|k|^2)$, the small-$k$ behaviour of
Lemma~\ref{lem:lindhard}. Applied twice, with $\int_0^1\!\int_0^1cc'(c+c')^{-1}\mathrm dc\,\mathrm dc'=\frac23(1-\log2)$, it
gives
\[
 -\frac14v(k)^2\iint_{\cL_k\times\cL_k}\frac{1}{\lambda_{k,p}+\lambda_{k,q}}\dmm pq\approx-\frac{(1-\log2)\kF^3}{6\pi^2|k|^3}.
\]
In polar coordinates $\mathrm d^3k/(2\pi)^3=|k|^2\mathrm d|k|/(2\pi^2)$, so every dyadic shell $s<|k|\le2s$ with
$s\ll\kF$ contributes the same amount $-(1-\log2)\kF^3\log2/(12\pi^4)$: second-order perturbation theory diverges
logarithmically at small transfers. Screening (next paragraph) cuts the divergence off at the Thomas--Fermi
momentum $k_s=(\kF/\pi)^{1/2}$, where $\QF(k,0)\approx1$, and the geometry of the Fermi ball cuts the integral
off at $|k|\approx\kF$. Since $\log(\kF/k_s)=\frac12\log\kF+O(1)$, the correlation energy is
\[
 -\frac{(1-\log2)\kF^3}{24\pi^4}\log\kF+O(\kF^3)=-\rho A_1\log\kF+O(\rho),
\]
in agreement with Theorem~\ref{thm:functionals}. Thus perturbation theory fixes the coefficient of $\log\rho$
once the scale $k_s\propto\kF^{1/2}$ of the cutoff is known, whereas the constant $B_{\ring}$ depends on how the
divergence is cured.

\paragraph{The ring sum as a bosonic ground-state energy.}
At small transfers the pairs behave like bosons. The operator $b_{k,p}=a^*_{p-k}a_p$, which annihilates the
pair $(p,p-k)$, satisfies $[b_{k,p},b^*_{k,q}]=\delta_{pq}(1-f^*_pf_p-f^*_{p-k}f_{p-k})$. This differs from the
canonical value $\delta_{pq}$ only by the occupation numbers of the two endpoints, which are small when the
excitations are spread over many modes. The kinetic energy acts on a pair as multiplication by $2\lambda_{k,p}$,
and the interaction is $\sum_k\alpha_k\rho_k\rho_{-k}$ with $\alpha_k=v(k)/(2L^3)$, where the density
$\rho_{-k}$ contains the pair operators $b_{k,p}+b^*_{-k,-p}$. If the $b_{k,p}$ are replaced by exact bosons
and the rest of $\rho_{-k}$ is dropped, the Hamiltonian becomes a sum of independent quadratic Hamiltonians,
one for each pair of transfers $\pm k$, built from the diagonal matrix $h=\mathrm{diag}(2\lambda_{k,p})$ on
$\ell^2(\cL_k)$ and a rank-one coupling of strength $\alpha_k$. Their ground-state energy minus their vacuum
expectation is $\sum_k\frac1{2\pi}\int_0^\infty f\big(4\alpha_k\sum_ph_p/(h_p^2+t^2)\big)\dd t$
(Lemmas~\ref{lem:square} and~\ref{lem:tracef}). In the thermodynamic limit, with $h_p=2\lambda_{k,p}$ and $t=2s$, the argument of $f$ becomes $\QF(k,s)$, and the sum
over $k$ becomes $L^3e_{\ring}$.

This explains the ring functional. $\QF(k,s)$ is the density response of the free Fermi gas at imaginary
frequency $s$, $f(\QF)=\log(1+\QF)-\QF$ sums the ring diagrams of all orders, and its quadratic part
$-\QF^2/2$ is second-order perturbation theory. For $|k|\gg k_s$ we have $\QF\ll1$ and the two agree. For
$|k|\lesssim k_s$ we have $\QF\gtrsim1$, and $|f(\QF)|$ grows only linearly in $\QF$; since
$\int_0^\infty\QF(k,s)\dd s\le C\kF^2/|k|$ is integrable at $k=0$, the energy is finite. This is the screening
of the Coulomb interaction by the collective plasma modes.

\paragraph{Exchange.}
Fermionic antisymmetry adds a second process, which the bosonic picture does not see. Two pairs that are
created together, with particles $a,b$ and holes $i,j$, can be read as $(a,i),(b,j)$ or as $(a,j),(b,i)$,
with transfers $a-i$ and $a-j$. The amplitude to create them is therefore the antisymmetrized matrix element
$[v(a-i)-v(a-j)]/L^3$ (Lemma~\ref{lem:fourform}), and second-order perturbation theory with this amplitude gives
the direct energy plus the exchange energy \eqref{eq:exchange}. The exchange matrix element $v(p+q-k)$ is
typically of order $\kF^{-2}$, so the exchange energy has no infrared divergence. It is of order $\rho$, comes
from transfers $|k|\approx\kF$, and the part in which one of the two transfers $k$, $p+q-k$ is at most $Q$
is at most $3\kF^2Q/(4\pi^4)$ (Section~\ref{sec:split}).

\paragraph{What makes a proof difficult.}
\begin{enumerate}[leftmargin=1.5em,label=(\arabic*)]
\item Both regimes contribute at order $\rho$. The constant $B_{\ring}$ is decided at $|k|\lesssim k_s$, where
the problem is not perturbative and the bosonic description is needed, and $B_{\sex}$ at $|k|\approx\kF$, where
the pairs are not bosons.
\item The thermodynamic limit is taken first. Every error must be bounded by $L^3$ times a function of $\kF$
that is $o(\kF^3)$. The number of excitations of a low-energy state is itself of order $L^3$, so errors
controlled by powers of the number of excitations, as in a fixed box, are of no use.
\item The Coulomb potential is long range. At fixed $\kF$ the transfers reach down to $2\pi/L\to0$, where $v$
is singular, and only screening, which is a property of the state, makes the energy finite.
\end{enumerate}
There is no small coupling constant. The small parameter is $k_s/\kF\simeq\kF^{-1/2}$: at transfers
$|k|\simeq k_s$ the excitations of a low-energy state are spread over about $L^3\kF^{5/2}$ pair modes, so the
corrections to the canonical commutation relations are of relative size $\kF^{-1/2}$ up to logarithms
(insight~4 in Section~\ref{sec:insights}).

\paragraph{The strategy.}
The argument separates the two regimes at a transfer $Q$ with $k_s\ll Q\ll\kF$, a power of $\lk$ above
$\kF^{1/2}$. By Theorem~\ref{thm:split}, up to $o(\rho)$, the correlation energy is the random-phase energy of
the transfers below $Q$ plus ordinary second-order perturbation theory, with the antisymmetrized amplitude,
above $Q$. Each part is treated by the method that suits it. Below $Q$ exchange is negligible, and the pairs
are treated as quasi-bosons. Above $Q$ screening is negligible, since $\QF(k,0)\lesssim\kF/Q^2\ll1$, and
second-order perturbation theory is implemented with fermionic operators, so that exchange comes out
automatically.

\paragraph{Lower bound: completing squares.}
The lower bound is an operator inequality valid for all states. It rests on
\[
 0\le\sum_it_i\norm{(f_i+Z_i)\Psi}^2=\sum_it_in_i+2\,\mathrm{Re}\sum_it_i\av{f_i\Psi,Z_i\Psi}+\sum_it_i\norm{Z_i\Psi}^2,
\]
where $f_i$ annihilates the excitation $i$, $t_i$ is its kinetic energy and $n_i=\norm{f_i\Psi}^2$. If the $Z_i$
are chosen so that the cross terms reproduce the interaction, this bounds kinetic plus interaction energy from
below by $-\sum_it_i\norm{Z_i\Psi}^2$. Normal ordering splits the last sum into a number, which is the energy,
and terms that vanish on the Fermi sea, which are errors.

For the high transfers, the four-creation operator $A^*$ creates two particles and two holes with amplitude
$A_{abij}$ and energy denominator $t_a+t_b+t_i+t_j$. The denominator can be distributed over the four legs:
with $X_{abij}=A_{abij}/(t_a+t_b+t_i+t_j)$ one has $A^*=\sum_it_if_i^*L(\iota_iX)$, where $L(\iota_iX)$ creates the
other three legs (Lemma~\ref{lem:exterior}). With $Z_i=L(\iota_iX)$ the number is
$C_0=\sum|A_{abij}|^2/(t_a+t_b+t_i+t_j)$, and $-C_0$ is the second-order energy with the antisymmetrized
amplitude. For the low transfers the same principle in bosonic form, with $Z_i$ built from the matrices of the
bosonic ground state, writes the quadratic Hamiltonian as its ground-state energy plus a sum of squares. This
is the operator version of the diagonalization by a Bogoliubov transformation (Lemma~\ref{lem:square}). Both
squares need the kinetic energy, and the proof completes them jointly, so that it is used once.

The errors are the contractions of the high-transfer operators, the deviations of the pair commutators from
their canonical values, and the cross terms between the two families. All are normal ordered and are bounded in
terms of the kinetic energy and the number of excitations. A priori bounds on these two quantities for states of
energy at most $E_{\FS}$, obtained from the high-transfer square alone, make the errors $o(L^3\kF^3)$. Nothing
about the ground state is used beyond its energy.

\paragraph{Upper bound: a dressed and localized Fermi sea.}
The trial state is the Fermi sea dressed in two ways. For the low transfers it contains a fermionic realization
of the bosonic ground state. For the high transfers it contains the first-order correction
$Z=-D^{-1}W^>\Psi_0$ of perturbation theory, where $W^>$ creates four excitations at transfers above $Q$ and $D$ is
their kinetic energy. The identity
$\av{Z,DZ}+2\,\mathrm{Re}\av{Z,W^>\Psi_0}=-\av{W^>\Psi_0,D^{-1}W^>\Psi_0}$ shows that this correction lowers the
energy by the second-order amount.

The main difficulty is the first part. A bosonic state realized by fermion pairs has an energy that differs from
the bosonic one by exchange terms, which grow like the square of the number of pairs and are suppressed only by
the overlaps of the pair modes. Globally the number of pairs is of order $L^3$, and these errors would be of
order $L^6$. The trial state is therefore localized. The excitation modes are tiled in momentum space by cubes of
side $\Delta\simeq\kF^{1/2}\lkp{-4}$, and in each tile a discrete Fourier transform yields wave packets localized
in position on the scale $1/\Delta$. The packets are grouped into cells, and each cell carries a state with at
most $\lkp{32}$ pairs, built from collective pair modes of operator norm at most $\kF^{-1/4}$. The Gram matrix of
this fermionic realization differs from the identity by $O(\kF^{-1/2})$ up to powers of $\lk$
(Lemma~\ref{lem:gram}), so the exchange errors in a cell are small compared with its energy. The cells carry
translated copies of one state, and the trial state is their product. Its energy is the sum of the cell energies
plus interactions between cells, which involve only one-body density matrices. The cells are larger than the
screening length $1/k_s$ by a power of $\lk$, and by translation covariance the Coulomb energy between cells is
that of the density at wave numbers $|q|\ge\Delta/\Theta$, where $v(q)\le C\lkp{20}/\kF$. The high-transfer
correction is attached in each cell separately. Momentum conservation becomes approximate locality in the
packet labels, so this loses only a fraction $O(\log\Theta/\Theta)$ of the second-order energy.

\paragraph{How the two bounds meet.}
The lower bound gives $e_{\ring}+e_{\sex}-C\kF^3/\lk$ for the energy per unit volume above $e_{\FS}$, with the rate
coming from the small loss of kinetic energy in the joint square (Theorem~\ref{thm:lower}). The upper bound
gives $e_{\ring}+e_{\sex}+C(\vartheta+R^{-3})\kF^3+o(\kF^3)$, where $\vartheta$ and $R$ are cutoffs of the trial
state near the Fermi surface and at large momenta (Theorem~\ref{thm:upper}). Taking $\kF\to\infty$ first and then
$\vartheta\to0$ and $R\to\infty$ closes the gap. In both bounds the energy appears as the random-phase energy of the
transfers below $Q$ plus the second-order energy with antisymmetrized amplitude above $Q$, and
Theorem~\ref{thm:split} identifies the sum with $e_{\ring}+e_{\sex}$. The results combine as follows:
\begin{itemize}[leftmargin=1.5em]
\item Theorem~\ref{thm:GMB} follows from Theorems~\ref{thm:lower}, \ref{thm:upper} and \ref{thm:functionals}
and Lemma~\ref{lem:EFS};
\item Theorem~\ref{thm:lower} follows from Propositions~\ref{prop:reduction}, \ref{prop:contraction},
\ref{prop:apriori}, \ref{prop:joint}, \ref{prop:bos}, \ref{prop:mix} and \ref{prop:trace}, Lemma~\ref{lem:C0} and
Theorem~\ref{thm:split};
\item Theorem~\ref{thm:upper} follows from Propositions~\ref{prop:H3}, \ref{prop:attach}, \ref{prop:product} and
\ref{prop:H4}, Lemma~\ref{lem:mass} and Theorem~\ref{thm:split}.
\end{itemize}

\subsection{Three scales of momentum transfer}\label{sec:scales}
For $|k|\ll\kF$ the response \eqref{eq:resp} is $\QF(k,0)\simeq\kF/(\pi|k|^2)$ (Lemma~\ref{lem:lindhard}),
so it is of order one at the Thomas--Fermi screening momentum $k_s=(\kF/\pi)^{1/2}$. The three regimes of
transfers contribute as follows.
\begin{itemize}[leftmargin=1.5em]
\item $|k|\lesssim k_s$ (\emph{collective regime}). The response is large, plasma oscillations dominate,
and only the full logarithm $f(\QF)$ is finite. Since $|f(z)|\le z$, this region contributes
$O(\kF^2k_s^2)=O(\kF^3)$, i.e.\ order $\rho$: it enters the constant $B_{\ring}$.
\item $k_s\ll|k|\ll\kF$ (\emph{perturbative regime}). Here $f(\QF)\simeq-\QF^2/2$; each dyadic shell of
transfers contributes the same amount $\simeq\kF^3$, which produces $\log(\kF/k_s)=\frac12\log\kF+O(1)$
and hence the coefficient $A_1$.
\item $|k|\sim\kF$ (\emph{exchange regime}). Second-order perturbation theory is still valid, but the
exchange matrix element $v(p+q-k)$ is now comparable to the direct one $v(k)$. For $|k|\ll\kF$ the
exchange term is smaller by a factor $|k|/\kF$.
\end{itemize}
A cutoff $Q$ with $k_s\ll Q\ll\kF$ therefore separates the two phenomena that make the constant term hard:
screening (nonlinear, bosonic, $|k|\lesssim k_s$) and exchange (fermionic, $|k|\sim\kF$).
Theorem~\ref{thm:split} makes this precise with error $O(\kF^4/Q^2+\kF^2Q)$. The lower bound uses
$Q=\kF^{1/2}\lkp3$ and the upper bound $Q=\kF^{1/2}\lkp{1000}$.

\subsection{Steps of the lower bound}\label{sec:strategyLower}
The lower bound is an operator inequality obtained in four steps. Write $T$ for the kinetic energy of the
excitations (particles outside and holes inside $\BF$), weighted by $t_i=e_i+1$ (Section~\ref{sec:sq}).
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Reduction} (Proposition~\ref{prop:reduction}). After normal ordering with respect to the Fermi
sea, all parts of the interaction except two are bounded by a small multiple of $T$ plus $o(L^3\kF^3)$: the
density--density energy $W_{\low}$ of transfers $|k|\le Q$, and the four-creation operator $A^*$ of
transfers above $Q$ with its adjoint. The short-range part of the Coulomb potential is handled by
positivity, the intermediate part by kinetic field estimates (Lemma~\ref{lem:fields}).
\item \emph{High transfers} (Section~\ref{sec:high}). The four-creation operator is written as
$A^*=\sum_it_if_i^*A_i^*$ with $A_i^*$ exterior multiplication by a three-form. Completing the square gives
$T+\av{A^*+A}\ge-C_0-\cE$, where $C_0$ is exactly the second-order energy with the antisymmetrized matrix
element, and $\cE$ is a contraction remainder, which is $o(T)$ (Proposition~\ref{prop:contraction}).
Together with the reduction this gives a priori bounds on all states of energy at most $E_{\FS}$.
\item \emph{Joint square} (Section~\ref{sec:lower2}). For transfers $|k|\le Q$ we use the matrix square of
Christiansen, Hainzl and Nam \cite{ChristiansenHainzlNam2027}, in a version including the residual density
of inactive pairs and holding as an exact operator identity (Lemma~\ref{lem:square}). We complete a
\emph{single} square $\sum_i\st t_i\norm{(f_i+Z_i)\Psi}^2\ge0$ with
$Z_i=\eps_id_i/(\st t_i)+\st^{-1}A_i^*$, so that the kinetic energy is used once for both families of
excitations. The bosonic value of $\sum_i\eps_i\{d_i^*,d_i\}$ gives the random-phase trace
$\sum_k\tr(h_kX_k)$, which converges to $e_{\ring}[v\one_{|k|\le Q}]$ (Proposition~\ref{prop:trace}).
\item \emph{Fermionic corrections} (Section~\ref{sec:fermcorr}). The deviation $\mathrm{Err}_1$ of
$\{d_i^*,d_i\}$ from its bosonic value and the mixed anticommutator $\mathrm{Err}_2=\sum_i\eps_i\av{\{d_i^*,A_i^*\}}$
are $O(L^3\kF^{5/2}\lkp{152})$ and $O(L^3\kF^{11/4}\lkp{84})$ (Propositions~\ref{prop:bos} and~\ref{prop:mix}).
\end{enumerate}

\subsection{Steps of the upper bound}\label{sec:strategyUpper}
A global quasi-bosonic Bogoliubov transformation of the Fermi sea produces errors proportional to the
number of excitations, which is extensive; the trial state is therefore built from localized pieces.
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Cells} (Section~\ref{sec:cells}). Momentum space is tiled by cubes of side
$\Delta\simeq\kF^{1/2}\lkp{-4}$; within each tile a discrete Fourier transform gives wave packets
localized in position on the scale $2\pi/\Delta$. Packets with labels in a cube of side $\Theta\simeq\lkp6$
form a cell, a region of size $\simeq\lkp{10}\kF^{-1/2}$, much larger than the screening length.
\item \emph{Low transfers} (Section~\ref{sec:H3}). In each cell one places a fermionic realization of the
Gaussian ground state of the bosonized low-transfer Hamiltonian, with at most $\lkp{32}$ pairs.
Distinct cells carry translated copies.
\item \emph{High transfers} (Proposition~\ref{prop:attach}). In each cell the second-order correction
$Z=A_C\wedge B_0$, $A_C=-(D^+)^{-1}W^>_C$, is added.
\item \emph{Between cells} (Proposition~\ref{prop:product}). In the product state only two-point functions
connect different cells.
\item \emph{Concentration} (Proposition~\ref{prop:H4}). Projecting the high-transfer four-form onto cells
loses only $o(L^3\kF^3)$ of its weight.
\end{enumerate}

\subsection{Key insights}\label{sec:insights}
We collect the ideas that make the argument work, in the order in which they enter.

\paragraph{1. Exchange and screening live at different scales, and the gap is logarithmic.}
The window $k_s\ll Q\ll\kF$ has logarithmic width $\frac12\log\kF$ on the scale of $\log|k|$, and every
error term in the proof is a power of $\kF$ times a power of $\lk$. This is enough room: below $Q$ the
exchange matrix element is suppressed by $|k|/\kF$, and above $Q$ the random-phase logarithm is replaced
by its quadratic part with error $\QF^3$, and $\QF(k,0)\lesssim\kF/|k|^2$ is small for $|k|\gg k_s$.
Theorem~\ref{thm:split} itself is exact algebra: the change of variables $(k,p,q)\mapsto(p+q-k,p,q)$
preserves the energy denominator and exchanges the direct and the exchange transfer, so that direct plus
exchange second-order energy is \emph{one half of a square} of the antisymmetrized matrix element. This
is the form in which the high transfers appear in both bounds.

\paragraph{2. Above $Q$ exchange comes for free from antisymmetry.}
The four-creation part of the interaction with multiplier $u$ supported above $Q$ is a four-form whose
coefficient in the determinant basis is automatically antisymmetrized, $[u(a-i)-u(a-j)]/L^3$
(Lemma~\ref{lem:fourform}). Completing the fermionic square $\sum_it_i\norm{(f_i+A_i^*)\Psi}^2\ge0$ produces
the vacuum term $C_0=\sum|A_{abij}|^2/(t_a+t_b+t_i+t_j)$, which is exactly the second-order energy with
the antisymmetrized matrix element, i.e.\ direct plus exchange (Lemma~\ref{lem:C0}). No quasi-bosonic
algebra is needed for the exchange term; it is part of a norm. The remainder of the square consists of
contractions of the three-forms $A_i^*$, and each contraction either evaluates the multiplier at a
transfer between an output and an input (``crossed'') or at the output transfer itself (``aligned''). The
crossed terms are controlled by the Fourier transform $U$ of $u$, whose $L^2$ norm is $O(Q^{-1/2})$ and
which has a positive majorant (Lemma~\ref{lem:majorant}); the aligned terms carry $u(q)^2\le CQ^{-4}$. A
Laplace representation of the energy denominators decouples outputs from inputs.

\paragraph{3. One square for two families of excitations.}
The low-transfer square (which gives the ring energy) and the high-transfer square (which gives the
second-order energy above $Q$) both need the kinetic energy. Completing them separately would require
splitting $T=\theta T+(1-\theta)T$, and the random-phase energy depends nonlinearly on the kinetic
coefficient, so a fixed $\theta$ changes the constant at order $\rho$. In the joint square
$Z_i=\eps_id_i/(\st t_i)+\st^{-1}A_i^*$ the kinetic energy is used once, with a loss
$\st=1-\lkp{-2}$ only; the price is the mixed anticommutator $\{d_i^*,A_i^*\}$, which is small because
the two families live at disjoint transfers.

\paragraph{4. Number-free, extensive estimates from the kinetic energy.}
Every bound has to be uniform in $L$ per unit volume, and the total number of excitations is extensive.
The basic input is the kinetic field estimate (Lemma~\ref{lem:fields}),
\[
 \int_{\Lambda_L}\norm{c(x)b(x+z)\Psi}^2\dd x\le C\kF\lk\cdot T,
\]
obtained by decomposing both fields into dyadic shells of depth $|\,|p|-\kF|$: a shell of depth $D$ has
$\simeq L^3\kF^2D$ modes and kinetic weight $\simeq\kF D$, so the shallower field costs its mode count and
the deeper one its kinetic energy, and the shells sum geometrically up to the number $O(\lk)$ of shells.
Combined with the reduction, this yields a priori bounds on all states of energy at most $E_{\FS}$:
\[
 T\le CL^3\kF^3\lkp6,\qquad n\le CL^3\kF^2\lkp6 .
\]
Thus the excitations are concentrated in a shell of thickness $\lkp6$ around the Fermi surface. At a
transfer $|k|\simeq Q$ there are $\simeq L^3\kF^2Q\simeq L^3\kF^{5/2}$ pair modes, so the fermionic
corrections to canonical commutation relations are of relative size $\kF^{-1/2}$ up to logarithms. This is
the small parameter of the bosonization.

\paragraph{5. Energy bins and cancellation in the transfer variable.}
The coefficients of the bosonic square, $X_k$ and $\eta_k$, are functions of the pair energies. Rounding
the excitation energies to a grid of mesh $\delta\kF^{3/2}$, $\delta=\lkp{-10}$, makes them constant on
products of $O(\lkp{13})$ energy bins (Lemma~\ref{lem:bins}). Hence each square operator is a
polylogarithmic sum of products of bounded scalar masks and \emph{masked translations}
$\sum_qm(q-k)n(q)a^*_{q-k}a_q$, with masks independent of the transfer $k$. The fermionic correction
$\mathrm{Err}_1$ consists of commutators of such translations, which are again translations. Summing over
the endpoint $i$ \emph{before} estimating turns each commutator term into a product of two shift operators
at the same transfer difference $r=k-l$, and Cauchy--Schwarz in $r$ with Parseval bounds the sum by
$L^6\kF^{9/2}$ up to logarithms instead of the naive $L^6\kF^5$. The mixed term $\mathrm{Err}_2$ contracts
the high-transfer four-form against an active low-transfer pair: the aligned part vanishes since $u=0$ on
the transfer $|k|\le Q$ of the pair, and the crossed part is small as in insight 2; the remaining
commutator terms are estimated by a case analysis on the depth of the second contracted label.

\paragraph{6. Momentum conservation becomes position locality.}
Wave packets in a momentum tile of side $\Delta$ are localized on the scale $2\pi/\Delta$ in position.
Momentum conservation for four excitations in four tiles becomes the condition $u+v-w-z=ms$ on the
intra-tile indices. Its packet transform depends only on the differences of the four packet labels, and its
one-dimensional slices are Dirichlet kernels, which decay like $1/|n|$ in the label difference $n$. The
mass at label differences $n$ leaves a cell of side $\Theta$ with probability $\min(1,|n|/\Theta)$, so a
fraction $O(\log\Theta/\Theta)$ of the four-form is lost when it is restricted to cells
(Lemma~\ref{lem:packet}). This turns the global high-transfer correction and the global low-transfer
Gaussian into sums of cell-local objects.

\paragraph{7. Collective modes with small operator norm.}
In a cell, the bosonic pair modes are grouped by transfer and rounded energies, and only groups with at
least $\kF^{1/2}$ tile pairs are kept. The corresponding normalized collective pair matrices $C_j$ are
partial permutations divided by the square root of the group size, so $\norm{C_j}_{\rm op}\le\kF^{-1/4}$.
Replacing each bosonic creator by exterior multiplication with $\sum C_j(p,i)b_p^*c_i^*$ is then a
near-isometry, with Gram error $O(\kF^{-1/2})$ times polylogarithms on states with $\lkp{32}$ pairs
(Lemma~\ref{lem:gram}), and every exchange contraction in the interaction carries a factor
$\norm{C_j}_{\rm op}$. This is what allows a fermionic realization of a bosonic Gaussian.

\paragraph{8. Cells larger than the screening length, and translation covariance.}
The interaction between different cells involves only two-point functions. The direct part is the
Coulomb energy of the density change, whose Fourier modes, by translation covariance of the trial state,
are supported at $|q|\ge\Delta/\Theta\simeq\kF^{1/2}\lkp{-10}$, where $v(q)\le C\lkp{20}/\kF$; this
removes the Coulomb singularity at small transfers. The exchange parts are bounded by Hilbert--Schmidt
norms of one-body density matrices, which are tiny because each excitation is spread over many modes.

\paragraph{9. An exact kinetic cancellation.}
The high transfers are attached to each cell state $B$ perturbatively, $Z=A_C\wedge B_0$ with
$D^+A_C=-W^>_C$ and $B_0$ the part of $B$ with no high excitations. The cross term of the kinetic energy,
$\av{Z,T^+B}$, cancels the four-creation term $\av{B_1,L(W^>_C)B_0}$ exactly. This cancellation is
necessary: the component $B_1$ of $B$ with high excitations has small norm but not small energy.

\subsection{Relation to earlier rigorous work}\label{sec:novelty}
\paragraph{Jellium at high density.} Lieb and Narnhofer proved that the thermodynamic limit of jellium exists
\cite{LiebNarnhofer1975}. Bach bounded the error of the Hartree--Fock energy of atoms and molecules by a
correlation estimate for the ground state \cite{Bach1992}. Graf and Solovej simplified and
generalized his correlation estimate \cite{GrafSolovej1994}; for jellium with Dirichlet boundary conditions
and any fixed number of spin states they obtained the kinetic (Thomas--Fermi) and the exchange (Dirac) term,
with a remainder of order at most $\rho^{4/3-1/15+\eps}$. They remark that the
Gell-Mann--Brueckner prediction is much smaller than this bound. Seiringer extended the correlation
estimate to positive temperature and obtained the first two terms of the high-density expansion of the free
energy of jellium \cite{Seiringer2006}. Gontier, Hainzl and Lewin showed that the Hartree--Fock ground state
of the electron gas is never translation invariant, but that the energy gained by breaking the symmetry is
exponentially small at high density; this justifies the Fermi sea as reference state of the correlation
energy \cite{GontierHainzlLewin2019}. Theorem~\ref{thm:GMB} identifies the next two terms of the expansion,
of orders $\rho\log\rho$ and $\rho$.

\paragraph{Bosonization in the mean-field regime.} Benedikter, Nam, Porta, Schlein and Seiringer consider
$N$ fermions on a fixed torus with $H=\sum\hbar^2(-\Delta)+N^{-1}\sum V$ and $\hbar=N^{-1/3}$, a coupled
mean-field and semiclassical scaling, for regular repulsive $V$. Hainzl, Porta and Rexze had proved upper and
lower bounds on the correlation energy that are optimal in $N$ for bounded small potentials, and identified
its leading order in $V$ with second-order perturbation theory \cite{HainzlPortaRexze2020}. The random-phase
upper bound \cite{BenedikterNamPortaSchleinSeiringer2020} uses collective particle--hole pair operators, which
are averaged over patches covering the Fermi surface and are therefore approximately bosonic; the resulting
quadratic Hamiltonian is diagonalized by a Bogoliubov transformation, which defines the trial state. The
matching lower bound \cite{BenedikterNamPortaSchleinSeiringer2021}, first for small potentials with compactly
supported Fourier transform, approximately diagonalizes the effective Hamiltonian and shows that gapless and
non-collective excitations contribute negligibly. Benedikter, Porta, Schlein and Seiringer removed the
smallness assumption, requiring only $|k|\widehat V(k)$ to be summable
\cite{BenedikterPortaSchleinSeiringer2023}, and the same bosonization describes the many-body dynamics of
collective excitations \cite{BenedikterNamPortaSchleinSeiringer2022}. Casadei and Lill treated the
two-dimensional gas, including an upper bound for the Coulomb potential \cite{CasadeiLill2026}, and Fournais,
Ruba and Solovej adapted the bosonization method to dense gases in a unit box with an interaction stronger than in
the mean-field regime \cite{FournaisRubaSolovej2025}.

\paragraph{Singular potentials and the Coulomb case.} Christiansen, Hainzl and Nam developed a bosonization
without patches. Their quasi-bosonic pair operators are indexed by the momentum transfer $k$ and supported on
the lune $\cL_k$, first for the effective Hamiltonian \cite{ChristiansenHainzlNam2022} and then for the
correlation energy of a wide class of potentials \cite{ChristiansenHainzlNam2023a}. For the Coulomb potential
in the mean-field scaling they proved the upper bound \cite{ChristiansenHainzlNam2023b} and the lower bound
\cite{ChristiansenHainzlNam2027} of the Gell-Mann--Brueckner formula, including the exchange term, which for the
Coulomb potential enters at the order of the constant. The functionals \eqref{eq:ring} and \eqref{eq:exchange}
are the continuum analogues of theirs, and our low-transfer square is their matrix factorization.

\paragraph{The thermodynamic limit.} The result closest to ours in setting is the upper bound of Benedikter,
Lill, Porta and Schlein \cite{BenedikterLillPortaSchlein2026}. They consider fermions on a torus of side $L$ with
$H=\sum\hbar^2(-\Delta)+\rho^{-1}\sum V$, $\hbar=\rho^{-1/3}$, and $V$ smooth with nonnegative, compactly supported
Fourier transform; they let $L\to\infty$ first and then $\rho\to\infty$, and prove that the random-phase energy is
an upper bound, with an error small compared to the correlation energy. Their trial state is a global
quasi-bosonic Bogoliubov transformation of the Fermi sea built from patch operators. The number of excitations
is controlled locally in position space by a localization weight, which makes the estimates extensive, and
the effective quadratic Hamiltonian is approximately diagonalized. The Coulomb potential, being long range and
singular at small momenta, is not covered, and no lower bound is given.

\paragraph{The dilute regime.} At low density and short range the analogous expansion is the Huang--Yang
formula, and the correlations are governed by the two-body scattering problem instead of screening. The
leading interaction term was derived by Lieb, Seiringer and Solovej \cite{LiebSeiringerSolovej2005}. Falconi,
Giacomelli, Hainzl and Porta introduced Bogoliubov theory for the dilute Fermi gas
\cite{FalconiGiacomelliHainzlPorta2021}, and Giacomelli, Hainzl, Nam and Seiringer proved the three-term
Huang--Yang formula, with an upper bound based on quasi-bosonic Bogoliubov transformations adapted to the Fermi
sea \cite{GiacomelliHainzlNamSeiringer2026a} and the matching lower bound
\cite{GiacomelliHainzlNamSeiringer2026b}. For the spin-polarized gas, the setting closest to our spinless
model, Lauritsen and Seiringer obtained an upper bound capturing the leading interaction correction by a
fermionic cluster expansion \cite{LauritsenSeiringer2024}.

\paragraph{What is new here.} Compared with the works above, the main differences are the following.
\begin{enumerate}[leftmargin=1.5em,label=(\roman*)]
\item \emph{Regime.} We treat the Coulomb potential with the thermodynamic limit first. In
\cite{ChristiansenHainzlNam2023b,ChristiansenHainzlNam2027} the $N$ fermions live on the fixed torus $[0,2\pi]^3$ with
Hamiltonian $-\Delta+k_F^{-\beta}\sum V$, $\widehat V_k\le C|k|^{-2}$; the lower bound covers $\frac{11}{12}<\beta\le1$ and the
matching upper bound $\beta=1$. Rescaling \eqref{eq:H} to that torus gives the torus Fermi momentum $\kF L/(2\pi)$ and
the coupling $L/(2\pi)=\kF^{-1}\cdot(\kF L/2\pi)$, i.e.\ $\beta=-1$ with the small prefactor $\kF^{-1}$; volume and coupling
are independent parameters, and $L\to\infty$ is taken first. In the mean-field scaling the smallest transfer is of the
order of the screening momentum, so only finitely many transfers are collective. Here $k_s/(2\pi/L)\to\infty$: there
is a continuum of strongly collective modes, and the Coulomb singularity at small $k$ is cured by screening instead
of by the lattice. Compared with \cite{BenedikterLillPortaSchlein2026}, the interaction is singular and long range,
and both bounds are proved.
\item \emph{Extensive estimates without excitation numbers.} The mean-field works control the number of
excitations, globally on the fixed torus and locally in position space in \cite{BenedikterLillPortaSchlein2026}. We never
use the number of excitations as a control quantity; the basic input is the kinetic estimate of
Lemma~\ref{lem:fields} (insight 4).
\item \emph{No patches, no Bogoliubov transformation in the lower bound.} The lower bounds of
\cite{BenedikterNamPortaSchleinSeiringer2021,BenedikterPortaSchleinSeiringer2023} approximately diagonalize an effective
quadratic Hamiltonian of patch operators. Our lower bound is an operator inequality, obtained by completing
squares, with the pair operators of \cite{ChristiansenHainzlNam2023a} at low transfers; the fermionic corrections are
controlled by energy bins and Parseval in the transfer variable (insight 5) instead of by the patch geometry.
\item \emph{Origin of the exchange term.} In \cite{ChristiansenHainzlNam2023b} the exchange contribution arises from the
exchange corrections in the quasi-bosonic commutators along the Bogoliubov flow, and in \cite{ChristiansenHainzlNam2027}
from the anticommutator expansion of a fermionic error term; in both cases all transfers are treated alike. Here
Theorem~\ref{thm:split} confines the exchange term to $|k|>Q$, where it appears in plain second-order perturbation
theory, in both bounds (insight 2).
\item \emph{One square for two families} (insight 3). In \cite{ChristiansenHainzlNam2027} the large-$k$ cubic terms are
bounded separately by an anticommutator estimate, which suffices in the mean-field scaling.
\item \emph{Localized trial state.} The upper bounds of \cite{BenedikterNamPortaSchleinSeiringer2020,ChristiansenHainzlNam2023b}
and \cite{BenedikterLillPortaSchlein2026} apply a global quasi-bosonic Bogoliubov transformation to the Fermi sea. We use
instead a product of cell-localized states built from wave packets (insights 6--9). The Coulomb case requires the
cells to be larger than the screening length, the inter-cell Coulomb energy to be tamed by translation covariance,
and the high transfers to be attached perturbatively.
\item \emph{Explicit constants.} The ring constant is expressed through the imaginary-frequency Lindhard function
(Lemmas~\ref{lem:lindhard} and \ref{lem:ringlog}), with an explicit value of the remaining double integral
(Remark~\ref{rem:Jexact}), and agrees with the known value for the polarized electron gas \cite{LoosGill2011}.
\end{enumerate}

\subsection{Error budget}\label{sec:budget}
The following table lists the main error terms per unit volume, in units of $\kF^3$ (the order of
$\rho$), for $\kF\to\infty$ after $L\to\infty$.
\begin{center}
\small
\begin{tabular}{lll}
\toprule
step & error$/\kF^3$ & where\\
\midrule
splitting at $Q$ & $\kF/Q^2+Q/\kF$ & Theorem~\ref{thm:split}\\
reduction (lower bound) & $\lkp{-4}$ & Proposition~\ref{prop:reduction}\\
contraction remainder $\cE$ & absorbed in $T$ & Proposition~\ref{prop:contraction}\\
bosonic exchange $\mathrm{Err}_1$ & $\kF^{-1/2}\lkp{152}$ & Proposition~\ref{prop:bos}\\
mixed term $\mathrm{Err}_2$ & $\kF^{-1/4}\lkp{84}$ & Proposition~\ref{prop:mix}\\
trace $\to$ ring functional & $\lkp{-2}\log\lk$ & Proposition~\ref{prop:trace}\\
kinetic loss $\st$ in the high square & $\lkp{-1}$ & proof of Theorem~\ref{thm:lower}\\
\midrule
boundary layer, large momenta & $\vartheta+R^{-3}$ & Proposition~\ref{prop:H3}, Lemma~\ref{lem:mass}\\
cell restriction of the Gaussian & $\lkp{-5/2}\log\lk$ & Proposition~\ref{prop:H3}\\
packet concentration & $\lkp{-5}\log\lk$ & Proposition~\ref{prop:H4}\\
fermionic realization, truncation & $\kF^{-1/2}\lkp{C}$ & Proposition~\ref{prop:H3}\\
attaching high transfers & $\lkp{-180}$ & Proposition~\ref{prop:attach}\\
interaction between cells & $\lkp{-400}$ & Proposition~\ref{prop:product}\\
\bottomrule
\end{tabular}
\end{center}
The parameters $\vartheta\in(0,1)$ (a boundary layer at the Fermi surface) and $R\ge4$ (a momentum cutoff)
of the upper bound are removed after $\kF\to\infty$; this is why the upper bound comes without a rate.
\section{Evaluation of the correlation functionals}\label{sec:functionals}

\subsection{The Fermi sea}
\begin{lemma}\label{lem:EFS}
As $L\to\infty$, $E_{\FS}/L^3\to e_{\FS}(\rho)$ given by \eqref{eq:eFS}.
\end{lemma}
\begin{proof}
By Wick's rule and $v(0)=0$, $E_{\FS}=\sum_{p\in\BF}|p|^2-\frac1{2L^3}\sum_{p\ne q\in\BF}v(p-q)$. The first sum
divided by $L^3$ is a Riemann sum converging to $\int_{|p|\le\kF}|p|^2\dmi p=\kF^5/(10\pi^2)=\frac35\kF^2\rho$.
For the second, the contribution of $|p-q|<\eps$ is at most $C\rho\,L^{-3}\sum_{0<|k|<\eps}v(k)\le C\rho\eps$
for $L\ge L_0(\eps)$, and on $|p-q|\ge\eps$ the summand is bounded and piecewise continuous, so the Riemann
sums converge. Hence $L^{-3}E_{\FS}\to\frac35\kF^2\rho-\frac12\iint_{|p|,|q|\le\kF}v(p-q)\dmm pq$. The
volume of the intersection of two balls of radius $\kF$ at distance $r\le2\kF$ is
$\frac{4\pi}3\kF^3-\pi\kF^2r+\frac{\pi}{12}r^3$, so
\[
 \iint_{|p|,|q|\le\kF}\frac{\mathrm d^3p\,\mathrm d^3q}{|p-q|^2}
 =\int_0^{2\kF}\frac{4\pi r^2}{r^2}\Big(\frac{4\pi}3\kF^3-\pi\kF^2r+\frac{\pi}{12}r^3\Big)\dd r=4\pi^2\kF^4,
\]
and $\frac12\iint v\,\dmm pq=\frac{4\pi\cdot4\pi^2\kF^4}{2(2\pi)^6}=\frac{\kF^4}{8\pi^3}=\frac{3\kF}{4\pi}\rho$.
\end{proof}

\subsection{Geometry of the particle--hole domains}
All later estimates rest on the following slicing of $\cL_k$. For $k\ne0$ write $r=|k|$, $\hat k=k/r$ and
decompose $p=(s+r/2)\hat k+p_\perp$ with $p_\perp\perp k$. Then
\begin{equation}\label{eq:slice}
 \lambda_{k,p}=rs,\qquad
 p\in\cL_k\iff \kF^2-(s+\tfrac r2)^2<|p_\perp|^2\le \kF^2-(s-\tfrac r2)^2 .
\end{equation}

\begin{lemma}[Slices of $\cL_k$]\label{lem:slices}
Let $k\ne0$, $r=|k|$.
\begin{enumerate}[label=(\alph*)]
\item On $\cL_k$ one has $0<s\le\kF+r/2$, and the slice $\{p\in\cL_k:\ s(p)=s\}$ has area at most $2\pi rs$.
\item $\displaystyle\int_{\cL_k}\frac1{\lambda_{k,p}}\dm p\le\frac{\kF+r/2}{4\pi^2}$ for all $k$, and
 $\displaystyle\int_{\cL_k}\frac1{\lambda_{k,p}}\dm p\le\frac{2\kF^3}{3\pi^2r^2}$ for $r\ge4\kF$; moreover
 $\lambda_{k,p}\ge r^2/4$ on $\cL_k$ if $r\ge 4\kF$.
\item $(2\pi)^{-3}|\cL_k|\le\kF^2r/(8\pi^2)$ for $r\le4\kF$, and $(2\pi)^{-3}|\cL_k|\le\kF^3/(6\pi^2)$ always.
\item For $\tau>0$: $\displaystyle\int_{\cL_k}e^{-2\tau\lambda_{k,p}}\dm p
 \le\min\Big\{\frac{|\cL_k|}{(2\pi)^3},\frac1{16\pi^2r\tau^2}\Big\}$.
\item For $j\in\{1,2\}$: $\displaystyle\iint_{\cL_k^2}\frac{1}{(\lambda_{k,p}+\lambda_{k,q})^j}\dmm pq
 \le C\begin{cases}\kF^{4-j}r^{2-j},&r\le 4\kF,\\ \kF^6r^{-2j},&r>4\kF.\end{cases}$
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \eqref{eq:slice}, $2rs=|p|^2-|p-k|^2>0$ and $|s-r/2|\le\kF$. The slice is an annulus of area
$\pi[(\kF^2-(s-\frac r2)^2)-\max\{0,\kF^2-(s+\frac r2)^2\}]\le\pi[(s+\frac r2)^2-(s-\frac r2)^2]=2\pi rs$.
(b) By (a), the integral is at most $(2\pi)^{-3}\int_0^{\kF+r/2}2\pi rs/(rs)\dd s$. If $r\ge4\kF$ then
$|p|\ge r-\kF$ and $|p-k|\le\kF$ on $\cL_k$, so $\lambda_{k,p}\ge\frac12[(r-\kF)^2-\kF^2]\ge r^2/4$, and
$|\cL_k|\le\frac{4\pi}3\kF^3$.
(c) $\cL_k$ is the ball of radius $\kF$ about $k$ minus its intersection with the ball about $0$; for
$r\le 2\kF$ its volume is $\pi\kF^2r-\pi r^3/12$, and for $2\kF<r\le4\kF$ it is
$\frac{4\pi}3\kF^3\le\frac{2\pi}{3}\kF^2r$.
(d) By (a), the integral is at most $(2\pi)^{-3}\int_0^\infty 2\pi rs\,e^{-2\tau rs}\dd s=(16\pi^2r\tau^2)^{-1}$.
(e) For $r\le4\kF$, by (a) the integral is at most
$C\int_0^{3\kF}\!\!\int_0^{3\kF}\frac{r^2ss'}{r^j(s+s')^j}\dd s\dd s'\le C\kF^{4-j}r^{2-j}$.
For $r>4\kF$ use (b) and (c).
\end{proof}

\subsection{The response function}
\begin{lemma}[Lindhard representation]\label{lem:lindhard}
Put $x=|k|/(2\kF)$ and $u=t/(\kF|k|)$. Then $\QF(k,t)=\kappa\,x^{-2}D(x,u)$, $\kappa=1/(4\pi\kF)$, with
\begin{equation}\label{eq:lindhard}
\begin{split}
 D(x,u)&=\frac1{4x}\int_{-1}^1\frac{(1-s^2)(s+x)}{(s+x)^2+u^2}\dd s\\
 &=\frac12+\frac{1-x^2+u^2}{8x}\log\frac{(1+x)^2+u^2}{(1-x)^2+u^2}
 -\frac u2\Big(\arctan\frac{1+x}u+\arctan\frac{1-x}u\Big).
\end{split}
\end{equation}
Moreover, with $F(u)=1-u\arctan(1/u)=\int_0^1\frac{s^2}{s^2+u^2}\dd s$:
\begin{enumerate}[label=(\alph*)]
\item $0<D(x,u)\le D(x,0)\le 1+x$, and $D(x,u)\le 2/u^2$ for $x\ge\frac12$;
\item $|D(x,u)-F(u)|\le Cx^2(1+u^2)^{-2}$ for $0<x\le\frac12$;
\item $D(x,u)\le 2/(x^2+u^2)$ for $x\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Substitute $p=q+k$. Then $\lambda_{k,p}=q\cdot k+r^2/2$ and $\cL_k$ becomes $\{|q|\le\kF<|q+k|\}$. The
integrand $\lambda/(\lambda^2+t^2)$ is odd under $q\mapsto-q-k$, which maps the lens
$\{|q|\le\kF,\ |q+k|\le\kF\}$ onto itself and reverses the sign of $\lambda$. Hence the lens contributes zero
and the integral in \eqref{eq:resp} equals the integral over the full ball $|q|\le\kF$. Writing
$q\cdot\hat k=\kF s$, the transverse disc has area $\pi\kF^2(1-s^2)$ and $\lambda=\kF r(s+x)$, which gives
$\int_{\cL_k}\frac{\lambda}{\lambda^2+t^2}\dmi p=\frac{\kF}{4\pi^2}D(x,u)$ and
$\QF=\frac{4\pi}{4\kF^2x^2}\frac{\kF}{4\pi^2}D=\kappa x^{-2}D$. The closed form follows by elementary
integration.

(a) Positivity and monotonicity in $u$ follow from the representation as an integral of
$\lambda/(\lambda^2+t^2)$ over $\cL_k$ with $\lambda>0$, and $D(x,0)\le 1+x$ from
Lemma~\ref{lem:slices}(b). For $x\ge\frac12$, $|s+x|/((s+x)^2+u^2)\le (1+x)/u^2$ gives
$D\le\frac{1}{4x}\cdot\frac43\cdot\frac{1+x}{u^2}\le\frac2{u^2}$.

(b) Let $g_u(y)=y/(y^2+u^2)$ and $G(x)=\int_{-1}^1(1-s^2)g_u(s+x)\dd s$, so $D=G(x)/(4x)$. $G$ is odd and
smooth on $|x|<1$. Integrating by parts, $G'(x)=2\int_{-1}^1sg_u(s+x)\dd s$, so $G'(0)=4F(u)$, and
\[
 G'''(x)=2\big[g_u'(x+1)-g_u(x+1)\big]+2\big[g_u'(x-1)+g_u(x-1)\big].
\]
With $y=x+1$, $y'=x-1$ one computes $g'_u(y)-g_u(y)=\frac{-u^2x-y^2(1+y)}{(y^2+u^2)^2}$ and
$g'_u(y')+g_u(y')=\frac{u^2x-y'^2(1-y')}{(y'^2+u^2)^2}$. For $|x|\le\frac12$ we have
$|y|,|y'|\in[\frac12,\frac32]$, the terms $y^2(1+y)$ and $y'^2(1-y')$ are bounded, and the two terms
$\mp u^2x$ combine to $u^2x\frac{(y^2-y'^2)(y^2+y'^2+2u^2)}{(y^2+u^2)^2(y'^2+u^2)^2}$ with $y^2-y'^2=4x$.
Hence $|G'''(x)|\le C(1+u^2)^{-2}$ for $|x|\le\frac12$, and Taylor's theorem for the odd function $G$ gives
$|D-F|=|G(x)-4F x|/(4x)\le x^2\sup|G'''|/24$.

(c) For $x\ge2$ and $|s|\le1$ we have $s+x\in[x/2,3x/2]$, so the integrand is at most
$(1-s^2)\frac{3x/2}{x^2/4+u^2}$, and $D\le\frac1{4x}\cdot\frac43\cdot\frac{6x}{x^2+u^2}=\frac{2}{x^2+u^2}$.
\end{proof}

The function $D$ is the imaginary-frequency Lindhard function normalized by $D(0,0)=1$, and $F$ is its
long-wavelength limit.

\subsection{The ring integral}
Changing variables $k\mapsto x$ (with $\mathrm d^3k/(2\pi)^3=4\kF^3\pi^{-2}x^2\dd x$ after the angular
integration) and $t\mapsto u$ (with $\dd t=2\kF^2x\dd u$) in \eqref{eq:ring} gives
\begin{equation}\label{eq:ringdim}
 \frac{e_{\ring}}{\rho}=\frac{3}{\pi^3\kappa^2}\int_0^\infty\dd u\int_0^\infty x^3
 f\Big(\frac{\kappa D(x,u)}{x^2}\Big)\dd x,\qquad \kappa=\frac1{4\pi\kF}.
\end{equation}
Define
\begin{equation}\label{eq:Cstar}
 J=\int_0^\infty\!\!\dd u\int_0^\infty\frac{D(x,u)^2-\one_{\{x<1\}}F(u)^2}{x}\dd x .
\end{equation}

\begin{lemma}\label{lem:ringlog}
The integral \eqref{eq:Cstar} and $\int_0^\infty F^2|\log F|\dd u$ converge absolutely, and as $\kappa\downarrow0$
\[
 \frac{e_{\ring}}{\rho}=\frac3{\pi^3}\Big[\frac{\log\kappa}4\int_0^\infty F^2\dd u
 +\frac14\int_0^\infty F^2\Big(\log F-\frac12\Big)\dd u-\frac J2\Big]+o(1).
\]
\end{lemma}
\begin{proof}
Split the integrand of \eqref{eq:ringdim} as $x^3f(\kappa D/x^2)=x^3f(\kappa\one_{x<1}F/x^2)+\Delta_\kappa(x,u)$.

\emph{Model part.} Let $I(b)=\int_0^1x^3f(b/x^2)\dd x$. Since $f'(z)=-z/(1+z)$,
$I'(b)=-b\int_0^1\frac{x\dd x}{x^2+b}=-\frac b2\log\frac{1+b}b$, and integrating,
\[
 I(b)=\frac{b^2}4\log b-\frac{b^2}8-\frac12\int_0^bc\log(1+c)\dd c,
\]
where the last term lies in $[-b^3/6,0]$. With $b=\kappa F(u)$, using $F\le\min\{1,(3u^2)^{-1}\}$,
\[
 \frac{3}{\pi^3\kappa^2}\int_0^\infty I(\kappa F(u))\dd u=\frac{3}{\pi^3}\Big[\frac{\log\kappa}{4}\int F^2
 +\frac14\int F^2\big(\log F-\tfrac12\big)\Big]+O(\kappa).
\]
The integral $\int F^2|\log F|$ converges since $F\to1$ at $0$ and $F\sim(3u^2)^{-1}$ at infinity.

\emph{Remainder.} Since $|f'(z)|\le z$ for $z\ge0$, $|f(z_1)-f(z_2)|\le\frac12|z_1^2-z_2^2|$, so
$\kappa^{-2}|\Delta_\kappa|\le\frac1{2x}|D^2-\one_{x<1}F^2|$. This majorant is integrable: on $x\le\frac12$ it is
at most $Cx(1+u^2)^{-2}$ by Lemma~\ref{lem:lindhard}(b); on $\frac12\le x\le 2$ it is at most
$C\min\{1,u^{-4}\}$ by (a); on $x\ge2$ it is at most $2/(x(x^2+u^2)^2)$ by (c), whose integral is finite.
As $\kappa\to0$, $\kappa^{-2}\Delta_\kappa\to-\frac1{2x}(D^2-\one_{x<1}F^2)$ pointwise because
$f(z)=-z^2/2+O(z^3)$. Dominated convergence gives $\frac{3}{\pi^3}(-\frac12J)+o(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:functionals}, ring part]
Using $\frac1\pi\int_0^\infty\frac{\dd u}{(s^2+u^2)(t^2+u^2)}=\frac1{2st(s+t)}$,
\[
 \int_0^\infty F(u)^2\dd u=\frac\pi2\int_0^1\!\!\int_0^1\frac{st}{s+t}\dd s\dd t
 =\pi\int_0^1\!\!s\int_0^s\frac{t\dd t}{s+t}\dd s=\pi(1-\log2)\int_0^1s^2\dd s,
\]
which equals $\frac\pi3(1-\log2)$. Insert this into Lemma~\ref{lem:ringlog} and use
$\log\kappa=-\log\kF-\log(4\pi)$.
\end{proof}

\begin{remark}[Next order]\label{rem:rate}
The error in Lemma~\ref{lem:ringlog} is not $O(\kappa)$. Write $f(z)=-z^2/2+h(z)$ with $0\le h(z)\le z^3/3$
and $0\le h''(z)\le2z$. The contribution of $h$ from $x\ge\frac12$ is $O(\kappa)$. For $x<\frac12$ the
expansion $D-F=-x^2/(3(1+u^2)^2)+O(x^4(1+u^2)^{-2})$, which follows from the proof of
Lemma~\ref{lem:lindhard}(b) and $G'''(0)=-8(1+u^2)^{-2}$, and a first-order Taylor expansion of $h$ at
$\kappa F/x^2$ give the leading term $-\frac{\kappa F^2}{3(1+u^2)^2}\frac{x}{x^2+\kappa F}$; its $x$-integral
produces $\frac12\log(1/\kappa)$. With $\int_0^\infty F^2(1+u^2)^{-2}\dd u=\frac{\pi(\pi^2-6)}{48}$ (substitute
$u=\cot\theta$) one obtains
\[
 \frac{e_{\ring}}{\rho}=-A_1\log\kF+B_{\ring}-\frac{\pi^2-6}{96\pi^2}\,\kappa\log\frac1\kappa+O(\kappa).
\]
This refinement is not used. The direct quadratures in Section~\ref{sec:values} agree with it: the
ratio of the deviation from $B_{\ring}$ to $\kappa\log(1/\kappa)$ is $-0.00458$, $-0.00439$, $-0.00432$ for
$\kF=10^2,10^4,10^6$, against $-(\pi^2-6)/(96\pi^2)=-0.00408$, with the expected correction of relative order
$1/\log(1/\kappa)$.
\end{remark}

\begin{remark}[Exact value of $J$]\label{rem:Jexact}
The double integral $J$ has the closed form
\[
 J=\pi\Big(\frac{\log2}{9}-\frac{\pi^2}{24}+\frac{11}{36}\Big)=-0.0900430964 .
\]
To see this, write $D(x,u)=\int_0^\infty A_x(s)\frac{s}{s^2+u^2}\dd s$ with
$A_x(s)=\big([1-(s-x)^2]_+-[1-(s+x)^2]_+\big)/(4x)$, which follows from \eqref{eq:lindhard} by
$s\mapsto|s+x|$. Then $\frac1\pi\int_0^\infty D^2\dd u=\frac12\iint A_x(s)A_x(t)(s+t)^{-1}\dd s\dd t=:R(x)$,
$R(0)=\frac{1-\log2}3$, and $J/\pi=\int_0^1[R(x)-R(0)+R(1/x)]\frac{\dd x}x$, which reduces to elementary
integrals of $x^n\log(1\pm x)$. The closed form agrees with the quadrature value of $J$ to
$3\cdot10^{-11}$. It expresses $B_{\ring}$ in terms of the single
integral $\int F^2(\log F-\frac12)$. We do not use this.
\end{remark}

\subsection{The exchange integral}
\begin{proof}[Proof of Theorem~\ref{thm:functionals}, exchange part]
Put $k=\kF z$, $p=\kF(r+z)$, $q=\kF(s+z)$, and $\cD_z=\{r:\ |r|\le1<|r+z|\}$. Then
$\lambda_{k,p}+\lambda_{k,q}=\kF^2z\cdot(r+s+z)$, $v(k)=4\pi/(\kF^2|z|^2)$ and
$v(p+q-k)=4\pi/(\kF^2|r+s+z|^2)$, so
\begin{equation}\label{eq:X}
 \frac{e_{\sex}}{\rho}=\frac{3}{64\pi^5}\int_{\R^3}\mathrm d^3z\int_{\cD_z}\mathrm d^3r\int_{\cD_z}\mathrm d^3s\,
 \frac{1}{|z|^2\,|r+s+z|^2\,z\cdot(r+s+z)},
\end{equation}
which does not depend on $\kF$. Absolute convergence follows from the estimates in the proof of
Theorem~\ref{thm:split} below (with $Q\to0$). The nine-dimensional integral was evaluated in closed
form by Onsager, Mittag and Stephen \cite{OnsagerMittagStephen1966} (see also \cite{Ziesche2007}); in the
units of \eqref{eq:H} their result reads $B_{\sex}=\frac{\log2}{12}-\frac{3\zeta(3)}{8\pi^2}$, by
Remark~\ref{rem:hartree}.
\end{proof}

\begin{remark}[Hartree units]\label{rem:hartree}
In the coordinates $y=x/2$ the Hamiltonian \eqref{eq:H} is $\frac12\big(\sum-\frac12\Delta_y+\sum|y_j-y_l|^{-1}\big)$,
the density is $8\rho$ and $r_s=\frac12\big(\frac3{4\pi\rho}\big)^{1/3}$, so that
$\log\kF=-\log r_s+\log\big((9\pi/2)^{1/3}/2\big)$. The correlation energy per particle in Hartree is
$2(e-e_{\FS})/\rho$, which yields Corollary~\ref{cor:units}.
\end{remark}

\subsection{Numerical values}\label{sec:values}
\begin{center}
\begin{tabular}{lll}
\toprule
quantity & value & method\\
\midrule
$\int_0^\infty F^2$ & $0.3213355211=\frac\pi3(1-\log2)$ & quadrature and closed form\\
$\int_0^\infty F^2(\log F-\frac12)$ & $-0.3376127958$ & quadrature (20 digits)\\
$J$ & $-0.0900430964$ & quadrature; closed form (Remark~\ref{rem:Jexact})\\
$A_1$ & $0.0077726727$ & closed form\\
$B_{\ring}$ & $-0.0234831791$ & Theorem~\ref{thm:functionals}\\
$B_{\sex}$ & $0.0120895795$ & closed form \cite{OnsagerMittagStephen1966}\\
$B_{\ring}+B_{\sex}$ & $-0.0113935996$ & \\
\bottomrule
\end{tabular}
\end{center}
As an independent check, direct quadrature of \eqref{eq:ringdim} gives
$e_{\ring}/\rho+A_1\log\kF=-0.0235091940$, $-0.0234835889$, $-0.0234831847$ for $\kF=10^2,10^4,10^6$,
converging to $B_{\ring}$ at the rate of Remark~\ref{rem:rate}.

\section{Splitting of momentum transfers}\label{sec:split}
\begin{proof}[Proof of Theorem~\ref{thm:split}]
\emph{Step 1: the ring functional above $Q$ is quadratic.} The ring functional is additive in the outer
variable $k$, so $e_{\ring}=e_{\ring}[v\one_{|k|\le Q}]+e_{\ring}[v_{>Q}]$. Since $0\le f(z)+z^2/2\le z^3/3$
for $z\ge0$ and
\begin{equation}\label{eq:freq}
 \frac1\pi\int_0^\infty \QF(k,t)^2\dd t=v(k)^2\iint_{\cL_k^2}\frac{1}{2(\lambda_{k,p}+\lambda_{k,q})}\dmm pq,
\end{equation}
we get
\begin{multline*}
 \Big|e_{\ring}[v_{>Q}]+\frac14\int_{|k|>Q}\dm k\, v(k)^2\iint_{\cL_k^2}\frac{1}{\lambda_{k,p}+\lambda_{k,q}}\dmm pq\Big|\\
 \le\frac{1}{6}\int_{|k|>Q}\dm k\,\QF(k,0)\,v(k)^2\iint_{\cL_k^2}\frac{1}{\lambda_{k,p}+\lambda_{k,q}}\dmm pq.
\end{multline*}
By Lemma~\ref{lem:slices}(b),(e), $\QF(k,0)\le C\kF/r^2$ and the double integral is at most $C\kF^3r$ for
$r\le4\kF$, while for $r>4\kF$ they are at most $C\kF^3r^{-4}$ and $C\kF^6r^{-2}$. The right side is therefore
at most
$C\int_Q^{4\kF}\frac{\kF}{r^2}\frac{1}{r^4}\kF^3r\,r^2\dd r+C\int_{4\kF}^\infty\frac{\kF^3}{r^4}\frac{1}{r^4}\frac{\kF^6}{r^2}r^2\dd r
\le C\kF^4Q^{-2}$.

\emph{Step 2: completing the square.} The map $\sigma:(k,p,q)\mapsto(p+q-k,p,q)$ is a measure-preserving
involution of $\{(k,p,q): p,q\in\cL_k\}$ which preserves $\lambda_{k,p}+\lambda_{k,q}$. Indeed, with
$k'=p+q-k$ one has $|p-k'|=|k-q|\le\kF<|p|$ and $|q-k'|=|k-p|\le\kF<|q|$, and
$|p|^2-|p-k'|^2+|q|^2-|q-k'|^2=|p|^2-|q-k|^2+|q|^2-|p-k|^2$. Expanding the square and using $\sigma$ for
the term with $v_{>Q}(p+q-k)^2$,
\[
 -\frac18\int\!\!\iint\frac{|v_{>Q}(k)-v_{>Q}(p+q-k)|^2}{\lambda_{k,p}+\lambda_{k,q}}
 =-\frac14\int_{|k|>Q}v(k)^2\!\iint\frac{1}{\lambda_{k,p}+\lambda_{k,q}}+e_{\sex}[v_{>Q}],
\]
with the measures as in \eqref{eq:split}.

\emph{Step 3: exchange below $Q$.} The integrand of $e_{\sex}-e_{\sex}[v_{>Q}]$ is nonnegative and supported
where $|k|\le Q$ or $|p+q-k|\le Q$; by $\sigma$ it is at most
\[
 \frac12\int_{|k|\le Q}\dm k\,v(k)\int_{\cL_k}\frac1{\lambda_{k,p}}\dm p\int_{\cL_k}v(p+q-k)\dm q,
\]
where we used $(\lambda_{k,p}+\lambda_{k,q})^{-1}\le\lambda_{k,p}^{-1}$. Since $q\mapsto q-k$ maps $\cL_k$ into the
ball of radius $\kF$ about $0$ and $v$ is radially decreasing,
$\int_{\cL_k}v(p+q-k)\dmi q\le\int_{|y|\le\kF}v(y)\dmi y=2\kF/\pi$. With Lemma~\ref{lem:slices}(b) and
$\int_{|k|\le Q}v\dmi k=2Q/\pi$ we obtain $0\le e_{\sex}-e_{\sex}[v_{>Q}]\le\frac{3\kF^2Q}{4\pi^4}$ for $Q\le\kF$.

Steps 1--3 give \eqref{eq:split}. The same estimates with $Q\to0$ in Step 3 and the bounds of Step 1 for
$r>4\kF$ show that \eqref{eq:exchange} converges absolutely: for $r\le4\kF$ the $k$-integrand is at most
$C\kF^2 v(k)$, and for $r>4\kF$ one has $|p+q-k|\ge r/2$, so it is at most $C\kF^6r^{-6}$.
\end{proof}
\section{Particle--hole formalism and kinetic field estimates}\label{sec:sq}

\subsection{Excitations}
Let $a_p,a_p^*$ ($p\in\Lambda^*$) be the plane-wave annihilation and creation operators. Define
\[
 b_p=a_p\ (p\notin\BF),\qquad c_h=a_h^*\ (h\in\BF),
\]
and for an excitation label $i\in\Lambda^*$ write $f_i=b_i$ if $i\notin\BF$ (a particle) and $f_i=c_i$ if
$i\in\BF$ (a hole). The $f_i$ satisfy the canonical anticommutation relations (CAR) and annihilate
$\vac=\Phi$. The momentum carried by $f_i^*$ is $\sigma_ii$, with $\sigma_i=1$ for particles and
$\sigma_i=-1$ for holes, and its charge is $\sigma_i$. Put
\[
 e_i=\big||i|^2-\kF^2\big|,\qquad t_i=e_i+1,\qquad d(i)=\big||i|-\kF\big|,
\]
so that $e_i=(|i|+\kF)d(i)\ge\kF d(i)$. For $\Psi\in\cD_N$ we write $n_i=\norm{f_i\Psi}^2$, $n=\sum_in_i$
and $T=T(\Psi)=\sum_it_in_i$; $\cN=\sum_if_i^*f_i$ is the excitation number operator. Normal ordering
always refers to the $f_i$. For a finitely supported sequence $z$ the CAR give
$\norm{\sum_iz_if_i}^2=\sum_i|z_i|^2$, and the same for $\sum_iz_if_i^*$; we use this repeatedly.

\begin{lemma}\label{lem:basic}
Let $\Psi\in\cD_N$ be normalized and $\kF\ge1$. Then
\begin{enumerate}[label=(\alph*)]
\item $\sum_{p\notin\BF}n_p=\sum_{h\in\BF}n_h$ (charge balance);
\item $\av{\Psi,\sum_j(-\Delta_{x_j})\Psi}-\sum_{h\in\BF}|h|^2=\sum_ie_in_i=T-n$;
\item for $L\ge L_0(\kF)$, $n\le CL^3\kF^2+T/\kF$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds because $\Psi$ has $N=\#\BF$ particles. For (b) write
$\sum_p|p|^2a_p^*a_p=\sum_{h\in\BF}|h|^2+\sum_{p\notin\BF}|p|^2b_p^*b_p-\sum_{h\in\BF}|h|^2c_h^*c_h$ and
subtract $\kF^2$ times (a). For (c), modes with $e_i<\kF$ have $d(i)<1$ and their number is at most
$CL^3\kF^2$ by Lemma~\ref{lem:count}; for the others $n_i\le t_in_i/\kF$.
\end{proof}

\begin{lemma}[Lattice counting]\label{lem:count}
\begin{enumerate}[label=(\alph*)]
\item For $S\subset\R^3$ and $\eta=\sqrt3\,\pi/L$, $\#(S\cap\Lambda^*)\le L^3(2\pi)^{-3}|S_\eta|$, where $S_\eta$
is the $\eta$-neighbourhood of $S$.
\item For $\kF^{-1}\le D\le 20\kF$ and $L\ge L_0(\kF)$,
$\#\{p\in\Lambda^*:\ |p|\le 20\kF,\ d(p)\le D\}\le CL^3\kF^2D$.
\item For $L\ge L_0(\kF)$ and every $k\in\Lambda^*\setminus\{0\}$,
$\#\{p\notin\BF:\ p-k\in\BF\}\le CL^3\min\{\kF^2|k|,\kF^3\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The cubes of side $2\pi/L$ centred at the points of $S\cap\Lambda^*$ are disjoint and contained in
$S_\eta$; each has volume $(2\pi/L)^3$. (b) follows from (a) since $\eta\le1/\kF$ for large $L$. (c) Such $p$
satisfy $\kF<|p|\le\kF+|k|$, and $\eta\le|k|$ because $|k|\ge2\pi/L$; the $\eta$-neighbourhood of this
shell has volume at most $C\kF^2|k|$ for $|k|\le4\kF$, and the set lies in a ball of radius $\kF$ about
$k$ in any case.
\end{proof}

\subsection{Fields}
For $\varphi:\Lambda^*\to\mathbb C$ with $|\varphi|\le1$ let
\[
 b_\varphi(x)=L^{-3/2}\sum_{p\notin\BF}\varphi(p)e^{ip\cdot x}b_p,\qquad
 c_\varphi(x)=L^{-3/2}\sum_{h\in\BF}\varphi(h)e^{-ih\cdot x}c_h .
\]
By the CAR and by Parseval,
\[
 \norm{b_\varphi(x)}^2=L^{-3}\sum_{p\notin\BF}|\varphi(p)|^2,\qquad
 \int_{\Lambda_L}\norm{b_\varphi(x)\Psi}^2\dd x=\sum_p|\varphi(p)|^2n_p,
\]
and the same holds for $c_\varphi$. On $\cD_N$ all these vectors are finite sums; a field with a
non-square-summable multiplier is first cut off at a finite radius, and all bounds below are uniform in the
cutoff.

\begin{lemma}[Kinetic field estimates]\label{lem:fields}
There is an absolute constant $C$ such that for $\kF\ge2$, $L\ge L_0(\kF)$, normalized $\Psi\in\cD_N$,
$z\in\Lambda_L$ and multipliers $|\varphi_1|,|\varphi_2|\le1$:
\begin{enumerate}[label=(\roman*)]
\item $\int\norm{c_{\varphi_1}(x)b_{\varphi_2}(x+z)\Psi}^2\dd x\le C\kF\lk\,T$;
\item $\int\norm{c_{\varphi_1}(x)c_{\varphi_2}(x+z)\Psi}^2\dd x\le C\kF\lk\,T$;
\item $\int\norm{b_{\varphi_1}(x)b_{\varphi_2}(x+z)\Psi}^2\dd x\le C\kF\lk\,T$ if $\varphi_1(p)=0$ for $|p|>10\kF$;
\item with $B^{\varphi}_q=\sum_{p\notin\BF,\,h\in\BF,\,p-h=q}\varphi_1(h)\varphi_2(p)\,c_hb_p$,
 $\ L^{-3}\sum_{q\in\Lambda^*}\norm{B^\varphi_q\Psi}^2\le C\kF\lk\,T$.
\end{enumerate}
\end{lemma}
\begin{proof}
Decompose the modes of depth $d\le10\kF$ into the shells $S_0=\{d<2/\kF\}$ and
$S_m=\{2^m/\kF\le d<2^{m+1}/\kF\}$ for $1\le m\le\log_2(10\kF^2)$, at most $C\lk$ shells in total. Put $D_m=2^{m+1}/\kF$. On $S_m$ we have
$t_i\ge\kF D_m/4$ (for $m=0$ because $t_i\ge1$), and $\#(S_m\cap\{|p|\le10\kF\})\le CL^3\kF^2D_m$ by
Lemma~\ref{lem:count}. Write $T_m=\sum_{i\in S_m}t_in_i$, and denote by $a^{(m)}$ a field restricted to $S_m$.

For (i), consider $c^{(m)}(x)b^{(m')}(x+z)$ with particles of depth $\le 10\kF$. If $m\le m'$,
\[
 \int\norm{c^{(m)}(x)b^{(m')}(x+z)\Psi}^2\dd x\le\sup_x\norm{c^{(m)}(x)}^2\sum_{p\in S_{m'}}n_p
 \le C\kF^2D_m\frac{4T_{m'}}{\kF D_{m'}}=C\kF\frac{D_m}{D_{m'}}T_{m'} .
\]
If $m>m'$ we use $\norm{c(x)b(y)\Psi}=\norm{b(y)c(x)\Psi}$ and exchange the roles. By the triangle inequality in
$L^2(\dd x)$,
\[
 \Big(\int\norm{c\,b\,\Psi}^2\Big)^{1/2}\le\sum_{m,m'}\big(C\kF2^{-|m-m'|}T_{\max(m,m')}\big)^{1/2}
 \le C\kF^{1/2}\sum_mT_m^{1/2}\le C(\kF\lk)^{1/2}T^{1/2}.
\]
Particles with $|p|>10\kF$ have $t_p\ge50\kF^2$, so with $\norm{c(x)}^2\le L^{-3}\#\BF\le C\kF^3$ their
contribution is at most $C\kF^3T/(50\kF^2)$. This proves (i). (ii) is identical, holes having depth at most
$\kF$. In (iii) the restriction on $\varphi_1$ gives $\norm{b_{\varphi_1}(x)}^2\le C\kF^3$, which handles particles
of $b_{\varphi_2}$ with $|p|>10\kF$ as before. (iv) follows from (i) with $z=0$, since
$c_{\varphi_1}(x)b_{\varphi_2}(x)=L^{-3}\sum_qe^{iq\cdot x}B^\varphi_q$ and by Parseval.
\end{proof}

The estimates hold for $\Psi$-independent multipliers on each field. We use them with
$\varphi(i)=e^{-\tau t_i}$ ($\tau\ge0$), with indicator functions, and with products of these.

\subsection{Density operators}
For $q\ne0$ let $\rho_q=\sum_pa_{p+q}^*a_p$ and
\[
 B_q=\sum_{\substack{p\notin\BF,\,h\in\BF\\ p-h=q}}c_hb_p,\qquad
 D_q=D_q^b-D_q^c,\quad D^b_q=\sum_{p,\,p+q\notin\BF}b_{p+q}^*b_p,\quad D^c_q=\sum_{h,\,h+q\in\BF}c_h^*c_{h+q}.
\]
Then $\rho_q=D_q+B_q^*+B_{-q}$, $D_q^*=D_{-q}$, and $[D_{-q},B_q^*]=0$, because a contraction would create a
particle and a hole with the same momentum. Let $R_1=\kF^{9/10}$ and
\[
 w(q)=4\pi\int_0^{R_1^{-2}}e^{-s|q|^2}\dd s=v(q)\big(1-e^{-|q|^2/R_1^2}\big)\quad(q\ne0),\qquad w(0)=\frac{4\pi}{R_1^2},
\]
and let $W(x)=L^{-3}\sum_qw(q)e^{iq\cdot x}$. As a superposition of periodized heat kernels, $W\ge0$ (it is
the periodization of $\mathrm{erfc}(R_1|x|/2)/|x|$), and $\int W=w(0)$. Put
\[
 P=\frac12\sum_{a\in\{b,c\}}\iint W(x-y)\norm{a(y)a(x)\Psi}^2\dd x\dd y\ \ge0 .
\]

\begin{lemma}[Density shifts]\label{lem:shift}
For $R\ge R_1$, $\kF\ge C$, $L\ge L_0(\kF)$ and normalized $\Psi\in\cD_N$,
$\ L^{-3}\sum_{0<|q|\le2R}\norm{D_q\Psi}^2\le C\big(R^3n+R^2P\big)$.
\end{lemma}
\begin{proof}
Let $\gamma_R(q)=e^{2-|q|^2/(2R^2)}\ge\one_{|q|\le2R}$ and $\Gamma_R(x)=L^{-3}\sum_q\gamma_R(q)e^{iq\cdot x}$, which
is $e^2$ times the periodized heat kernel at time $1/(2R^2)$. Normal ordering $b_p^*b_{p+q}b_{p'+q}^*b_{p'}$ gives
\[
 L^{-3}\sum_q\gamma_R(q)\norm{D^b_q\Psi}^2=\iint\Gamma_R(x-y)\norm{b(y)b(x)\Psi}^2\dd x\dd y
 +L^{-3}\sum_{p\notin\BF}n_p\sum_{q:\,p+q\notin\BF}\gamma_R(q).
\]
The last term is at most $\Gamma_R(0)\sum_{p\notin\BF}n_p$ (the intermediate momentum is restricted, so this
is an inequality), and $\Gamma_R(0)\le CR^3$. The hole part is analogous, with intermediate momenta in
$\BF$. For $s\in[1/(2R^2),1/R^2]\subset[0,R_1^{-2}]$ the heat kernel at time $s$ dominates $2^{-3/2}$ times the
one at time $1/(2R^2)$ pointwise, also after periodization; integrating over this interval in the definition
of $W$ gives $\Gamma_R\le CR^2W$. With $\norm{D_q\Psi}^2\le2\norm{D^b_q\Psi}^2+2\norm{D^c_q\Psi}^2$ the claim
follows.
\end{proof}

\section{Lower bound I: reduction, high transfers, a priori bounds}\label{sec:lower1}

\subsection{Decomposition of the interaction}\label{sec:decomp}
Fix parameters
\begin{equation}\label{eq:params}
 \kF^{1/2}\le Q\le\kF^{2/3},\qquad 0<\delta\le\tfrac12,\qquad R_1=\kF^{9/10},
\end{equation}
and a smooth nondecreasing $\chi_0:\R\to[0,1]$ with $\chi_0=0$ on $(-\infty,0]$ and $\chi_0=1$ on $[1,\infty)$.
Let $\chi(q)=\chi_0\big((|q|/Q-1)/\delta\big)$ and, for $q\ne0$,
\[
 z(q)=v(q)e^{-|q|^2/R_1^2},\qquad u(q)=\chi(q)v(q),
\]
with $z(0)=u(0)=0$. Thus $v=z+w$ on $q\ne0$, and $z=z\one_{|q|\le Q}+(1-\chi)z\one_{|q|>Q}+\chi z$. Set
\begin{equation}\label{eq:Wlow}
 W_{\low}=\frac1{2L^3}\sum_{0<|q|\le Q}z(q)\rho_q^*\rho_q,\qquad
 A^*=\frac1{2L^3}\sum_{q}u(q)\,B_q^*B_{-q}^* .
\end{equation}

\begin{lemma}[The four-form]\label{lem:fourform}
With orderings $a<b$, $i<j$ fixed within each species, and $a,b\notin\BF$, $i,j\in\BF$,
\[
 A^*=\sum_{a<b,\ i<j}A_{abij}\,b_a^*b_b^*c_j^*c_i^*,\qquad
 A_{abij}=L^{-3}\one_{\{a+b=i+j\}}\big[u(a-i)-u(a-j)\big].
\]
\end{lemma}
\begin{proof}
$B_q^*B_{-q}^*=\sum b_p^*c_h^*b_{p'}^*c_{h'}^*$ over $p-h=q$, $p'-h'=-q$, and
$b_p^*c_h^*b_{p'}^*c_{h'}^*=b_p^*b_{p'}^*c_{h'}^*c_h^*$. Hence $A^*=\frac1{2L^3}\sum_{a+b=i+j}u(a-i)\,b_a^*b_b^*c_j^*c_i^*$
over all ordered labels. Collecting the four orderings of each unordered pair and using $u(b-j)=u(a-i)$,
$u(b-i)=u(a-j)$ (since $b-j=i-a$ and $u$ is even) gives the antisymmetrized coefficient.
\end{proof}

The interaction with an even multiplier $m\ge0$ is
\[
 W_m=\frac1{2L^3}\sum_{q\ne0}m(q)\sum_{p,p'}a^*_{p+q}a^*_{p'-q}a_{p'}a_p,
\]
a finite sum in every matrix element between
vectors of $\cD_N$. Writing it in terms of the $f_i$ and normal ordering, one obtains, as quadratic forms on $\cD_N$,
\begin{equation}\label{eq:normalorder}
\begin{split}
 W_m-\av{W_m}_\Phi={}&-\sum_i\sigma_iF_m(i)\,f_i^*f_i
 +\frac1{L^3}\sum_{q\ne0}m(q)\Big[B_q^*B_q+\big(B_q^*D_{-q}+\mathrm{h.c.}\big)\Big]\\
 &+\frac1{2L^3}\sum_{q\ne0}m(q)\big(B_q^*B_{-q}^*+\mathrm{h.c.}\big)
 +\frac1{2L^3}\sum_{q\ne0}m(q):\!D_q^*D_q\!: ,
\end{split}
\end{equation}
where $F_m(p)=L^{-3}\sum_{h\in\BF,\,h\ne p}m(p-h)$ is the exchange potential of the Fermi sea. The two direct
one-body contractions would require $q=0$; the coefficient $2$ of the pair and cubic terms comes from combining
$q$ and $-q$. Moreover $D_q^*D_q-{:}D_q^*D_q{:}=\sum_{p,p+q\notin\BF}b_p^*b_p+\sum_{h,h-q\in\BF}c_h^*c_h$, so that
$\frac1{2L^3}\sum_{q\ne0}m(q):\!D_q^*D_q\!:$ equals $\frac1{2L^3}\sum_{q\ne0}m(q)D_q^*D_q$ minus a one-body operator which
lies between $0$ and $(\frac1{2L^3}\sum_qm(q))\,\cN$ whenever the sum is finite.

\subsection{Reduction}
\begin{proposition}[Reduction]\label{prop:reduction}
Under \eqref{eq:params}, for $\kF\ge C$, $L\ge L_0(\kF,Q,\delta)$ and normalized $\Psi\in\cD_N$,
\begin{multline*}
 \av{H_{N,L}}-E_{\FS}\ge\Big(1-C\frac{\kF\lk}{Q^2}-C\kF^{-1/10}\Big)T+\tfrac12P+\av{W_{\low}}-\av{W_{\low}}_\Phi+\av{A^*+A}\\
 -CL^3\big(\delta\kF^2Q^2+\kF^{3-1/20}\big).
\end{multline*}
\end{proposition}
\begin{proof}
On $N$-particle states, by Lemma~\ref{lem:basic}(b) and the decomposition of $v$,
\[
 \begin{split}
 H-E_{\FS}={}&(T-\cN)+\big[W_{\low}-\av{W_{\low}}_\Phi\big]
 +\Big[\frac1{2L^3}\sum_{Q<|q|<(1+\delta)Q}(1-\chi)z\,\big(\rho_q^*\rho_q-\av{\rho_q^*\rho_q}_\Phi\big)\Big]\\
 &+\big[W_{\chi z}-\av{W_{\chi z}}_\Phi\big]+\big[W_w-\av{W_w}_\Phi\big],
 \end{split}
\]
where the constants $N\sum m(q)/(2L^3)$ cancel at fixed $N$. We estimate the terms one by one.

\emph{(1) Transition shell.} The operators $\rho_q^*\rho_q$ are nonnegative, and
$\av{\rho_q^*\rho_q}_\Phi=\#\{h\in\BF:h+q\notin\BF\}\le CL^3\kF^2|q|$ by Lemma~\ref{lem:count}(c). For $2\pi/L\le c\delta Q$ the
annulus $Q<|q|<(1+\delta)Q$ contains at most $CL^3\delta Q^3$ lattice points, so the transition-shell term is at least
$-CL^3\delta\kF^2Q^2$.

\emph{(2) The multiplier $\chi z$.} Here $L^{-3}\sum_q\chi z\le L^{-3}\sum_qz\le CR_1$, so the exchange one-body
terms in \eqref{eq:normalorder} and the one-body operator from normal ordering $D_q^*D_q$ are bounded by $CR_1n$. Since
$\norm{B\Psi}^2+2\mathrm{Re}\av{B\Psi,D\Psi}+\frac12\norm{D\Psi}^2=\frac12\norm{(2B+D)\Psi}^2-\norm{B\Psi}^2$ and
$\chi z\le 4\pi/Q^2$, Lemma~\ref{lem:fields}(iv) gives
\[
 \av{W_{\chi z}}-\av{W_{\chi z}}_\Phi\ge-CR_1n-\frac{C}{Q^2}\kF\lk T
 +\frac1{2L^3}\sum_q\chi z\,\av{B_q^*B_{-q}^*+\mathrm{h.c.}} .
\]

\emph{(3) The multiplier $w$.} $F_w(p)$ converges uniformly in $p$, as $L\to\infty$, to
$F^\infty_w(p)=\int_{|h|\le\kF}w(p-h)\dmi h$, because $w$ is bounded and Lipschitz and the diagonal term is
$w(0)/L^3$. Since $w$ is a positive superposition of radially decreasing Gaussians, $F_w^\infty$ is radially
nonincreasing; hence $-F^\infty_w(p)\ge-F^\infty_w(\kF)$ for $|p|>\kF$ and $F^\infty_w(h)\ge F^\infty_w(\kF)$ for
$|h|\le\kF$. With charge balance the one-body terms are at least $-o(1)\,n$ as $L\to\infty$. The pair term
$L^{-3}\sum w\norm{B_q\Psi}^2$ is nonnegative. For the $D$-part, adding the zero mode turns
$\frac1{2L^3}\sum_q w(q):\!D_q^*D_q\!:$ into $\frac12\iint W(x-y):\!\rho_e(x)\rho_e(y)\!:$ with the excitation charge
density $\rho_e=b^*b-c^*c$; the zero mode has expectation $\frac{w(0)}{2L^3}\av{:\!D_0^2\!:}=-\frac{w(0)}{2L^3}n$
since $D_0=\cN_+-\cN_-$ vanishes on the physical sector. The mixed-species part of the normal-ordered product
is $-\iint W(x-y)\norm{c(y)b(x)\Psi}^2$, so the expectation of the $D$-part equals
\[
 P-\iint W(x-y)\norm{c(y)b(x)\Psi}^2\dd x\dd y+\frac{w(0)}{2L^3}n\ \ge\ P-\frac{C}{R_1^2}\kF\lk T,
\]
by $\int W=w(0)$ and Lemma~\ref{lem:fields}(i). For the cubic term split $|q|<2R_1$ and dyadic shells
$R\le|q|<2R$, $R=2^jR_1$, $j\ge1$; there $w\le 4\pi\min\{R_1^{-2},R^{-2}\}$. By Cauchy--Schwarz,
Lemma~\ref{lem:fields}(iv) and Lemma~\ref{lem:shift},
\[
 \Big|\frac1{L^3}\sum_qw(q)\,2\mathrm{Re}\av{B_q\Psi,D_{-q}\Psi}\Big|
 \le C\sum_{R}\frac{(\kF\lk T)^{1/2}(R^3n+R^2P)^{1/2}}{R^2},
\]
and the right side is at most $\tfrac12P+C\kF\lk R_1^{-2}T+C(\kF\lk\,Tn/R_1)^{1/2}$. By
Lemma~\ref{lem:basic}(c), $(\kF\lk Tn/R_1)^{1/2}\le C(\lk/R_1)^{1/2}(T+L^3\kF^3)$.

\emph{(4) Four-creation terms.} The multipliers of the pair-creation terms add up to $\chi z+w=u+(1-\chi)w$. The
part with $(1-\chi)w$ has $|q|\le2Q$ and $w\le4\pi/R_1^2$. Using
$\norm{B_q^*\Psi}^2=\norm{B_q\Psi}^2+\av{[B_q,B_q^*]}\le\norm{B_q\Psi}^2+CL^3\kF^2|q|$ and Lemma~\ref{lem:fields}(iv), its
expectation is at most $CR_1^{-2}(\kF\lk T+L^3\kF^2Q^4)$ in absolute value.

\emph{(5) Collecting.} By Lemma~\ref{lem:basic}(c), $n\le CL^3\kF^2+T/\kF$. With \eqref{eq:params},
$R_1n\le CL^3\kF^{29/10}+\kF^{-1/10}T$, $R_1^{-2}L^3\kF^2Q^4\le L^3\kF^{43/15}$ and
$(\lk/R_1)^{1/2}L^3\kF^3\le L^3\kF^{3-1/20}$, which gives the claim.
\end{proof}

\subsection{Exterior algebra}\label{sec:high}
For a $k$-form $Y$ on the excitation modes (an antisymmetric coefficient array) let $L(Y)$ denote exterior
multiplication, $L(Y)=\sum_{i_1<\dots<i_k}Y_{i_1\dots i_k}f^*_{i_1}\cdots f^*_{i_k}$, and let $\iota_i$ be contraction
in the first slot, $(\iota_iY)_{i_2\dots i_k}=Y_{ii_2\dots i_k}$. Distinct exterior basis vectors are orthonormal.
We regard $A$ of Lemma~\ref{lem:fourform} as a four-form and define
\begin{equation}\label{eq:X4}
\begin{gathered}
 X_{abij}=\frac{A_{abij}}{t_a+t_b+t_i+t_j},\qquad A_i^*=L(\iota_iX),\qquad L_{il}=L(\iota_l\iota_iX),\\
 C_0=\sum_{a<b,\,i<j}\frac{|A_{abij}|^2}{t_a+t_b+t_i+t_j},\qquad
 \cE=\sum_{i,l}t_i\norm{L_{il}^*\Psi}^2 .
\end{gathered}
\end{equation}
In $\cE$ the labels $i,l$ run over all excitations. All sums may first be restricted to a finite set of modes
containing the momentum support of $\Psi$; the bounds below do not depend on the restriction (the vacuum sums
pass to the limit by monotone convergence, and each output contraction on a vector of $\cD_N$ stabilizes).

\begin{lemma}\label{lem:exterior}
\begin{enumerate}[label=(\alph*)]
\item $A^*=\sum_it_if_i^*A_i^*$.
\item For every three-form $Y$,
\[
 \{L(Y)^*,L(Y)\}=\norm Y^2+\sum_iL(\iota_iY)L(\iota_iY)^*-\sum_{i<j}L(\iota_j\iota_iY)L(\iota_j\iota_iY)^* .
\]
For every two-form $Y$, $[L(Y)^*,L(Y)]=\norm Y^2-\sum_iL(\iota_iY)L(\iota_iY)^*$.
\item $\sum_it_i\av{\{A_i,A_i^*\}}\le C_0+\cE$, and for every $\theta>0$,
 $\ \theta T+\av{A^*+A}\ge-\theta^{-1}(C_0+\cE)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $\sum_it_if_i^*L(\iota_iX)=L\big(\sum_it_ie_i\wedge\iota_iX\big)$, and $\sum_it_ie_i\wedge\iota_iX$ has coefficients
$(t_a+t_b+t_i+t_j)X_{abij}=A_{abij}$; removing a leg and putting it back in its original position use the same number
of transpositions.
(b) For ordered triples $I,J$ and $S\subset I\cap J$, the terms of $L(e_I)^*L(e_J)$ in which exactly the indices of
$S$ are contracted equal $(-1)^{(3-|S|)^2}L(\iota_Se_J)L(\iota_Se_I)^*$, with $\iota_S$ the iterated contraction in
increasing order: move the contracted indices to the front of both triples, which gives the same sign twice, and
note that each of the $3-|S|$ remaining annihilators passes $3-|S|$ creators. The term with $S=\emptyset$ cancels in
the anticommutator, and the signs for $|S|=1,2,3$ are $+,-,+$. Summing with $\overline{Y_I}Y_J$ gives the identity.
The case of a two-form is the same computation with a commutator.
(c) Apply (b) to $Y=\iota_iX$, drop the negative term and use
$\sum_it_i\norm{\iota_iX}^2=\sum_{a<b,i<j}(t_a+t_b+t_i+t_j)|X_{abij}|^2=C_0$. For the second claim expand
$0\le\sum_i\theta t_i\norm{(f_i+\theta^{-1}A_i^*)\Psi}^2$, use (a) for the cross terms and
$\norm{A_i^*\Psi}^2\le\av{\{A_i,A_i^*\}}$.
\end{proof}

\subsection{The contraction estimate}
\begin{lemma}[Majorant of the cut-off potential]\label{lem:majorant}
Let $U(x)=L^{-3}\sum_qu(q)e^{iq\cdot x}$. There is a periodic function $W_Q\ge|U|$, the periodization of
$C\delta^{-6}Q\big[e^{-Q|x|}/(Q|x|)+(1+Q^2|x|^2)^{-3}\big]$, whose Fourier coefficients satisfy
$0<\widehat W_Q(k)\le C\delta^{-6}(Q^2+|k|^2)^{-1}$; in particular $\int W_Q=\widehat W_Q(0)\le C\delta^{-6}Q^{-2}$.
Moreover $\int|U|^2=L^{-3}\sum_q|u(q)|^2\le C/Q$.
\end{lemma}
\begin{proof}
$U$ is the periodization of $\check u(x)=\int u(k)e^{ik\cdot x}\dmi k$. Since $u=v-(1-\chi)v$ and $(1-\chi)v$ is
supported in $|k|\le2Q$, $|\check u(x)|\le1/|x|+\int_{|k|\le2Q}v\dmi k=1/|x|+4Q/\pi$. Moreover $|x|^6\check u$ is the
inverse transform of $(-\Delta)^3u$, which is integrable: on the transition shell $Q\le|k|\le(1+\delta)Q$ each derivative
of $\chi$ costs $(\delta Q)^{-1}$, giving $\int|\Delta^3u|\dmi k\le C\delta^{-5}Q^{-5}$, and for $|k|\ge(1+\delta)Q$,
$|\Delta^3v|\le C|k|^{-8}$. Hence $|\check u(x)|\le C\delta^{-5}Q^{-5}|x|^{-6}$. Both bounds are dominated by the stated
function (the first on $|x|\le1/Q$, the second on $|x|\ge1/Q$). Its Fourier transform is
$C\delta^{-6}[4\pi/(Q^2+k^2)+Q^{-2}h(k/Q)]$, where $h$, the Fourier transform of $(1+|y|^2)^{-3}=\frac12\int_0^\infty
s^2e^{-s}e^{-s|y|^2}\dd s$, is positive and bounded by $C(1+|\xi|^2)^{-1}$. Periodization preserves the pointwise
bound. Finally, $u$ vanishes for $|q|\le Q$, a dyadic shell of inner radius $r\ge Q$ contains at most $CL^3r^3$
lattice points, and $u\le4\pi/r^2$ there.
\end{proof}

For two outputs and two inputs, \emph{multiplication by $U(x-y)$} between plane waves is the kernel
\begin{equation}\label{eq:Ukernel}
 \av{e_p\otimes e_{p'},U(x-y)\,e_r\otimes e_{r'}}=L^{-3}\one_{\{p+p'=r+r'\}}u(p-r),\qquad e_p(x)=L^{-3/2}e^{ip\cdot x}.
\end{equation}

\begin{proposition}[Contraction estimate]\label{prop:contraction}
Under \eqref{eq:params}, for $\kF\ge C$, $L\ge L_0(\kF,Q,\delta)$ and normalized $\Psi\in\cD_N$,
\[
 \cE\le C\Big(\frac{\kF^2\lk}{Q^4}+\frac{\lkp3}{\delta^{12}Q^2}\Big)T .
\]
\end{proposition}
\begin{proof}
\emph{Structure.} For fixed output labels $o=(i,l)$, $L_{il}^*=\frac12\sum_{a,b}\overline{(\iota_l\iota_iX)_{ab}}\,f_bf_a$
with $a,b$ running over all modes. We keep both orders of the input labels until we split by species; coincidences of
labels may be included, since the antisymmetrized coefficient vanishes there by evenness of $u$ and momentum
conservation. Splitting the difference $u(\cdot)-u(\cdot)$ of the two multipliers of Lemma~\ref{lem:fourform} costs a
factor $2$. A term is \emph{aligned} if the transfer in its multiplier is the momentum difference of the two
outputs (a particle and a hole), and \emph{crossed} otherwise. For the output energy $D_o=t_i+t_l$ and the input
energy $D_\iota$ we use $(D_o+D_\iota)^{-1}=\int_0^\infty e^{-\tau D_o}e^{-\tau D_\iota}\dd\tau$; if $\Xi_\tau(o)$ is the
input vector with the factor $e^{-\tau D_\iota}$ included, Cauchy--Schwarz in $e^{-\tau D_o}\dd\tau$ and $t_i\le D_o$ give
\begin{equation}\label{eq:laplaceCS}
 t_i\Big\|\int_0^\infty e^{-\tau D_o}\Xi_\tau(o)\dd\tau\Big\|^2\le\int_0^\infty e^{-\tau D_o}\norm{\Xi_\tau(o)}^2\dd\tau .
\end{equation}

\emph{Aligned terms.} The output is $(a,h)$ with $q=a-h$, $|q|>Q$, and the input $(b,j)$ ranges over $b-j=-q$. Up
to sign, $\Xi_\tau(o)=L^{-3}u(q)B^{(\tau)}_{-q}\Psi$ with $B^{(\tau)}_{-q}=\sum_{b-j=-q}e^{-\tau(t_b+t_j)}c_jb_b$. By
\eqref{eq:laplaceCS} the aligned part of a dyadic shell $R\le|q|<2R$ is at most
\[
 \frac{C}{R^4}\int_0^\infty m_R(\tau)\Big(\frac1{L^3}\sum_{R\le|q|<2R}\norm{B^{(\tau)}_{-q}\Psi}^2\Big)\dd\tau,\qquad
 m_R(\tau)=\sup_{R\le|q|<2R}\frac1{L^3}\sum_{a-h=q}e^{-\tau(t_a+t_h)} .
\]
For $Q\le R\le4\kF$: since $t_a+t_h=2\lambda_{q,a}+2$, the continuum analogue of $m_R$ is at most
$e^{-2\tau}\min\{C\kF^2R,(16\pi^2R\tau^2)^{-1}\}$ by Lemma~\ref{lem:slices}(c),(d), whose $\tau$-integral is at most
$C\kF$ (split at $\tau=(\kF R)^{-1}$). At fixed $\kF$ and $\tau$ the Riemann sums converge uniformly in $|q|\le8\kF$
(the summand is bounded and Lipschitz away from two spherical boundary layers of volume $O(\kF^2/L)$), and both
sums and integrals are bounded by $C\kF^3e^{-2\tau}$; by dominated convergence $\int_0^\infty m_R\le C\kF$ for
$L\ge L_0$. With Lemma~\ref{lem:fields}(iv) such a shell contributes at most $C\kF^2\lk R^{-4}T$.
For $R>4\kF$ every input particle has $|b|\ge|q|-\kF\ge R/2$. We insert this restriction into the particle field
\emph{before} extending the sum over $q$ to all transfers; then Parseval for the product of the restricted particle
field with the hole field gives
$L^{-3}\sum_q\norm{B^{(\tau)}_{-q}\Psi}^2\le C\kF^3\sum_{|b|\ge R/2}n_b\le C\kF^3T/R^2$. Moreover $t_a+t_h\ge cR^2$ and
$L^{-3}\#\{a-h=q\}\le C\kF^3$, so $m_R(\tau)\le C\kF^3e^{-c\tau R^2}$ and $\int_0^\infty m_R\le C\kF^3R^{-2}$. These shells
contribute $C\kF^6R^{-8}T$. Summing over dyadic $R\ge Q$, the aligned terms are at most $C\kF^2\lk Q^{-4}T$.

\emph{Crossed terms.} Up to permutations, the crossed kernels are \eqref{eq:Ukernel} with output momenta, input
momenta and multiplier
\[
 ((a,b),(h,j),u(a-h)),\qquad ((h,j),(a,b),u(h-a)),\qquad ((a,-h),(j,-b),u(a-j)),
\]
where $a,b$ are particles and $h,j$ holes. Let $Z_\tau(x,y)$ be the corresponding product of the two input fields with
multipliers $e^{-\tau t}$ (and reflections $x\mapsto-x$ where needed) applied to $\Psi$, so that $\Xi_\tau$ is the output
Fourier coefficient of $U(x-y)Z_\tau(x,y)$. For $D=2^m/\kF$, $m\ge1$, let $P_D$ project onto outputs whose larger depth
lies in $[D/2,D)$, the first block being all depths below $2/\kF$. On the range of $P_D$, $D_o\ge cE_D$ with $E_D=\kF D$
for $D\le16\kF$ and $E_D=D^2$ for $D>16\kF$ (for the first block use $t\ge1$). Factoring $U=W_Q^{1/2}(U/W_Q)W_Q^{1/2}$
with $|U/W_Q|\le1$, \eqref{eq:laplaceCS} bounds the contribution of the block by
\[
 \norm{P_DW_QP_D}\int_0^\infty e^{-c\tau E_D}\norm{W_Q^{1/2}Z_\tau}^2\dd\tau
 \le\frac{C}{E_D}\norm{P_DW_QP_D}\,\sup_\tau\norm{W_Q^{1/2}Z_\tau}^2 .
\]
In each fibre of fixed total momentum, Schur's test with the positive kernel $L^{-3}\widehat W_Q$ gives
\[
 \norm{P_DW_QP_D}\le C\delta^{-6}\begin{cases}D\lk,&D\le16\kF,\\ D,&D>16\kF.\end{cases}
\]
Indeed, for $D\le16\kF$ the first output momentum lies in the shell of depth at most $D$, whose intersection with a
ball of radius $r$ contains at most $CL^3D\max(r,D)^2$ lattice points (enlarge by a lattice cube and integrate caps of
area $Cr^2$ over a radial interval of length $O(D)$); the row sum over $|q|\le\max(Q,D)$ is $O(\delta^{-6}D)$ and each
dyadic annulus up to $C\kF$ costs the same. For $D>16\kF$ sum over the ball of radius $CD$. Hence
$\sum_DE_D^{-1}\norm{P_DW_QP_D}\le C\delta^{-6}\lkp2/\kF$.
If the input contains a hole, or two particles both of momentum at most $10\kF$, then Lemmas~\ref{lem:fields}
and~\ref{lem:majorant} give
\[
 \norm{W_Q^{1/2}Z_\tau}^2=\iint W_Q(x-y)\norm{Z_\tau(x,y)}^2\le\Big(\int W_Q\Big)\sup_z\int\norm{Z_\tau(x,x+z)}^2\dd x
 \le\frac{C\kF\lk}{\delta^{6}Q^{2}}T ,
\]
so these crossed terms are at most $C\delta^{-12}\lkp3Q^{-2}T$.

\emph{Two large particle inputs.} These occur only for two-hole outputs, so $D\le2\kF$. For $J=2^m\cdot10\kF$,
$m\ge0$, split the inputs whose larger absolute momentum lies in $[J,2J)$ into the two disjoint rectangles
$\{J\le|a|<2J,\ |b|<2J\}$ and $\{|a|<J,\ J\le|b|<2J\}$; this imposes no condition coupling the two labels within a
rectangle, so each input is a product of two restricted fields. Put the leg in $[J,2J)$ on the right by the CAR. Its
integrated squared norm on $\Psi$ is at most $e^{-c\tau J^2}T/J^2$, and the other field has squared operator norm at
most $L^{-3}\#\{|p|<2J\}\le CJ^3$. Hence $\norm{W_Q^{1/2}Z_{\tau}}^2\le C\delta^{-6}Q^{-2}J\,e^{-c\tau J^2}T$, the time
integral costs $CJ^{-2}$, and summing $\norm{P_DW_QP_D}\le C\delta^{-6}D\lk$ over $D\le2\kF$ gives $C\delta^{-12}\lk
Q^{-2}T\,\kF/J$ for each rectangle. The output vectors of different $J$ overlap, so we sum the square roots (triangle
inequality) before squaring, which gives at most $C\delta^{-12}\lk Q^{-2}T$.
\end{proof}

\subsection{The vacuum term}
\begin{lemma}\label{lem:C0}
Under \eqref{eq:params}, $C_0/L^3$ converges as $L\to\infty$ to
\[
 C_0^\infty=\frac14\int\dm k\iint_{\cL_k^2}\frac{u(k)^2-u(k)u(p+q-k)}{\lambda_{k,p}+\lambda_{k,q}+2}\dmm pq,
\]
and
\[
 \big|C_0^\infty+e_{\ring}[v\one_{|k|>Q}]+e_{\sex}\big|\le C\big(\kF^4Q^{-2}+\kF^2Q+\delta\kF^3+\kF^2Q^{-1}+\kF\big).
\]
Moreover $0\le C_0^\infty\le C\kF^3\log(\kF/Q+2)$.
\end{lemma}
\begin{proof}
Parametrize $a=p$, $i=p-k$, $b=-q$, $j=k-q$; then $a+b=i+j$, $t_a+t_b+t_i+t_j=2(\lambda_{k,p}+\lambda_{k,q}+2)$ and the
exchange transfer is $a-j=p+q-k$. The unrestricted ordered sum counts each determinant four times, so
$C_0/L^3=\frac1{8L^9}\sum_k\sum_{p,q}[u(k)-u(p+q-k)]^2/(S+2)$, $S=\lambda_{k,p}+\lambda_{k,q}$, with $p,q\in\cL_k$ on the
lattice. At fixed $\kF,Q,\delta$ the bounded part converges by Riemann summation, since the boundary consists of
finitely many spheres. For $|k|=r>4\kF$ both $|p+q-k|\ge cr$ and $S\ge cr^2$, and counting the two holes gives a tail
$C\kF^6R^{-3}$ above $R\ge4\kF$, uniformly in $L$. The exchange of the two holes interchanges $k$ and $p+q-k$ and
preserves $S$, which gives the stated formula with prefactor $\frac14$.

To remove the $+2$, use $1/S-1/(S+2)\le2/S^2$, the same symmetry, $|u(k)u(k')|\le\frac12(u(k)^2+u(k')^2)$ and
Lemma~\ref{lem:slices}(e): the cost is at most $C\kF^2\int_Q^{4\kF}r^{-2}\dd r+C\kF^6\int_{4\kF}^\infty r^{-6}\dd r\le
C(\kF^2/Q+\kF)$. Replacing $u$ by $v_{>Q}=v\one_{|k|>Q}$ changes the integrand only where $k$ or $p+q-k$ lies in the
transition shell; both multipliers are bounded by $C/Q^2$ there, and by symmetry and Lemma~\ref{lem:slices}(e) the
change is at most $CQ^{-4}(\delta Q^3)\kF^3Q=C\delta\kF^3$. The resulting expression is
$\frac14\int_{|k|>Q}v^2\iint(\lambda+\lambda)^{-1}-e_{\sex}[v_{>Q}]$, i.e.\ minus the quadratic part of
$e_{\ring}[v_{>Q}]$ minus $e_{\sex}[v_{>Q}]$, which differs from $-e_{\ring}[v_{>Q}]-e_{\sex}$ by at most
$C(\kF^4Q^{-2}+\kF^2Q)$ by Steps 1 and 3 of the proof of Theorem~\ref{thm:split}. Positivity of $C_0^\infty$ is
clear from the sum of squares, and the upper bound follows by dropping the negative product and
Lemma~\ref{lem:slices}(e).
\end{proof}

\subsection{A priori bounds}\label{sec:apriori}
\begin{proposition}[A priori bounds]\label{prop:apriori}
Assume \eqref{eq:params}, that $C(\kF\lk Q^{-2}+\kF^{-1/10})\le\frac18$ in Proposition~\ref{prop:reduction}, and that the prefactor of $T$
in Proposition~\ref{prop:contraction} is at most $\frac1{16}$. Then for $L\ge L_0$ and every normalized
$\Psi\in\cD_N$,
\[
 \av{H_{N,L}}-E_{\FS}\ge\tfrac18T+\tfrac12P+\av{W_{\low}}-\av{W_{\low}}_\Phi-2C_0-CL^3\big(\delta\kF^2Q^2+\kF^{3-1/20}\big).
\]
In particular, if $\av{H_{N,L}}\le E_{\FS}$ then $T+P+\av{W_{\low}}\le CL^3\big(\kF^2Q^2+\kF^3\lk\big)$ for $L\ge L_0$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:exterior}(c) with $\theta=\frac12$ and Proposition~\ref{prop:contraction}:
$\frac12T+\av{A^*+A}\ge-2C_0-2\cE\ge-2C_0-\frac18T$, and insert into Proposition~\ref{prop:reduction}. For the second
claim use $\av{W_{\low}}_\Phi\le\frac1{2L^3}\sum_{0<|q|\le Q}z(q)\,CL^3\kF^2|q|\le CL^3\kF^2Q^2$ and
$C_0\le 2L^3C_0^\infty\le CL^3\kF^3\lk$ for $L\ge L_0$.
\end{proof}

\begin{corollary}[Lower bound of the expected order]\label{cor:rough}
For $\kF\ge C$, $e(\rho)\ge e_{\FS}(\rho)-C\rho\log\rho$.
\end{corollary}
\begin{proof}
Choose $\delta=\frac12$ and $Q=(C_1\kF\lk)^{1/2}$ with $C_1$ so large that the conditions of
Proposition~\ref{prop:apriori} hold. Dropping $T$, $P$ and $\av{W_{\low}}$, the proposition gives
$\av{H_{N,L}}-E_{\FS}\ge-CL^3\kF^2Q^2-2C_0-CL^3\kF^{3-1/20}\ge-CL^3\kF^3\lk$ for $L\ge L_0$. Take the infimum over
$\Psi\in\cD_N$, divide by $L^3$ and use Lemma~\ref{lem:EFS}.
\end{proof}

For the proof of the lower bound we fix
\begin{equation}\label{eq:mainparams}
 Q=\kF^{1/2}\lkp3,\qquad \delta=\lkp{-10},\qquad R_1=\kF^{9/10},
\end{equation}
so that $\kF\lk Q^{-2}=\lkp{-5}$, $\kF^2\lk Q^{-4}=\lkp{-11}$, $\lkp3\delta^{-12}Q^{-2}=\lkp{117}\kF^{-1}$ and
$\delta\kF^2Q^2=\kF^3\lkp{-4}$. Let
\[
 \cS_{\kF,L}=\{\Psi\in\cD_N:\ \norm\Psi=1,\ \av{\Psi,H_{N,L}\Psi}\le E_{\FS}\}.
\]
Since $\Phi\in\cS_{\kF,L}$, the infimum of the energy over $\cD_N$ equals the infimum over $\cS_{\kF,L}$. By
Proposition~\ref{prop:apriori} and Lemma~\ref{lem:basic}(c), every $\Psi\in\cS_{\kF,L}$ satisfies, for $L\ge L_0(\kF)$,
\begin{equation}\label{eq:apriori}
 T\le CL^3\kF^3\lkp6,\qquad n\le CL^3\kF^2\lkp6,\qquad P+\av{W_{\low}}\le CL^3\kF^3\lkp6 .
\end{equation}
\section{Lower bound II: the joint square}\label{sec:lower2}
Throughout this section and the next the parameters are \eqref{eq:mainparams}, and
\[
 \st=1-\lkp{-2},\qquad \cK=\{k\in\Lambda^*:\ \kF^{1/2}\lkp{-1}\le|k|\le Q\},\qquad \alpha_k=\frac{z(k)}{2L^3},
\]
and $W_\cK=\sum_{k\in\cK}\alpha_k\,\rho_k\rho_{-k}$. Since $\rho_k\rho_{-k}=\rho_{-k}^*\rho_{-k}\ge0$ and $\cK=-\cK$, we have
$W_{\low}\ge W_\cK$.

\subsection{Active pairs and the matrix square}\label{sec:active}
Let $\eps_i=\delta\kF^{3/2}\big\lfloor\st e_i/(\delta\kF^{3/2})\big\rfloor$ be the rounded excitation energies; thus
$0\le\eps_i\le\st e_i\le\st t_i$, and $\eps_i\ge\st e_i/2$ whenever $\eps_i>0$. For $k\in\cK$ let
$\cL^L_k=\{p\in\Lambda^*:\ p\notin\BF,\ p-k\in\BF\}$,
\[
 \cA_k=\{p\in\cL^L_k:\ \eps_p>0,\ \eps_{p-k}>0\},\qquad h_p=h_{k,p}=\eps_p+\eps_{p-k}\quad(p\in\cA_k).
\]
Then $\cA_{-k}=-\cA_k$ and $h_{-k,-p}=h_{k,p}$. With $\lambda_{k,p}=\frac12(|p|^2-|p-k|^2)=\frac12(e_p+e_{p-k})$ we have, on active
pairs, $\st\lambda_{k,p}\le h_p\le2\st\lambda_{k,p}$, $0\le 2\st\lambda_{k,p}-h_p\le2\delta\kF^{3/2}$ and
$2\delta\kF^{3/2}\le h_p\le C\kF Q$. For $p\in\cL^L_k$ define the pair operators and the residual density
\begin{gather*}
 b_{k,p}=a^*_{p-k}a_p=f_{p-k}f_p,\qquad R_{k,p}=b_{k,p}+b^*_{-k,-p}\ (p\in\cA_k),\\
 D^{\res}_{-k}=\rho_{-k}-\sum_{p\in\cA_k}R_{k,p},\qquad D^{\res}_k=(D^{\res}_{-k})^* .
\end{gather*}
In $\rho_{-k}=\sum_qa^*_{q-k}a_q$ the terms that annihilate or create a pair of transfer $k$ are exactly the $b_{k,q}$
($q\in\cL^L_k$) and the $b^*_{-k,q-k}=a^*_{q-k}a_q$ with $q\in\BF$, $q-k\notin\BF$; with $q=k-p$ the latter is
$b^*_{-k,-p}$, $p\in\cL^L_k$. $D^{\res}_{-k}$ contains the remaining terms, including those of the inactive pairs. Since
$[a_x^*a_y,a_u^*a_v]=\delta_{yu}a_x^*a_v-\delta_{vx}a_u^*a_y$, a summand of $\rho_{-k}$ can fail to commute with
$b^*_{k,p}=a^*_pa_{p-k}$ only for $q=p$, and with $b_{-k,-p}=a^*_{k-p}a_{-p}$ only for $q=k-p$; both have been removed for
$p\in\cA_k$. Consequently $[D^{\res}_{-k},b^*_{k,p}]=[D^{\res}_{-k},b_{-k,-p}]=0$ for $p\in\cA_k$, and
\[
 [b_{k,p},b^*_{k,q}]=\delta_{pq}\big(1-f^*_pf_p-f^*_{p-k}f_{p-k}\big)\qquad(p,q\in\cL^L_k).
\]
On $\ell^2(\cA_k)$ let $h=\mathrm{diag}(h_p)$, let $\mathbf 1$ be the vector of ones, and
\begin{equation}\label{eq:Xk}
 X_k=\frac12\Big(h^{-1/2}\big(h^2+4\alpha_kh^{1/2}\mathbf 1\mathbf 1^{T}h^{1/2}\big)^{1/2}h^{-1/2}-1\Big),\qquad
 \eta_k=2\alpha_kh^{-1}(1+2X_k)^{-1}\mathbf 1,
\end{equation}
and let $Y_k=X_kR_k+\eta_kD^{\res}_{-k}$, a vector of operators indexed by $\cA_k$. This is the factorization of
\cite{ChristiansenHainzlNam2027}, with the residual density included. An empty active set contributes nothing to the
matrices and leaves the full density in the residual term.

\begin{lemma}[Square identity]\label{lem:square}
As an identity of quadratic forms on $\cD_N$,
\begin{equation}\label{eq:squareid}
 \sum_{k\in\cK}\big(b_k^*hY_k+Y_k^*hb_k+Y_k^*hY_k\big)
 =W_\cK-\sum_{k\in\cK}\big(\alpha_k-\eta_k^Th\eta_k\big)D^{\res}_kD^{\res}_{-k}
 -\sum_{k\in\cK}\sum_{p\in\cA_k}h_p(X_k)_{pp}\,[b_{k,p},b_{k,p}^*],
\end{equation}
where $b_k^*hY_k=\sum_pb^*_{k,p}h_p(Y_k)_p$. Moreover
$\alpha_k-\eta_k^Th\eta_k=\alpha_k/(1+4\alpha_k\mathbf 1^Th^{-1}\mathbf 1)\ge0$, and
\begin{equation}\label{eq:Xentries}
\begin{aligned}
 (X_k)_{pq}&=\frac{2\alpha_k}{\pi}\int_0^\infty\frac{\sqrt t}{(h_p^2+t)(h_q^2+t)}
 \Big(1+4\alpha_k\sum_{r\in\cA_k}\frac{h_r}{h_r^2+t}\Big)^{-1}\dd t\le\frac{2\alpha_k}{h_p+h_q},\\
 (\eta_k)_p&=\frac{2\alpha_k}{\pi}\int_0^\infty\frac{1}{\sqrt t\,(h_p^2+t)}
 \Big(1+4\alpha_k\sum_{r\in\cA_k}\frac{h_r}{h_r^2+t}\Big)^{-1}\dd t\le\frac{2\alpha_k}{h_p}.
\end{aligned}
\end{equation}
In particular $(X_k)_{pq}$ depends on $p,q$ only through $h_p,h_q$, and $(\eta_k)_p$ only through $h_p$.
\end{lemma}
\begin{proof}
\emph{Matrix identities.} We drop the index $k$. By \eqref{eq:Xk},
$(1+2X)h(1+2X)=h+4\alpha\mathbf 1\mathbf 1^T$, and with $A=\frac12(hX+Xh)$ we get
\[
 A+XhX=\alpha\mathbf 1\mathbf 1^T,\qquad (1+2X)h\eta=2\alpha\mathbf 1,\qquad
 \eta^Th\eta=4\alpha^2\mathbf 1^T(h+4\alpha\mathbf 1\mathbf 1^T)^{-1}\mathbf 1=\frac{4\alpha^2s}{1+4\alpha s},
\]
with $s=\mathbf 1^Th^{-1}\mathbf 1$, the last by the Sherman--Morrison formula. This gives the formula for
$\alpha-\eta^Th\eta$.

\emph{Operator identities.} Write $W_\cK=\sum_k\alpha_k(\mathbf 1^TR_k+D^{\res}_{-k})^*(\mathbf 1^TR_k+D^{\res}_{-k})$, i.e.
\[
 W_\cK=\sum_k\Big[\alpha_kR_k^*\mathbf 1\mathbf 1^TR_k+\tfrac12\big(R_k^*(1+2X_k)h\eta_kD^{\res}_{-k}+\mathrm{h.c.}\big)+\alpha_kD^{\res}_kD^{\res}_{-k}\Big].
\]
Under $k\mapsto-k$, $p\mapsto-p$ all matrices are invariant and $R_{-k,-p}=R^*_{k,p}$. In
$\sum_k(b_k^*hX_kR_k+\mathrm{h.c.})$ the terms with one pair creator and one pair annihilator give $2\sum_kb_k^*Ab_k$, and
the corresponding terms of $\sum_kR_k^*AR_k$ give the same plus $\sum_{k,p}A_{pp}[b_{k,p},b^*_{k,p}]$ after reordering the
reflected term. In the two-creator terms the change $(k,p,q)\mapsto(-k,-q,-p)$ replaces $h_pX_{pq}$ by $h_qX_{pq}$ and
leaves the product of creators unchanged, so $h_pX_{pq}$ may be replaced by $A_{pq}$; the two-annihilator terms are the
adjoints. Hence
\[
 \sum_k\big(b_k^*hX_kR_k+\mathrm{h.c.}\big)=\sum_kR_k^*AR_k-\sum_{k,p}A_{pp}[b_{k,p},b^*_{k,p}].
\]
By reflection and the commutation of $D^{\res}_{-k}$ with $b^*_{k,p}$ and $b_{-k,-p}$,
$\sum_kR_k^*h\eta_kD^{\res}_{-k}=\sum_k(b_k^*h\eta_kD^{\res}_{-k}+\mathrm{h.c.})$, which is therefore self-adjoint. Expanding
the left side of \eqref{eq:squareid} with $Y_k=X_kR_k+\eta_kD^{\res}_{-k}$ and inserting these two identities and
$A+XhX=\alpha\mathbf 1\mathbf 1^T$, $(1+2X)h\eta=2\alpha\mathbf 1$ yields \eqref{eq:squareid}.

\emph{Entries.} With $w=h^{1/2}\mathbf 1$ and $G=(h^2+t)^{-1}$ one has
$(h^2+4\alpha ww^T+t)^{-1}=G-4\alpha Gww^TG\,(1+4\alpha w^TGw)^{-1}$. Applying $x^{-1/2}=\pi^{-1}\int_0^\infty t^{-1/2}(x+t)^{-1}\dd t$ and
$x^{1/2}=\pi^{-1}\int_0^\infty t^{-1/2}x(x+t)^{-1}\dd t$ to the perturbed and free squared matrices and conjugating with
$h^{-1/2}$ gives the integral formulas, with nonnegative integrands. Dropping the factor $(1+4\alpha w^TGw)^{-1}\le1$ and using
$2\int_0^\infty s^2((s^2+b^2)(s^2+c^2))^{-1}\dd s=\pi/(b+c)$ gives the bounds.
\end{proof}

\begin{lemma}[Trace formula]\label{lem:tracef}
$\tr(hX_k)=\frac12\tr\big((h^2+4\alpha_kh^{1/2}\mathbf 1\mathbf 1^Th^{1/2})^{1/2}-h\big)=\frac1{2\pi}\int_0^\infty\log\Big(1+4\alpha_k\sum_{p\in\cA_k}\frac{h_p}{h_p^2+t^2}\Big)\dd t$, and
$\tr(hX_k)-\alpha_k\#\cA_k=\frac1{2\pi}\int_0^\infty f\big(4\alpha_k\sum_{p\in\cA_k}\frac{h_p}{h_p^2+t^2}\big)\dd t\le0$.
\end{lemma}
\begin{proof}
The first identity follows from \eqref{eq:Xk} by cyclicity of the trace. Apply
$\int_0^\infty\log\frac{a^2+t^2}{b^2+t^2}\dd t=\pi(a-b)$ ($a,b\ge0$) to the eigenvalues of $h$ and of
$(h^2+4\alpha_kh^{1/2}\mathbf 1\mathbf 1^Th^{1/2})^{1/2}$, and the matrix determinant lemma
$\det(h^2+4\alpha_kh^{1/2}\mathbf 1\mathbf 1^Th^{1/2}+t^2)/\det(h^2+t^2)=1+4\alpha_k\sum_ph_p/(h_p^2+t^2)$. For the second formula use
$\frac1{2\pi}\int_0^\infty\frac{4\alpha h}{h^2+t^2}\dd t=\alpha$.
\end{proof}

\subsection{The square operators and the fermionic remainders}
For an excitation label $i$ and $k\in\cK$ let $Y_k(i)=(Y_k)_p$ if $i=p\in\cA_k$ is the particle of an active pair, or
$i=p-k$ with $p\in\cA_k$ is its hole, and $Y_k(i)=0$ otherwise. Define
\[
 d_i=\sigma_i\sum_{k\in\cK}f^*_{i-\sigma_ik}\,Y_k(i).
\]
For an active pair the two endpoint contributions to $\sum_i\eps_if_i^*d_i$ are $\eps_pf_p^*f_{p-k}^*(Y_k)_p$ and
$-\eps_{p-k}f_{p-k}^*f_p^*(Y_k)_p$, whose sum is $h_pb^*_{k,p}(Y_k)_p$. Counting both endpoints of each active pair thus gives
\begin{equation}\label{eq:ends}
 \sum_i\eps_if_i^*d_i=\sum_{k\in\cK}b_k^*hY_k,\qquad
 \sum_i\eps_i\sum_{k\in\cK}Y_k(i)^*Y_k(i)=\sum_{k\in\cK}Y_k^*hY_k .
\end{equation}
For $\Psi\in\cD_N$ define the two fermionic remainders
\[
 \mathrm{Err}_1(\Psi)=\sum_i\eps_i\av{\{d_i^*,d_i\}}_\Psi-\sum_{k\in\cK}\av{Y_k^*hY_k}_\Psi,\qquad
 \mathrm{Err}_2(\Psi)=\sum_i\eps_i\av{\{d_i^*,A_i^*\}}_\Psi ,
\]
with $A_i^*=L(\iota_iX)$ from \eqref{eq:X4}. The first measures the failure of the canonical commutation relations
for the pair operators, the second the interference between the two families of excitations. The following two
estimates are proved in Section~\ref{sec:fermcorr}.

\begin{proposition}[Bosonic exchange estimate]\label{prop:bos}
For $\kF\ge C$, $L\ge L_0(\kF)$ and all $\Psi\in\cS_{\kF,L}$: $\ |\mathrm{Err}_1(\Psi)|\le CL^3\kF^{5/2}\lkp{152}$.
\end{proposition}

\begin{proposition}[Mixed anticommutator]\label{prop:mix}
For $\kF\ge C$, $L\ge L_0(\kF)$ and all $\Psi\in\cS_{\kF,L}$: $\ |\mathrm{Err}_2(\Psi)|\le CL^3\kF^{11/4}\lkp{84}$.
\end{proposition}

\subsection{The joint completion of squares}
\begin{proposition}[Joint square]\label{prop:joint}
For every normalized $\Psi\in\cD_N$,
\[
 \st T+\av{W_\cK}+\av{A^*+A}\ \ge\ \sum_{k\in\cK}\tr(h_kX_k)-\st^{-1}\big(C_0+\cE\big)-|\mathrm{Err}_1(\Psi)|
 -2\st^{-1}|\mathrm{Err}_2(\Psi)|-n\sum_{k\in\cK}\alpha_k .
\]
\end{proposition}
\begin{proof}
Let $Z_i=\frac{\eps_i}{\st t_i}d_i+\st^{-1}A_i^*$. Then
\[
 0\le\sum_i\st t_i\norm{(f_i+Z_i)\Psi}^2\le\st T+2\mathrm{Re}\sum_i\st t_i\av{f_i\Psi,Z_i\Psi}+\sum_i\st t_i\av{\{Z_i^*,Z_i\}},
\]
since $\norm{Z_i\Psi}^2\le\av{\{Z_i^*,Z_i\}}$. By \eqref{eq:ends} and Lemma~\ref{lem:exterior}(a) the cross terms equal
$2\mathrm{Re}\sum_k\av{b_k^*hY_k}+\av{A^*+A}$; note that $\st t_i$ cancels its own denominator in the cross term with
$A_i^*$, so the full high-transfer term is kept. Furthermore
\[
 \st t_i\{Z_i^*,Z_i\}=\frac{\eps_i^2}{\st t_i}\{d_i^*,d_i\}+\frac{t_i}{\st}\{A_i,A_i^*\}
 +\frac{\eps_i}{\st}\big(\{d_i^*,A_i^*\}+\mathrm{h.c.}\big),
\]
and $\eps_i^2/(\st t_i)\le\eps_i$, $\{d_i^*,d_i\}\ge0$. With Lemma~\ref{lem:exterior}(c),
\[
 \sum_i\st t_i\av{\{Z_i^*,Z_i\}}\le\sum_k\av{Y_k^*hY_k}+|\mathrm{Err}_1|+\st^{-1}(C_0+\cE)+2\st^{-1}|\mathrm{Err}_2| .
\]
On the other hand Lemma~\ref{lem:square} gives
\[
 \av{W_\cK}=2\mathrm{Re}\sum_k\av{b_k^*hY_k}+\sum_k\av{Y_k^*hY_k}+\sum_k(\alpha_k-\eta_k^Th\eta_k)\norm{D^{\res}_{-k}\Psi}^2
 +\sum_{k,p}h_p(X_k)_{pp}\av{[b_{k,p},b^*_{k,p}]}.
\]
The residual term is nonnegative. Since $h_p(X_k)_{pp}\le\alpha_k$ and, at fixed $k$, the active pairs have disjoint
endpoints, $\sum_{p\in\cA_k}h_p(X_k)_{pp}(n_p+n_{p-k})\le\alpha_kn$, so the last term is at least
$\sum_k\tr(h_kX_k)-n\sum_k\alpha_k$. Combining the three displays proves the claim.
\end{proof}

\subsection{From matrix traces to the ring functional}
\begin{proposition}\label{prop:trace}
With the parameters \eqref{eq:mainparams},
\[
 \limsup_{L\to\infty}\Big|\frac1{L^3}\Big(\sum_{k\in\cK}\tr(h_kX_k)-\av{W_{\low}}_\Phi\Big)-e_{\ring}\big[v\one_{\{|k|\le Q\}}\big]\Big|
 \le C\kF^3\,\lkp{-2}\log\lk .
\]
\end{proposition}
\begin{proof}
We use $\av{W_{\low}}_\Phi=\sum_{0<|k|\le Q}\alpha_k\#\cL^L_k$ and Lemma~\ref{lem:tracef}.

\emph{(1) Small transfers.} By Lemma~\ref{lem:count}(c), $\#\cL^L_k\le CL^3\kF^2|k|$ for \emph{all} lattice $k\ne0$,
including $|k|<\kF^{-1}$. A dyadic annulus $s/2<|k|\le s$ contains at most $CL^3s^3$ lattice points, so
$L^{-3}\sum_{0<|k|<\kF^{1/2}/\lk}\alpha_k\#\cL^L_k\le C\kF^2L^{-3}\sum_{0<|k|<\kF^{1/2}/\lk}|k|^{-1}\le C\kF^3\lkp{-2}$.
Using $|f(z)|\le z$ and $\int_0^\infty \QF(k,t)\dd t=\frac\pi2v(k)|\cL_k|/(2\pi)^3$, the same region contributes at most
$C\int_{|k|<\kF^{1/2}/\lk}\kF^2|k|^{-1}\dmi k\le C\kF^3\lkp{-2}$ to $e_{\ring}[v\one_{|k|\le Q}]$.

\emph{(2) Volume limit.} For $k\in\cK$,
$\tr(h_kX_k)-\alpha_k\#\cL^L_k=\frac1{2\pi}\int_0^\infty f\big(\frac{2z(k)}{L^3}\sum_{p\in\cA_k}\frac{h_p}{h_p^2+t^2}\big)\dd t
-\alpha_k\#(\cL^L_k\setminus\cA_k)$. The values of $h_p$ are multiples of $\delta\kF^{3/2}$ in $[2\delta\kF^{3/2},C\kF Q]$, so
the inner sum is a finite combination of the counts $L^{-3}\#\{p\in\cL_k^L:\ \eps_p=\beta,\ \eps_{p-k}=\beta'\}$. These are
counts of lattice points in sets bounded by finitely many spheres centred at $0$ and at $k$, and they converge,
uniformly for $k$ in the annulus $\kF^{1/2}/\lk\le|k|\le Q$, to $(2\pi)^{-3}$ times the volumes of the corresponding
continuum sets; the limiting volumes depend continuously on $k$. Since $|f'|\le1$ and the integrand is bounded by
$C_{\kF}(1+t^2)^{-1}$ (because $h_p\ge2\delta\kF^{3/2}$), $L^{-3}\sum_{k\in\cK}(\cdot)$ converges to
$\int_{\cK_\infty}\Phi(k)\dmi k$, where $\cK_\infty$ is the continuum annulus and $\Phi(k)$ is the same expression with
continuum active sets $\cA^\infty_k$, rounded continuum energies, and $\frac{2z}{L^3}\sum_p\to2z\int\dmi p$.

\emph{(3) Inactive pairs and rounding.} An inactive pair has an endpoint with $\st e<\delta\kF^{3/2}$, hence of depth at
most $2\delta\kF^{1/2}$; so $|\cL_k\setminus\cA^\infty_k|\le C\delta\kF^{5/2}$. Replacing $\cA^\infty_k$ by $\cL_k$ and
$h_p$ by $\tilde h_p=2\st\lambda_{k,p}$ in the argument of $f$ changes the $t$-integral by at most
\begin{multline*}
 Cz(k)\Big[\delta\kF^{5/2}+\int_{\cA^\infty_k}\int_0^\infty\Big|\frac{h_p}{h_p^2+t^2}-\frac{\tilde h_p}{\tilde h_p^2+t^2}\Big|\dd t\dm p\Big]\\
 \le Cz(k)\Big[\delta\kF^{5/2}+\delta\kF^{3/2}\int_{\cL_k}\frac{1}{\st\lambda_{k,p}}\dm p\Big]\le Cz(k)\delta\kF^{5/2},
\end{multline*}
by $|f'|\le1$, $\int_0^\infty h/(h^2+t^2)\dd t=\pi/2$, $|\partial_h\frac h{h^2+t^2}|\le\frac1{h^2+t^2}$,
$h_p,\tilde h_p\ge\st\lambda_{k,p}$ and Lemma~\ref{lem:slices}(b). The term $\frac z2|\cL_k\setminus\cA^\infty_k|/(2\pi)^3$ is
bounded in the same way. Integrated over $|k|\le Q$ this costs $C\delta\kF^{5/2}Q=C\kF^3\lkp{-7}$.

\emph{(4) Frequency rescaling.} Substituting $t=2\st t'$,
\[
 \frac1{2\pi}\int_0^\infty f\Big(2z\int_{\cL_k}\frac{2\st\lambda}{4\st^2\lambda^2+t^2}\dm p\Big)\dd t
 =\frac\st\pi\int_0^\infty f\big(\st^{-1}\QF^{[z]}(k,t')\big)\dd t',
\]
where $\QF^{[z]}$ is \eqref{eq:resp} with $v$ replaced by $z$. From $-\st f(x/\st)=\int_0^xy/(\st+y)\dd y$ we get
$|\st f(x/\st)-f(x)|\le(\st^{-1}-1)|f(x)|$. Moreover
\[
 \int_{|k|\le Q}\frac1\pi\int_0^\infty|f(\QF)|\dd t\dm k\le C\kF^3(1+\log\lk),
\]
by $|f(z)|\le\min\{z,z^2/2\}$, $\QF(k,0)\le C\kF|k|^{-2}$, $\int_0^\infty \QF\dd t\le C\kF^2|k|^{-1}$ and \eqref{eq:freq},
splitting at $|k|=\kF^{1/2}$. Hence replacing $\st$ by $1$ costs $C\kF^3\lkp{-2}\log\lk$.

\emph{(5) $z$ versus $v$.} On $|k|\le Q$, $0\le v-z\le vQ^2/R_1^2=v\kF^{-4/5}\lkp6$. Since
$|f(x)-f(y)|\le|x-y|\min\{1,\max(x,y)\}$ and $x\min\{1,x\}\le 4|f(x)|$ for $x\ge0$, the replacement costs
$C\kF^{-4/5}\lkp6\kF^3(1+\log\lk)$.

Collecting (1)--(5) proves the proposition.
\end{proof}

\subsection{Proof of the lower bound}
\begin{theorem}[Lower bound]\label{thm:lower}
For $\kF\ge C$,
\[
 \liminf_{L\to\infty}\frac{E_{N,L}-E_{\FS}}{L^3}\ \ge\ e_{\ring}+e_{\sex}-C\frac{\kF^3}{\lk}.
\]
\end{theorem}
\begin{proof}
It suffices to bound $\av{H_{N,L}}_\Psi-E_{\FS}$ from below for $\Psi\in\cS_{\kF,L}$. By
Proposition~\ref{prop:reduction} with \eqref{eq:mainparams}, dropping $\frac12P\ge0$ and using $W_{\low}\ge W_\cK$,
\[
 \av{H}-E_{\FS}\ge(1-\eta)T+\av{W_\cK}+\av{A^*+A}-\av{W_{\low}}_\Phi-CL^3\kF^3\lkp{-4},
\]
with $\eta=C(\lkp{-5}+\kF^{-1/10})$ by \eqref{eq:mainparams}. By Proposition~\ref{prop:contraction},
$\cE\le C(\lkp{-11}+\lkp{117}\kF^{-1})T$, so for $\kF\ge C$ we have $(1-\eta)T\ge\st T+\st^{-1}\cE$.
Proposition~\ref{prop:joint}, Propositions~\ref{prop:bos} and~\ref{prop:mix}, \eqref{eq:apriori} and
$\sum_{k\in\cK}\alpha_k\le CQ$ give
\begin{multline*}
 \av{H}-E_{\FS}\ge\sum_{k\in\cK}\tr(h_kX_k)-\av{W_{\low}}_\Phi-\st^{-1}C_0\\
 -CL^3\big(\kF^{11/4}\lkp{84}+\kF^{5/2}\lkp{152}+\kF^3\lkp{-4}\big).
\end{multline*}
The right side does not depend on $\Psi$. Divide by $L^3$ and let $L\to\infty$. By Proposition~\ref{prop:trace} the first
two terms give $e_{\ring}[v\one_{|k|\le Q}]+O(\kF^3\lkp{-2}\log\lk)$. By Lemma~\ref{lem:C0} with \eqref{eq:mainparams},
$-\st^{-1}C_0/L^3\to-\st^{-1}C_0^\infty=e_{\ring}[v\one_{|k|>Q}]+e_{\sex}-(\st^{-1}-1)C_0^\infty+O(\kF^3\lkp{-6})$, and
$(\st^{-1}-1)C_0^\infty\le 2\lkp{-2}\cdot C\kF^3\log(\kF/Q+2)\le C\kF^3\lkp{-1}$. The two ring terms add up to $e_{\ring}$
because their transfer domains are disjoint.
\end{proof}
\section{Fermionic corrections to the square}\label{sec:fermcorr}
In this section we prove Propositions~\ref{prop:bos} and~\ref{prop:mix}. The parameters are \eqref{eq:mainparams},
$\Psi\in\cS_{\kF,L}$, $\kF\ge C$ and $L\ge L_0(\kF)$; in particular \eqref{eq:apriori} holds. We write
$\Sigma_A=\{i\in\Lambda^*:\ d(i)\le A\}$, so that $\#\Sigma_A\le CL^3\kF^2A$ for $\kF^{-1}\le A\le20\kF$
(Lemma~\ref{lem:count}).

The common mechanism is this. The fermionic corrections are commutators of the pair and density operators
of the square, and each commutator is again a translation in momentum space, of the form
$\sum_qc(q)a^*_{q+r}a_q$. A single such term, estimated by its norm, is too large by a factor of the number of
transfers. The remedy is to sum over the endpoint label first, which turns the correction at fixed transfers $k,l$
into a product of two translations by the \emph{same} difference $r=k-l$, and then to use Cauchy--Schwarz in $r$
together with Parseval. For this the coefficients must not depend on $k,l$ in an uncontrolled way, which is
achieved by the energy bins of Lemma~\ref{lem:bins}.

\subsection{Preliminaries}
\paragraph{Active labels.} If $i$ is an endpoint of an active pair at transfer $k\in\cK$, then
\begin{equation}\label{eq:active}
 d(i)\le Q,\qquad t_i\ge\delta\kF^{3/2},\qquad 0<\eps_i\le\min\{t_i,3\kF Q\}.
\end{equation}
Indeed $d(p)+d(p-k)=|p|-|p-k|\le|k|\le Q$; $\eps_i>0$ forces $\eps_i\ge\delta\kF^{3/2}$; and
$\eps_i\le e_i=(|i|+\kF)d(i)\le(2\kF+Q)Q$.

\begin{lemma}[Shift operators]\label{lem:shifts}
Let $\phi,\psi:\Lambda^*\to[-1,1]$ be supported in $\Sigma_{4Q}$ and put, for $r\in\Lambda^*$,
\[
 P_r=\sum_q\phi(q)\psi(q+r)a^*_{q+r}a_q,\qquad S_r=\sum_q\phi(q)\psi(q+r)f^*_{q+r}f_q .
\]
Then, for normalized $\Psi\in\cD_N$,
\[
 \sum_{|r|\le2Q}\big(\norm{S_r\Psi}^2+\norm{S_r^*\Psi}^2\big)+\sum_{0<|r|\le2Q}\big(\norm{P_r\Psi}^2+\norm{P_r^*\Psi}^2\big)
 \le CL^3\kF^2Q\,(n+L^3Q^3),
\]
which is at most $CL^6\kF^{9/2}\lkp{12}$ on $\cS_{\kF,L}$. The same holds for any subset of the transfers $r$.
\end{lemma}
\begin{proof}
Let $\mathsf A(x)=\sum_p\psi(p)e^{ip\cdot x}f_p^*$ and $\mathsf B(x)=\sum_q\phi(q)e^{-iq\cdot x}f_q$. Then
$\mathsf A(x)\mathsf B(x)=\sum_re^{ir\cdot x}S_r$, so by Parseval with the normalized measure $\dd x/L^3$,
\[
 \sum_r\norm{S_r\Psi}^2=\frac1{L^3}\int\norm{\mathsf A(x)\mathsf B(x)\Psi}^2\dd x
 \le\sup_x\norm{\mathsf A(x)}^2\,\frac1{L^3}\int\norm{\mathsf B(x)\Psi}^2\dd x\le\#\Sigma_{4Q}\cdot n .
\]
Exchanging the roles of $\phi$ and $\psi$ gives the bound for $S_r^*$. For $P_r$ split both endpoints by species. For
$r\ne0$ the two equal-species parts are excitation shifts: $a^*_{q+r}a_q=f^*_{q+r}f_q$ for particles and
$=-f^*_qf_{q+r}$ for holes (no scalar arises since $q\ne q+r$). The part with $q\notin\BF$, $q+r\in\BF$ is a product of two
annihilators, $c_{q+r}b_q$, and the same Parseval argument applies. The part with $q\in\BF$, $q+r\notin\BF$ is a pair
creator $\mathsf C_r^*=\sum_q\phi\psi\, b^*_{q+r}c^*_q$, in which each label occurs at most once at fixed $r$; hence
$[\mathsf C_r,\mathsf C_r^*]=\sum_q|\phi\psi|^2(1-f^*_{q+r}f_{q+r}-f^*_qf_q)\le\#\Sigma_{4Q}$ and
$\norm{\mathsf C_r^*\Psi}^2\le\norm{\mathsf C_r\Psi}^2+CL^3\kF^2Q$. There are at most $CL^3Q^3$ transfers. The last
assertion follows from \eqref{eq:apriori}, $Q=\kF^{1/2}\lkp3$ and $L^6\kF^2Q^4=L^6\kF^4\lkp{12}$.
\end{proof}

At $r=0$ a physical shift on holes contains the scalar $\sum_{q\in\BF}\phi\psi$, of order $L^3\kF^2Q$; this is why $r=0$ is
excluded for $P_r$, and it is treated separately below.

\begin{lemma}[Energy bins]\label{lem:bins}
For $\sigma\in\{\pm1\}$ there is an index set $I_\sigma$ with $\#I_\sigma\le C\lkp{52}$, and for $\nu\in I_\sigma$ there are
coefficients $u_\nu(k)$ with $|u_\nu(k)|\le C\lkp{12}$ and masks $\phi_\nu,\psi_\nu,m_\nu,n_\nu:\Lambda^*\to\{0,1\}$
\emph{independent of $k$}, such that for all $k\in\cK$ and all $i$ with $\sigma_i=\sigma$, with $j=i-\sigma k$,
\begin{equation}\label{eq:bins}
 Y_k(i)=\frac{1}{L^3\kF^{5/2}}\sum_{\nu\in I_\sigma}u_\nu(k)\,\phi_\nu(i)\psi_\nu(j)\,\cQ_\nu(k),\qquad
 \cQ_\nu(k)=\sum_qm_\nu(q-k)n_\nu(q)\,a^*_{q-k}a_q .
\end{equation}
Here $\phi_\nu$ is supported in $\Sigma_Q\cap\{\sigma_i=\sigma\}$, $\psi_\nu$ in $\Sigma_Q\cap\{\sigma_i=-\sigma\}$, and either
$m_\nu=n_\nu\equiv1$, or $m_\nu$ and $n_\nu$ are supported in $\Sigma_Q$ on opposite species.
\end{lemma}
\begin{proof}
For an active pair $p\in\cA_k$, inserting $R_{k,q}=a^*_{q-k}a_q+a^*_{-q}a_{k-q}$,
\[
 (Y_k)_p=(\eta_k)_p\rho_{-k}+\sum_{q\in\cA_k}\big((X_k)_{pq}-(\eta_k)_p\big)\big(a^*_{q-k}a_q+a^*_{-q}a_{k-q}\big).
\]
Endpoints of active pairs lie in $\Sigma_Q$ and have rounded energies in
$\{\delta\kF^{3/2},2\delta\kF^{3/2},\dots\}\cap[0,3\kF Q]$, a set of at most $3\kF Q/(\delta\kF^{3/2})=3\lkp{13}$ values. For a
sign $\varsigma$ and a value $\beta$ let $I_{\varsigma,\beta}$ be the indicator of $\{i\in\Sigma_Q:\ \sigma_i=\varsigma,\ \eps_i=\beta\}$.
Partition the row index $p$ by the pair of values $(\beta,\beta')=(\eps_p,\eps_{p-k})$ and the column index $q$ by
$(b,c)=(\eps_q,\eps_{q-k})$. By \eqref{eq:Xentries}, on each such block $(X_k)_{pq}-(\eta_k)_p$ is a constant, and $(\eta_k)_p$ is
constant on each row block; by \eqref{eq:Xentries}, $h\ge2\delta\kF^{3/2}$ and
$\alpha_k\le2\pi/(L^3|k|^2)\le2\pi\lkp2/(L^3\kF)$, these constants are at most $C\lkp{12}/(L^3\kF^{5/2})$.
The row block is $\one\{p\in\cA_k,\ \eps_p=\beta,\ \eps_{p-k}=\beta'\}=I_{+,\beta}(p)I_{-,\beta'}(p-k)$, which for the endpoint
$i$ with $\sigma_i=\sigma$ is $\phi(i)\psi(j)$ with $\phi=I_{\sigma,\cdot}$ and $\psi=I_{-\sigma,\cdot}$. The column block of the direct
translation is $\sum_qI_{-,c}(q-k)I_{+,b}(q)a^*_{q-k}a_q$, i.e.\ $m=I_{-,c}$, $n=I_{+,b}$. In the reflected translation put
$r=k-q$; then $a^*_{-q}a_{k-q}=a^*_{r-k}a_r$ with weight $I_{+,b}(-(r-k))I_{-,c}(-r)$, i.e.\ $m(\cdot)=I_{+,b}(-\cdot)$ and
$n(\cdot)=I_{-,c}(-\cdot)$, again on opposite species since $\BF=-\BF$. The density term has $m=n\equiv1$ and the row
coefficient $(\eta_k)_p$. Absent blocks get coefficient zero. The number of terms is at most $C(\lkp{13})^4$.
\end{proof}

\begin{corollary}\label{cor:strong}
For every $\nu$ and $\Psi\in\cS_{\kF,L}$,
\[
 \sum_{k\in\cK}\norm{\cQ_\nu(k)\Psi}^2\le CL^6\kF^4\lkp{12},\qquad
 \sum_{i}\sum_{k\in\cK}\eps_i\norm{Y_k(i)\Psi}^2\le CL^3\kF^3\lkp{146}.
\]
\end{corollary}
\begin{proof}
For $m=n\equiv1$, $\cQ_\nu(k)=\rho_{-k}$, and $z(k)\ge4\pi e^{-1}/Q^2$ on $\cK$ gives
$\sum_{k\in\cK}\norm{\rho_{-k}\Psi}^2\le CL^3Q^2\av{W_{\low}}\le CL^6\kF^4\lkp{12}$ by \eqref{eq:apriori}. If the masks are
supported on opposite species, $\cQ_\nu(k)$ is either a pair annihilator, and Lemma~\ref{lem:fields}(iv) gives
$\sum_k\norm{\cQ_\nu(k)\Psi}^2\le CL^3\kF\lk T\le CL^6\kF^4\lkp7$, or a pair creator, which adds at most $CL^3\kF^2Q$ per
transfer as in Lemma~\ref{lem:shifts}, in total $CL^6\kF^2Q^4=CL^6\kF^4\lkp{12}$. For the second bound use the
triangle inequality in the weighted space of arrays indexed by $(i,k)$ and Cauchy--Schwarz over the
$C\lkp{52}$ terms of \eqref{eq:bins}: with $\eps_i\le3\kF Q$ and, for each $k$, at most $CL^3\kF^2Q$ labels $i$,
\begin{multline*}
 \sum_{i,k}\eps_i\norm{Y_k(i)\Psi}^2\le C\lkp{104}\frac{\lkp{24}}{L^6\kF^5}\,(\kF Q)(L^3\kF^2Q)\,L^6\kF^4\lkp{12}\\
 =CL^3\kF^2Q^2\lkp{140}.\qedhere
\end{multline*}
\end{proof}

\subsection{Proof of Proposition~\ref{prop:bos}}
Fix $i$, let $\sigma=\sigma_i$, and for $k,l\in\cK$ write $Y_k=Y_k(i)$, $j=i-\sigma k$, $t=i-\sigma l$; thus $j=t$ iff $k=l$.
The $Y_k$ are even operators. From $d_i^*=\sigma\sum_kY_k^*f_j$ and $d_i=\sigma\sum_lf_t^*Y_l$,
\[
 d_i^*d_i=\sum_kY_k^*Y_k-\sum_{k,l}Y_k^*f_t^*f_jY_l,\qquad d_id_i^*=\sum_{k,l}f_t^*Y_lY_k^*f_j .
\]
Commuting $Y_k^*$ to the right of $f_t^*$ and $Y_l$ to the left of $f_j$ in the first double sum yields
\begin{equation}\label{eq:fiveterms}
\begin{split}
 \{d_i^*,d_i\}-\sum_kY_k^*Y_k=\sum_{k,l}\Big(&f_t^*f_j[Y_l,Y_k^*]-[Y_k^*,f_t^*]f_jY_l-Y_k^*f_t^*[f_j,Y_l]\\
 &+f_t^*\big[[Y_l,Y_k^*],f_j\big]+[Y_k^*,f_t^*][f_j,Y_l]\Big).
\end{split}
\end{equation}
The third term is the adjoint of the second after interchanging $k$ and $l$. By \eqref{eq:ends},
$\sum_{i,k}\eps_iY_k(i)^*Y_k(i)=\sum_kY_k^*hY_k$, so $\mathrm{Err}_1$ is $\sum_i\eps_i$ times the expectation of the right side
of \eqref{eq:fiveterms}. We insert \eqref{eq:bins} and estimate each term for fixed $\nu,\mu$ (the indices of $Y_l$ and of
$Y_k^*$); there are $C\lkp{104}$ such pairs, and the coefficients contribute $C\lkp{24}(L^3\kF^{5/2})^{-2}$.

\emph{Commutators of translations.} For $r=k-l$, $[\cQ_\nu(l),\cQ_\mu(k)^*]$ is a physical shift by $r$. Multiplying the
one-body matrices in both orders, its coefficient at input $q$ is
\begin{equation}\label{eq:commcoef}
 m_\mu(q)n_\mu(q+k)n_\nu(q+k)\,m_\nu(q+r)-n_\nu(q)\,m_\nu(q+r-k)m_\mu(q+r-k)\,n_\mu(q+r);
\end{equation}
the first line follows the path $q\mapsto q+k\mapsto q+r$, the second $q\mapsto q-l\mapsto q+r$. For fixed $k$ each of the two
lines is the product of a function of the input $q$ and a function of the output $q+r$, and these functions do not depend
on $r$. If both translations are unrestricted the difference vanishes. Otherwise both endpoints of each line lie in
$\Sigma_{4Q}$, since a masked translation has both endpoints in $\Sigma_Q$ and the other step has length at most $Q$; so
indicators of $\Sigma_{4Q}$ may be inserted. Finally, the commutator of any shift $\sum_qc(q)a^*_{q+r}a_q$ with
$|c|\le2$ with a single field $a_s$ or $a_s^*$ is a single field with coefficient of modulus at most $2$.

\emph{The last two terms.} By the preceding remark, $f_t^*[[Y_l,Y_k^*],f_j]$ and $[Y_k^*,f_t^*][f_j,Y_l]$ have norm at
most $C$ times the product of the two coefficients. Summing $\eps_i\le3\kF Q$ over at most $CL^3\kF^2Q$ labels $i$ and over
$k,l\in\cK$ ($CL^3Q^3$ each), these terms contribute at most
\[
 C\lkp{128}\frac{(\kF Q)(L^3\kF^2Q)(L^3Q^3)^2}{L^6\kF^5}=CL^3\lkp{152}\kF^2 .
\]

\emph{The first term.} Fix $k,\nu,\mu$. The scalar weight multiplying $f_t^*f_j[\cQ_\nu(l),\cQ_\mu(k)^*]$ is
$\eps_iu_\nu(l)\overline{u_\mu(k)}\phi_\nu(i)\psi_\nu(t)\phi_\mu(i)\psi_\mu(j)$. Write $i=j+\sigma k$ and $t=j+\sigma r$, and put
\[
 F_k(j)=\frac{\eps_{j+\sigma k}}{3\kF Q}\phi_\nu(j+\sigma k)\phi_\mu(j+\sigma k)\psi_\mu(j),\qquad |F_k|\le1,
\]
which does not depend on $l$. Summing over $i$ (equivalently over $j$) at fixed $l$, the first term becomes
$3\kF Q\,u_\nu(l)\overline{u_\mu(k)}$ times $\av{S_{\sigma r}P_r}$, where
$S_{\sigma r}=\sum_jF_k(j)\psi_\nu(j+\sigma r)f^*_{j+\sigma r}f_j$ is an excitation shift and $P_r=[\cQ_\nu(l),\cQ_\mu(k)^*]$ is a physical
shift, both with masks independent of $r$ and supported in $\Sigma_{4Q}$. We bound $|u_\nu(l)|\le C\lkp{12}$ \emph{for each
fixed $l$} outside the absolute value and only then sum over $l$, i.e.\ over $r$. For $r\ne0$, Cauchy--Schwarz in $r$ and
Lemma~\ref{lem:shifts} give
\[
 \sum_{r\ne0}|\av{S_{\sigma r}P_r}|\le\Big(\sum_r\norm{S_{\sigma r}^*\Psi}^2\Big)^{1/2}\Big(\sum_{r\ne0}\norm{P_r\Psi}^2\Big)^{1/2}
 \le CL^6\kF^{9/2}\lkp{12},
\]
applied to each of the two lines of \eqref{eq:commcoef}. At $r=0$ both factors are diagonal in the occupation basis, the
first bounded in modulus by $\cN$ and the second by $C\#\Sigma_{4Q}$, so $|\av{S_0P_0}|\le CL^3\kF^2Qn$, which obeys the
same bound. Restoring the coefficients and summing over $k$, $\nu$, $\mu$ and $\sigma$, the first term contributes at most
\[
 C\lkp{128}\frac{(\kF Q)(L^3Q^3)}{L^6\kF^5}L^6\kF^{9/2}\lkp{12}=CL^3\kF^{5/2}\lkp{152}.
\]

\emph{The second and third terms.} Fix $k,\nu,\mu$ and $\sigma=+1$ (the case $\sigma=-1$ is the same with creation and
annihilation interchanged). Then $f_t^*=a_t$, $f_j=a_j^*$, and with $q=t-k=j-l$,
\[
 -[\cQ_\mu(k)^*,a_t]a_j^*=m_\mu(q)n_\mu(q+k)\,a_qa_j^*=-m_\mu(q)n_\mu(q+k)\,a^*_ja_q,
\]
using $q\ne j$ (as $l\ne0$). Multiplied by the remaining weights, which are functions of $j$ and of $q+k$, and summed over
$i$, this is a physical shift $P'_l$ by $l$ with masks independent of $l$ and supported in $\Sigma_{2Q}$, followed by
$\cQ_\nu(l)$. Hence the second term is bounded by
$3\kF Q\,C\lkp{24}(L^3\kF^{5/2})^{-2}\sum_l|\av{P'_l\cQ_\nu(l)}|$, and by Cauchy--Schwarz, Lemma~\ref{lem:shifts} and
Corollary~\ref{cor:strong}, $\sum_l|\av{P'_l\cQ_\nu(l)}|\le CL^6\kF^{9/2}\lkp{12}$. Summing over $k,\nu,\mu$ gives the same
bound as for the first term. The third term is the complex conjugate after relabelling.

Collecting, $|\mathrm{Err}_1(\Psi)|\le CL^3\kF^{5/2}\lkp{152}$. \hfill$\square$

\subsection{Contractions of the four-form at an active label}
For particles $a,b$ and holes $h,j$ write the coefficient of $b_a^*b_b^*c_j^*c_h^*$ in $L(X)$ as
\[
 X(a,b,j,h)=\frac{\one_{\{a+b=h+j\}}\,[u(a-h)-u(a-j)]}{L^3(t_a+t_b+t_h+t_j)} ,
\]
extended to an antisymmetric array. It changes sign under $a\leftrightarrow b$ and under $h\leftrightarrow j$ (on the conservation set
$u(b-j)=u(a-h)$ and $u(b-h)=u(a-j)$). With $L_{il}=L(\iota_l\iota_iX)$ one finds, after symmetrizing,
\begin{equation}\label{eq:orders}
\begin{aligned}
 L_{ab}^*&=\sum_{h,j}\frac{\one_{\{a+b=h+j\}}u(a-h)}{L^3D}\,c_hc_j,\qquad
 L_{hj}^*=-\sum_{a,b}\frac{\one_{\{a+b=h+j\}}u(a-h)}{L^3D}\,b_bb_a,\\
 L_{ah}^*&=\sum_{b,j}\frac{\one_{\{a+b=h+j\}}[u(a-h)-u(a-j)]}{L^3D}\,c_jb_b,\qquad L_{ha}=-L_{ah},
\end{aligned}
\end{equation}
with $D=t_a+t_b+t_h+t_j$. The sign of $L^*_{hj}$ is that of the permutation $(a,b,j,h)\mapsto(h,j,a,b)$; in the first two lines
the two multipliers combine to one by the antisymmetry. We call a term \emph{aligned} if its multiplier is evaluated at the
difference of the two outputs (only the term $u(a-h)$ in $L^*_{ah}$) and \emph{crossed} otherwise. All crossed kernels are,
up to permutations and reflections of momenta, the plane-wave kernel \eqref{eq:Ukernel} of $U(x-y)$, with outputs, inputs
and multiplier
\[
 ((a,b),(h,j),u(a-h)),\qquad((h,j),(a,b),u(h-a)),\qquad((a,-h),(j,-b),u(a-j)).
\]

\begin{lemma}\label{lem:activecontr}
Let $i$ range over labels with $d(i)\le Q$ and $t_i\ge\delta\kF^{3/2}$, and let $0\le\eps_i\le t_i$. Then
\begin{align}
 \sum_{i,l}\eps_i\norm{(\text{aligned part of }L^*_{il}\Psi)\one_{\{|q|\ge R\}}}^2&\le C\lkp{14}\kF^2R^{-4}T\qquad(R\ge Q),
 \label{eq:aligned}\\
 \sum_{i,l}\eps_i\norm{\text{crossed part of }L^*_{il}\Psi}^2&\le C\lkp8\kF^{-1}T,\label{eq:crossed}\\
 \sum_{i}\sum_{J\le|l|<2J}\eps_i\norm{L^*_{il}\Psi}^2&\le C\lk\,\kF^3J^{-5}T\qquad(J\ge10\kF),\label{eq:far}
\end{align}
where $q$ is the aligned transfer. The two parts are estimated separately; the full vector costs at most twice the sum.
\end{lemma}
\begin{proof}
With $D_o=t_i+t_l$ and the input energy $D_\iota$, the Laplace representation and Cauchy--Schwarz give, as in
\eqref{eq:laplaceCS}, $\eps_i\norm{\int_0^\infty e^{-\tau D_o}\Xi_\tau\dd\tau}^2\le\int_0^\infty e^{-\tau D_o}\norm{\Xi_\tau}^2\dd\tau$, and
$e^{-\tau D_o}\le e^{-\tau\delta\kF^{3/2}}$.

\emph{Aligned.} For the output $(a,h)$ with $q=a-h$ the input satisfies $b-j=-q$, and $\Xi_\tau=L^{-3}u(q)B^{(\tau)}_{-q}\Psi$
with multipliers $e^{-\tau t}$ on both input legs. For fixed $q$ the restricted output label has at most $CL^3\kF^2Q$ values and
determines the other. With $|u(q)|\le C/R^2$ and Lemma~\ref{lem:fields}(iv), the sum is at most
\[
 \frac{C}{L^6R^4}(L^3\kF^2Q)(L^3\kF\lk T)\int_0^\infty e^{-\tau\delta\kF^{3/2}}\dd\tau=C\lkp{14}\kF^2R^{-4}T .
\]

\emph{Crossed.} By the table above, for each crossed type $\Xi_\tau(i,l)$ is the output Fourier coefficient of
$U(x-y)Z_\tau(x,y)$, where $Z_\tau$ is the product of the two input fields (with multipliers $e^{-\tau t}$, possibly
reflected) applied to $\Psi$. The output frequencies determine the ordered outputs, so by Bessel's inequality and
$y=x+z$,
\[
 \sum_{i,l}\norm{\Xi_\tau(i,l)}^2\le\iint|U(x-y)|^2\norm{Z_\tau(x,y)}^2\dd x\dd y\le\frac CQ\sup_z\int\norm{Z_\tau(x,x+z)}^2\dd x,
\]
by Lemma~\ref{lem:majorant}. If the input contains a hole, or two particles of momentum at most $10\kF$, the supremum is at
most $C\kF\lk T$ by Lemma~\ref{lem:fields}, and the time integral gives $C(\delta\kF^{3/2})^{-1}$: in total
$C\lk\kF/(Q\delta\kF^{3/2})\,T=C\lkp8\kF^{-1}T$. For two particle inputs with maximum momentum in $[J,2J)$,
$J=2^m\cdot10\kF$, use the two disjoint rectangles of the proof of Proposition~\ref{prop:contraction}: the supremum is at
most $CJe^{-c\tau J^2}T$, dropping $e^{-\tau D_o}$ the time integral is $CJ^{-2}$, and each rectangle costs $CT/(QJ)$; summing
square roots over $J$ gives $CT/(Q\kF)$.

\emph{Large second output.} For $|l|\ge J\ge10\kF$ the label $l$ is a particle, and $i$ must be a hole: two output
particles would have $|i+l|\ge J-\kF-Q>2\kF$, while the total momentum of the two holes is at most $2\kF$. So $(a,h)=(l,i)$,
the other particle satisfies $|b|\in[J-2\kF,2J+2\kF]$, both multipliers are evaluated at transfers in $[J/2,3J]$, and
$D_o\ge cJ^2$. In the crossed term restrict the input particle and the multiplier to this range before using Bessel's
inequality: then $\int|U|^2\le C/J$, the hole field has squared norm at most $C\kF^3$, the particle field has integrated
squared norm at most $CT/J^2$, and the time integral is $CJ^{-2}$; this gives $C\kF^3T/J^5$. For the aligned term
$|u(q)|\le C/J^2$, there are at most $CL^3\kF^3$ outputs for fixed $q$, and the time integral is $CJ^{-2}$, which gives
$C\kF^4\lk T/J^6$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:mix}}
We may cut off the four-form on a large ball in each leg; for $\Psi\in\cD_N$ all matrix elements below stabilize, and the bounds
are independent of the cutoff.

\emph{CAR expansion.} For $j=i-\sigma_ik$, anticommuting $f_j$ through the three creators of $A_i^*$ gives
$\{f_j,A_i^*\}=L_{ij}$. With $d_i^*=\sigma_i\sum_kY_k(i)^*f_j$ this yields
\begin{equation}\label{eq:mixCAR}
 \{d_i^*,A_i^*\}=\sigma_i\sum_{k\in\cK}\big(Y_k(i)^*L_{ij}+[A_i^*,Y_k(i)^*]f_j\big).
\end{equation}

\emph{The first product.} Here $(i,j)$ is an active pair of transfer $k$ with $|k|\le Q$, where $u$ vanishes; so the aligned
part of $L^*_{ij}$ vanishes, and $(i,k)\mapsto(i,j)$ is injective. By \eqref{eq:crossed} and \eqref{eq:apriori},
$\sum_{i,k}\eps_i\norm{L_{ij}^*\Psi}^2\le C\lkp8\kF^{-1}T\le CL^3\kF^2\lkp{14}$. By Lemma~\ref{lem:exterior}(b) for the two-form
$\iota_j\iota_iX$, $\norm{L_{ij}\Psi}^2\le\norm{L_{ij}^*\Psi}^2+\norm{\iota_j\iota_iX}^2$. For fixed outputs $(a,h)$ the remaining hole
$h'$ determines the other particle, and the crossed transfer $a-h'$ determines $h'$, so by $\eps_i\le t_i\le D$ and
Lemma~\ref{lem:majorant},
$\eps_i\norm{\iota_j\iota_iX}^2\le CL^{-6}t_i^{-1}\sum_q|u(q)|^2\le C(L^3Q\delta\kF^{3/2})^{-1}$. Summing over at most $CL^3\kF^2Q$
labels $i$ and $CL^3Q^3$ transfers gives $CL^3\kF^{1/2}Q^3\delta^{-1}=CL^3\kF^2\lkp{19}$. Cauchy--Schwarz with
Corollary~\ref{cor:strong} bounds the contribution of the first product by $CL^3\kF^{5/2}\lkp{83}$.

\emph{The commutator.} By \eqref{eq:bins}, $Y_k(i)^*$ is a combination of $\cQ_\nu(k)^*=\sum_qm_\nu(q-k)n_\nu(q)a^*_qa_r$, $r=q-k\ne q$.
Since $A_i^*$ is odd and the $L_{il}$ are even, the CAR and the contraction rule $[f_q,L(Y)]=L(\iota_qY)$ for two-forms give,
according to the species $(\sigma_q,\sigma_r)$:
\[
\begin{array}{c c l}
 (\sigma_q,\sigma_r)& a^*_qa_r & [A_i^*,a^*_qa_r]\\ \hline
 (+,+)& f_q^*f_r& -L_{ir}f_q^*\\
 (-,-)&-f_r^*f_q& \phantom{-}L_{iq}f_r^*\\
 (+,-)& f_q^*f_r^*& \phantom{-}0\\
 (-,+)& f_qf_r& \phantom{-}L_{iq}f_r-L_{ir}f_q-L(\iota_q\iota_r\iota_iX) .
\end{array}
\]

\emph{Two-form terms.} Each two-form term has the form $\pm L_{il}f^\sharp_pf_j$, where $l$ is one of $q,r$, $p$ is the other one,
and $f^\sharp_p$ is $f_p^*$ or $f_p$. In all cases $p=l+\sigma_lk$ and $k=\sigma_ii+\sigma_jj$, so $(i,l,j)$ determine $k$ and $p$.
Fix $\sigma_i$, an index $\nu$ and a row of the table. The contribution to $\sum_i\eps_i\av{\{d_i^*,A_i^*\}}$ is
\[
 \sum_{i,l}\eps_i\av{L_{il}S_{il}},\qquad S_{il}=\frac{m'(l)}{L^3\kF^{5/2}}\sum_jw_i(j)n'(p)f^\sharp_pf_j ,
\]
with masks $m',n'\in\{m_\nu,n_\nu\}$ and a scalar $w_i(j)=\pm\sigma_i\overline{u_\nu(k)}\phi_\nu(i)\psi_\nu(j)$, $|w_i(j)|\le C\lkp{12}$,
supported where $|i-j|\le Q$. There are $C\lkp{52}$ such sums. Restrict $l$ to a set $\Lambda_l$ such that all possible $p$ lie in
a set of at most $\mathsf D$ elements, and insert its indicator into $n'$. For fixed $i$, the vectors $S_{il}\Psi$, $l\in\Lambda_l$, are
(up to the factor $m'(l)$, of modulus at most one) the Fourier coefficients at the distinct frequencies $\sigma_ii+\sigma_ll$ of
\[
 \Big(\sum_pn'(p)e^{i\sigma_lp\cdot x}f^\sharp_p\Big)\Big(\sum_jw_i(j)e^{-i\sigma_jj\cdot x}f_j\Psi\Big),
\]
since $\sigma_lp-\sigma_jj=\sigma_ll+\sigma_ii$. The first factor has squared norm at most $\mathsf D$ by the CAR, and the second has
integrated squared norm $\sum_j|w_i(j)|^2n_j$ with respect to $\dd x/L^3$. Hence, with $\eps_i\le3\kF Q$ and at most $CL^3Q^3$
labels $i$ for each $j$,
\begin{equation}\label{eq:mixParseval}
 \sum_{i}\sum_{l\in\Lambda_l}\eps_i\norm{S_{il}\Psi}^2\le\frac{C\lkp{24}}{L^6\kF^5}\,\mathsf D\,(\kF Q)(L^3Q^3)\,n
 \le C\lkp{42}\mathsf D,
\end{equation}
using \eqref{eq:apriori}. By Cauchy--Schwarz, the contribution of $\Lambda_l$ is at most
\[
 (C\lkp{42}\mathsf D)^{1/2}\Big(\sum_{i}\sum_{l\in\Lambda_l}\eps_i\norm{L^*_{il}\Psi}^2\Big)^{1/2},
\]
with $i$ satisfying \eqref{eq:active}. We use three sets.
\begin{enumerate}[label=(\roman*)]
\item $d(l)\le2Q$. Then $d(p)\le3Q$ and $\mathsf D=CL^3\kF^2Q$. Since $u$ vanishes below $Q$, \eqref{eq:aligned} with $R=Q$ and
\eqref{eq:crossed} bound the contraction sum by $C(\lkp{14}\kF^2Q^{-4}+\lkp8\kF^{-1})T\le C\lkp2T\le CL^3\kF^3\lkp8$. The
contribution is at most $CL^3\kF^{11/4}\lkp{27}$.
\item $|l|<10\kF$ and $A<d(l)\le2A$ with $A=2^m\cdot2Q$. Then $d(p)\le3A$ and $\mathsf D=CL^3\kF^2A$. For outputs of opposite
species the aligned transfer has length at least $d(l)-d(i)\ge A/2$; for equal species only crossed terms occur. By
\eqref{eq:aligned} with $R=A/2$ and \eqref{eq:crossed} the contraction sum is at most $C\lkp{14}(\kF^2A^{-4}+\kF^{-1})T$, so the
contribution of the shell is at most $C\lkp{31}L^3(\kF^2A^{1/2}+\kF^{7/2}A^{-3/2})$. Summing over $2Q\le A\le10\kF$ gives
$C\lkp{31}L^3(\kF^{5/2}+\kF^{7/2}Q^{-3/2})\le CL^3\kF^{11/4}\lkp{31}$.
\item $J\le|l|<2J$ with $J=2^m\cdot10\kF$. Then $|p|\le3J$ and $\mathsf D=CL^3J^3$, and \eqref{eq:far} gives the contribution
$C(\lkp{42}L^3J^3)^{1/2}(\lk\kF^3J^{-5}L^3\kF^3\lkp6)^{1/2}\le C\lkp{25}L^3\kF^3/J$, whose sum over $J$ is $C\lkp{25}L^3\kF^2$.
\end{enumerate}
Summing over the $C\lkp{52}$ choices gives $CL^3\kF^{11/4}\lkp{83}$.

\emph{The one-form term.} In the row $(-,+)$ the last term is $-L(\iota_q\iota_r\iota_iX)f_j$ with $q$ a hole and $r$ a particle. The
remaining creator has charge $-\sigma_i$ and momentum $\sigma_jj$ by neutrality and momentum conservation of the four-form, so
its label is $j$, and $L(\iota_q\iota_r\iota_iX)f_j=X(\dots)f_j^*f_j$ with a coefficient of modulus at most
$C/(L^3Q^2D)$; the second multiplier $u(i-j)=u(\pm k)$ vanishes. With $\eps_i\le D$ the weighted coefficient, summed over the
masks, is at most $C\lkp{64}/(L^6\kF^{5/2}Q^2)$. Both $q,r$ have depth at most $Q$, being of opposite species at distance $|k|\le Q$.
For each $j$ there are at most $CL^3Q^3$ labels $i$, then $CL^3\kF^2Q$ labels $r$, and $q=r+k$ is fixed. The contribution is at most
\[
 \frac{C\lkp{64}}{L^6\kF^{5/2}Q^2}(L^3Q^3)(L^3\kF^2Q)\,n\le CL^3\kF^{5/2}\lkp{76}.
\]

Collecting the three contributions, $|\mathrm{Err}_2(\Psi)|\le CL^3\kF^{11/4}\lkp{84}$. \hfill$\square$
\section{Upper bound I: tiles, packets and cells}\label{sec:cells}

\subsection{Parameters, tiles, packets and cells}\label{sec:cellsdef}
Fix $\vartheta\in(0,1)$ and $R\ge4$; both stay fixed while $L\to\infty$ and $\kF\to\infty$ and are removed at the end.
Constants $C_{\vartheta,R}$ may depend on them. Let
\[
 Q=\kF^{1/2}\lkp{1000},\qquad \Pi=\kF^{1/2}\lkp{500},
\]
let $\Theta$ be an odd integer with $\Theta\simeq\lkp6$, and choose odd multiples $m=m(L)$ of $\Theta$ with
$\Delta:=2\pi m/L\to\kF^{1/2}\lkp{-4}$ as $L\to\infty$ (take the nearest odd multiple of $\Theta$ to
$L\kF^{1/2}\lkp{-4}/(2\pi)$). In continuum estimates $\Delta$ denotes its limit.

\emph{Tiles.} For $n\in\Z^3$ the tile $\cT_n$ is the set of $(2\pi/L)(mn+u)$ with $u$ in the centred cube
$\{-\frac{m-1}2,\dots,\frac{m-1}2\}^3$; its centre is $\Delta n$ and its diameter is at most $\sqrt3\Delta$. A tile is
\emph{used} if it lies entirely outside or entirely inside $\BF$, all its points have depth at least $\vartheta\kF^{1/2}/2$,
and all have length at most $(R+2)\kF$. Modes in unused tiles stay in the excitation vacuum. A used tile is \emph{high}
if its minimal depth is at least $\Pi$.

\emph{Packets.} In a used particle tile $\cT_n$ and for $l\in(\Z/m\Z)^3$ let
\[
 \phi_{n,l}=m^{-3/2}\sum_ue^{-2\pi il\cdot u/m}e_{(2\pi/L)(mn+u)},
\]
where $e_p$ is the normalized plane wave; in hole tiles use the complex conjugate coefficients. By the finite geometric
series the packets form an orthonormal basis of the span of each tile; they are localized in position on the scale
$2\pi/\Delta$, but no position cutoff is used.

\emph{Cells.} Partition $(\Z/m\Z)^3$ into the $(m/\Theta)^3$ cubes $\mathbf C$ of side $\Theta$ of the regular grid,
identically in all tiles, and let $\Hil_C$ be the span of the packets $\phi_{n,l}$, $n$ used, $l\in\mathbf C$. The spaces
$\Hil_C$ are mutually orthogonal. Translation by $L\Theta/m$ in the coordinate direction $e_c$ multiplies
$e_{(2\pi/L)(mn+u)}$ by $e^{-2\pi iu_c\Theta/m}$ (the centre phase is a multiple of $2\pi$) and therefore shifts the packet
labels by $\Theta e_c$, for particles and, because of the conjugation and the conjugate phase of a hole excitation, also
for holes, including across the periodic boundary of the labels. These translations permute the cells transitively. The
number of cells is
\begin{equation}\label{eq:ncells}
 (m/\Theta)^3=\frac{L^3\Delta^3}{(2\pi)^3\Theta^3},
\end{equation}
which lies between $cL^3\kF^{3/2}\lkp{-30}$ and $CL^3\kF^{3/2}\lkp{-30}$ for large $L$.

\emph{Operators.} $T^+=\sum_ie^+_if_i^*f_i$, where $e^+_i$ is the supremum of $e$ over the tile of $i$; $T^+$ is diagonal in
the packet basis. For four excitations in four tiles, $D^+=e^+_a+e^+_b+e^+_i+e^+_j$ and $D=e_a+e_b+e_i+e_j$; on high tiles
$D\ge c\kF\Pi$ and $D^+-D\le C_R\kF\Delta$. In excitation operators, $H_{N,L}-E_{\FS}$ is the sum of the kinetic excess, the
exchange one-body term $-\sum_i\sigma_iF_v(i)f_i^*f_i$, and the normal-ordered quartic terms, by \eqref{eq:normalorder}
with $m=v$: the number-preserving part
\[
 \mathbb W_{22}=\frac1{L^3}\sum_{q\ne0}v(q)\Big(B_q^*B_q+\tfrac12:\!D_q^*D_q\!:\Big),
\]
the cubic terms (those with $B^*D$ and their adjoints), and the four-creation term $L(W)$ and its adjoint,
where $W$ is the four-form of Lemma~\ref{lem:fourform} with $u$ replaced by $v$. For a cell $C$, $\mathbb W_{22,C}$ and $W_C$
denote the compressions to $\Hil_C$ (all four legs in $\Hil_C$).

\emph{The high four-form.} Let $\mathfrak M$ be the set of products of two particle tiles and two hole tiles that are all
high and such that all four particle--hole distances of tile centres exceed $Q+10\Delta$. Let $W^>$ be the restriction of
$W$ to products in $\mathfrak M$, $W^<=W-W^>$, and $W^>_C,W^<_C$ their compressions. Put
\[
 S_C=\big\|(D^+)^{-1/2}W^>_C\big\|^2,\qquad A_C=-(D^+)^{-1}W^>_C .
\]
Since $D^+$ and the mask of $\mathfrak M$ are constant on tile products, they commute with the compressions.

\subsection{Concentration of the conservation indicator}
The key fact behind the localization is a discrete Fourier estimate on a single product of four tiles. Write
$u,v,w,z$ for the intra-tile indices of the four legs, each in the centred integer cube of side $m$, and let
\[
 I_s(u,v,w,z)=\one_{\{u+v-w-z=ms\}},\qquad s\in\Z^3 .
\]
On a product of tiles with centres $\Delta n_1,\dots,\Delta n_4$, momentum conservation $p_1+p_2=p_3+p_4$ is $I_s$ with
$s=n_3+n_4-n_1-n_2$; it is an integer equation and not a congruence modulo $m$. Since each coordinate of $u+v-w-z$
has modulus at most $2m-2$, a nonempty block requires $s\in\{-1,0,1\}^3$. We apply the packet transform to the four
legs with signs $(+,+,-,-)$ in the exponent (other sign patterns with two of each sign, or all signs reversed, are
obtained by permuting variables), and let $P$ keep exactly the packet coefficients with all four labels in the same
cell. Norms are counting $\ell^2$ norms on ordered arrays.

\begin{lemma}[Packet concentration]\label{lem:packet}
For an absolute constant $C$ and $s\in\{-1,0,1\}^3$, $m\ge3$,
\[
 \norm{(1-P)I_s}^2\le C\,\frac{1+\log\Theta}{\Theta}\,\norm{I_s}^2 .
\]
If $b$ is a function on the support of $I_s$ with $|b-b_0|\le\eps|b_0|$ for a constant $b_0$ and $0\le\eps\le\frac12$, then
$\norm{(1-P)(bI_s)}^2\le C\big(\frac{1+\log\Theta}{\Theta}+\eps^2\big)\norm{bI_s}^2$.
\end{lemma}
\begin{proof}
Everything factorizes over the three coordinates: $I_s$, the packet transform, and $P$ (four labels lie in the same cube
if and only if, in each coordinate, they lie in the same interval of the partition). Hence
$\norm{PI_s}^2/\norm{I_s}^2=\prod_c(1-f_c)$, where $f_c$ is the discarded fraction for the one-dimensional problem in
coordinate $c$, and $1-\prod_c(1-f_c)\le\sum_cf_c$. It suffices to show $f\le C(1+\log\Theta)/\Theta$ in one dimension.

\emph{Counting.} In one dimension, with $c=(m-1)/2$, the number of solutions of $u+v-w-z=m$ is $\binom{m+1}3=(m^3-m)/6$:
measured downwards from $c$, the four deficits are nonnegative integers with sum $m-2$, and the upper constraints are
automatic. By reflection the same holds for $s=-1$, and since each triple $(u,v,w)$ determines one $z$ modulo $m$ in the
interval, the count for $s=0$ is $m^3-2(m^3-m)/6=(2m^3+m)/3$. In all cases $\norm{I_s}^2\ge m^3(1-m^{-2})/6\ge\frac4{27}m^3$.

\emph{Fourier structure.} Eliminate $z=u+v-w-ms$ and let $g(u,v,w)$ be the indicator that $u+v-w-ms$ lies in the
interval. The packet coefficient with labels $l_1,\dots,l_4$ is $m\,\widehat g(l_1-l_4,l_2-l_4,l_4-l_3)$, where $\widehat g$ is the
Fourier transform with normalization $m^{-3}$; the phase $e^{2\pi il_4s}=1$ drops out. Thus the modulus depends only on the
label differences $n=(n_1,n_2,n_3)$, and every difference occurs for all $m$ values of $l_4$. By Parseval,
$\sum_{l}|\text{coefficient}|^2=m^3\sum_n|\widehat g(n)|^2=\sum g^2=\norm{I_s}^2$.

\emph{Decay in each difference.} Fix a coordinate of $n$, say $n_1=\nu\ne0$ in its centred representative. For fixed $v,w$
the set of $u$ with $g=1$ is an interval (the intersection of the original interval with the one obtained by solving the
two inequalities for the eliminated coordinate), and the normalized Fourier coefficient of an interval indicator at
$\nu$ has modulus at most $1/(m|\sin(\pi\nu/m)|)\le1/(2|\nu|)$. Partial Parseval in the other two coordinates gives
$\sum_{n:\,n_1=\nu}|\widehat g(n)|^2\le1/(4\nu^2)$, and the same for $n_2,n_3$.

\emph{Leaving the cell.} For a fixed difference vector $n$, the fraction of $l_4$ for which some $l_4+n_a$ (or $l_4-n_3$) lies
in a different interval than $l_4$ is at most $\sum_a\min(1,|n_a|/\Theta)$, by counting the $|n_a|$ layers at the appropriate face
of each interval, including the periodic boundary. Hence
\[
 \norm{(1-P)I_s}^2\le m^3\sum_{a=1}^3\sum_n|\widehat g(n)|^2\min\Big(1,\frac{|n_a|}\Theta\Big)
 \le 3m^3\sum_{\nu\ne0}\frac{\min(1,|\nu|/\Theta)}{4\nu^2}\le Cm^3\frac{1+\log\Theta}{\Theta},
\]
and the counting bound gives the first claim. For the second write $bI_s=b_0I_s+(b-b_0)I_s$, use the first claim for the
first summand, $\norm{1-P}\le1$ for the second, and $\norm{bI_s}\ge\frac12|b_0|\norm{I_s}$.
\end{proof}

\subsection{Size and continuum value of the high four-form}
\begin{lemma}\label{lem:mass}
For $\kF\ge C_{\vartheta,R}$ and $L\ge L_0$:
\begin{enumerate}[label=(\alph*)]
\item for every cell $C$, $\norm{(D^+)^{-1/2}W_C}^2\le C_{\vartheta,R}\kF^{3/2}\lkp{31}$; hence
$S_C\le C_{\vartheta,R}\kF^{3/2}\lkp{31}$ and $\norm{A_C}^2\le C_{\vartheta,R}\lkp{-469}$;
\item $\limsup_{L\to\infty}L^{-3}\norm{(D^+)^{-1/2}W}^2\le C_{\vartheta,R}\kF^3\lk$, where $W$ is restricted to used tiles, and
\[
 \liminf_{L\to\infty}\frac1{L^3}\norm{(D^+)^{-1/2}W^>}^2\ge-e_{\ring}\big[v\one_{\{|k|>Q\}}\big]-e_{\sex}-CR^{-3}\kF^3-o_{\vartheta,R}(\kF^3).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(b), first claim. Restrict $W$ to used tiles on all four legs; this leaves every $W_C$ unchanged and provides the uniform
gap $D\ge c\vartheta\kF^{3/2}$. Set $p=i+q$, $p'=j-q$, $q'=p-j$ with holes $i,j$ and particles $p,p'$. The squared exterior norm is
one fourth of the sum over ordered labels. Use $[v(q)-v(q')]^2\le2v(q)^2+2v(q')^2$, interchange the holes in the second term,
use $D^+\ge D\ge|j-q|^2-|j|^2$, and enlarge the domain to the depth and radius constraints without tile conditions. At fixed
$\kF$ the normalized sums converge to the corresponding integrals (the gap is uniform and the boundaries are null sets).
For $r=|q|$ the first hole lies within depth $r$ of the Fermi sphere, a set of volume $C\min(\kF^2r,\kF^3)$, and
$\int_{|j|\le\kF<|j-q|}(|j-q|^2-|j|^2)^{-1}\dmi j\le C\kF$ for $r\le4\kF$ and $\le C\kF^3/r^2$ for $r>4\kF$ by
Lemma~\ref{lem:slices}(b). Since used tiles force $r\ge\vartheta\kF^{1/2}$, the integral is at most
$C(\kF^3\int_{\vartheta\kF^{1/2}}^{4\kF}r^{-1}\dd r+\kF^6\int_{4\kF}^\infty r^{-4}\dd r)\le C_\vartheta\kF^3\lk$.

(a) The cell projections (on all four legs) are mutually orthogonal and commute with $D^+$; therefore
$\sum_C\norm{(D^+)^{-1/2}W_C}^2\le\norm{(D^+)^{-1/2}W}^2$ with $W$ restricted to used tiles. The translations by
$L\Theta/m$ permute the cells transitively and leave $W$ invariant by momentum conservation, so all terms on the left are
equal. Dividing by the number \eqref{eq:ncells} of cells gives $C_{\vartheta,R}\kF^{3/2}\lkp{30}\lk$. On high tiles $D^+\ge c\kF\Pi$, so
$\norm{A_C}^2\le S_C/(c\kF\Pi)$.

(b), second claim. On high tiles $0\le D^+/D-1\le C_R\Delta/\Pi=O_R(\lkp{-504})$. Restrict the sum to the quadruples with
$|q|,|q'|\ge Q+20\Delta$, all four depths at least $2\Pi$ and all lengths at most $(R+1)\kF$; this set does not depend on $L$.
Each endpoint moves by at most $\sqrt3\Delta$ within its tile, so every such quadruple lies in a used product in $\mathfrak M$ for
large $L$ and $\kF$. On this set the summand is bounded and the boundary is a null set, so the sums converge to the integral
of $\frac14[v(q)-v(q')]^2D^{-1}$ over the same set, with the measure $\mathrm d^3q\,\mathrm d^3i\,\mathrm d^3j/(2\pi)^9$. We compare with the same integral over the full domain
$\{|i|,|j|\le\kF<|i+q|,|j-q|\}$ with $v_Q=v\one_{|\cdot|>Q}$ in place of $v$. The omitted domain is symmetric under the
unit-Jacobian map $(q,i,j)\mapsto(q',j,i)$, so it suffices to bound the omitted part of the term with numerator
$v_Q(q)^2$: lengths above $(R+1)\kF$ force $|q|\ge R\kF$ and cost $C\kF^6\int_{R\kF}^\infty r^{-4}\dd r\le C\kF^3R^{-3}$; the shell
$Q\le|q|\le Q+20\Delta$ costs $C\kF^3\Delta/Q$; a depth below $2\Pi$ confines one hole or its translate to a shell of volume
$C\kF^2\Pi$ while the reciprocal energy of the other pair integrates to $C\kF$, which costs $C\kF^3\Pi\int_Q^\infty r^{-2}\dd r
=C\kF^3\Pi/Q$; and $|q'|<Q+20\Delta$ confines $j$ to a ball of volume $CQ^3$, which costs $C\kF Q^3\int_Q^\infty r^{-2}\dd r=C\kF Q^2$.
All but the first are $o(\kF^3)$. Finally, with $D=2(\lambda_{q,i+q}+\lambda_{q,q-j})$, the full comparison integral equals
$\frac14\int v_Q^2\iint(\lambda+\lambda)^{-1}-e_{\sex}[v_Q]$ by the symmetry $\sigma$ of Section~\ref{sec:split}, and it is at least
$-e_{\ring}[v\one_{|k|>Q}]-e_{\sex}$ because $f(z)\ge-z^2/2$ and $0\le e_{\sex}[v_Q]\le e_{\sex}$. The relative rounding error
$O_R(\lkp{-504})$ times the mass $O(\kF^3\lk)$ is negligible.
\end{proof}

\subsection{Concentration of the high four-form}
\begin{proposition}[Packet concentration of the high four-form]\label{prop:H4}
For fixed $\vartheta,R$ and $\kF\ge C_{\vartheta,R}$,
\[
 0\le\limsup_{L\to\infty}\frac1{L^3}\Big(\norm{(D^+)^{-1/2}W^>}^2-\sum_CS_C\Big)\le C_{\vartheta,R}\,\kF^3\,\frac{1+\log\lk}{\lkp5}.
\]
\end{proposition}
\begin{proof}
Use particle labels $p,p'$ and hole labels $i,j$, and extend the coefficients of $(D^+)^{-1/2}W^>$ to the full ordered array
\[
 Y_{pp'ij}=\frac{\one_{\mathfrak M}\one_{\{p+p'=i+j\}}}{L^3\sqrt{D^+}}\big[v(p-i)-v(p-j)\big].
\]
The mask $\one_{\mathfrak M}$ and $D^+$ are constant on tile products and invariant under both within-species permutations, and
$Y$ is antisymmetric in both pairs. In any one-body orthonormal basis the squared norm of such an ordered array is four times
that of its exterior coefficients, since diagonals vanish and each unordered pair of pairs occurs four times; this includes
products with repeated tiles. The packet transform acts in the same way on the two legs of each species, so the direct sum of
the block projections $P$ commutes with both permutations and with $D^+$. Consequently
$\norm{(D^+)^{-1/2}W^>}^2-\sum_CS_C=\frac14\norm{(1-P)Y}^2\ge0$.

Split $Y$ into its two terms in the ordered space; we apply Lemma~\ref{lem:packet} to each separately, since a relative
error estimate for the difference would fail near cancellation. On a product in $\mathfrak M$ the transfers $q=p-i$ and
$q'=p-j$ differ from their centre values $q_0,q_0'$ by at most $\sqrt3\Delta$, and $|q_0|,|q'_0|>Q+10\Delta$; since
$|\nabla v(q)|=8\pi/|q|^3$ on the segment from $q_0$ to $q$, which stays at distance at least $|q_0|/2$ from $0$, each multiplier
differs from its centre value by at most $C\Delta/Q$ times that value. The packet signs are $(+,+,-,-)$. By the lemma and
$\norm{x-y}^2\le2\norm x^2+2\norm y^2$,
\[
 \frac1{4L^3}\norm{(1-P)Y}^2\le C\Big(\frac{1+\log\Theta}{\Theta}+\frac{\Delta^2}{Q^2}\Big)\frac1{L^9}
 \sum_{\substack{p+p'=i+j\\ \text{tiles in }\mathfrak M}}\frac{v(q)^2+v(q')^2}{D^+},
\]
and the last sum is at most $C_{\vartheta,R}\kF^3\lk$ in the limit, as in the proof of Lemma~\ref{lem:mass}(b). With
$\Theta\simeq\lkp6$ and $\Delta/Q\to\lkp{-1004}$ this proves the claim.
\end{proof}
\section{Upper bound II: low-transfer cell states}\label{sec:H3}
The parameters are those of Section~\ref{sec:cellsdef}. This section proves the following proposition.

\begin{proposition}[Low-transfer cell states]\label{prop:H3}
For fixed $\vartheta\in(0,1)$ and $R\ge4$, for $\kF\ge C_{\vartheta,R}$ and $L\ge L_0$, there are density matrices $B_C$ on the
fermionic Fock spaces over $\Hil_C$, one for each cell, such that:
\begin{enumerate}[label=(\roman*)]
\item $B_{C'}=\tau B_C\tau^*$ whenever the translation $\tau$ by a multiple of $L\Theta/m$ maps $C$ to $C'$;
\item $B_C$ is supported on the kernel of the excitation charge $\cN_+-\cN_-$ and commutes with the pair parity $(-1)^{\cN_+}$;
\item $B_C$ is supported on states with at most $\lkp{32}$ pairs, occupying only modes of depth in $[\vartheta\kF^{1/2},Q+4\Delta]$;
\item the particle and hole one-body density matrices satisfy $\norm{\gamma_\pm(B_C)}\le\kF^{-1/2}\lkp{5090}$;
\item $\tr(T^+B_C)\le\kF^{3/2}\lkp{31}$;
\item $\displaystyle\limsup_{L\to\infty}\frac1{L^3}\sum_C\tr\Big[\big(T^++\mathbb W_{22,C}+L(W^<_C)+L(W^<_C)^*\big)B_C\Big]
 \le e_{\ring}\big[v\one_{\{|k|\le Q\}}\big]+C\vartheta\kF^3+o_{\vartheta,R}(\kF^3)$.
\end{enumerate}
\end{proposition}

The proof has two comparisons. First, the ground state of a bosonized low-transfer Hamiltonian has the lattice ring energy,
and restricting it to one cell at a time and truncating the number of pairs costs $o(\kF^3)$ per volume. Second, each
reduced state is mapped to the fermionic Fock space of its cell by replacing bosonic collective pair modes by fermion pairs,
and the fermionic and bosonic energies are compared. An empty pair space is understood to give the vacuum.

\subsection{Active tile pairs and the bosonic Hamiltonian}
\paragraph{Tile selection and rounding.}
Take all ordered pairs of a particle tile and a hole tile with both minimal depths at least $\vartheta\kF^{1/2}$ and centre
difference of length at most $Q$. For any two of their points $p\notin\BF$, $i\in\BF$,
$2\vartheta\kF^{1/2}\le d(p)+d(i)=|p|-|i|\le|p-i|\le Q+\sqrt3\Delta$, so every endpoint has depth in $[\vartheta\kF^{1/2},Q+4\Delta]$
and length at most $2\kF$; in particular both tiles are used. Round the energy supremum $e^+$ of each tile upwards to a
multiple of $\kF\Delta$. Group the tile pairs by their centre difference and their two rounded energies; there are at most
$C(Q/\Delta)^3$ differences on the grid $\Delta\Z^3$ and $O(Q/\Delta)$ values of each rounded energy, hence at most $C(Q/\Delta)^5$
groups. Discard each group with fewer than $\kF^{1/2}$ tile pairs. The union of the remaining tile products is the
\emph{active pair set}; each product contains $m^6$ momentum pairs, and reflection $(p,i)\mapsto(-p,-i)$ preserves it.

For an active pair $x=(p,i)$ put $q_x=p-i$ and let $h_x$ be the sum of the two rounded energies. Since $e=(|p|+\kF)d(p)$ has
gradient of size at most $C\kF$ on the ball of radius $2\kF$,
\begin{equation}\label{eq:cellround}
 0\le h_x-(|p|^2-|i|^2)\le C\kF\Delta,\qquad c\vartheta\kF^{3/2}\le|p|^2-|i|^2\le h_x\le C\kF Q,
\end{equation}
where $|p|^2-|i|^2=e_p+e_i\ge\kF(d(p)+d(i))$.

\paragraph{Counting.} For $2\vartheta\kF^{1/2}\le r=|q|\le Q+4\Delta$, even before discarding groups,
\begin{equation}\label{eq:cellcap}
 L^{-3}\#\{x:q_x=q\}\le C\kF^2r,\qquad L^{-3}\sum_{x:\,q_x=q}\frac{1}{|p|^2-|i|^2}\le C\kF .
\end{equation}
Indeed, enlarge to all pairs with transfer $q$ and both depths at least $\vartheta\kF^{1/2}$; the continuum versions follow from
Lemma~\ref{lem:slices}(b),(c), and the lattice sums converge uniformly in $q$ since the integrand of the second is bounded by
$C/(\vartheta\kF^{3/2})$ and Lipschitz away from boundary layers of volume $O(\kF^2/L)$.

\paragraph{Bosonic pair space.} Give the active pair set counting measure, take its $\ell^2$ space with basis $e_x$ and the
symmetric Fock space with annihilators $\beta_x$. With $\mathrm d\Gamma(M)=\sum_{x,y}M_{xy}\beta_x^*\beta_y$, let $h$ be diagonal
with entries $h_x$ and
\[
 D_{xy}=L^{-3}v(q_x)\one_{\{q_x=q_y\}},\qquad Ue_{(p,i)}=e_{(-p,-i)},\qquad X=DU,
\]
\[
 H_{\rm bos}=\mathrm d\Gamma(h+D)+\tfrac12\sum_{x,y}X_{xy}(\beta_x^*\beta_y^*+\beta_y\beta_x).
\]
The involution $U$ is real symmetric and commutes with $h$ and $D$; each transfer block of $D$ is $v(q)/L^3$ times a
matrix of ones, so $D\ge0$, and $X$ is real symmetric with $X_{xy}=L^{-3}v(q_x)\one_{\{q_x=-q_y\}}$. $H_{\rm bos}$ is the
bosonized form of $T^++\mathbb W_{22}+L(W)+L(W)^*$ restricted to active pairs: $D$ is the kernel of
$L^{-3}\sum_qv(q)B_q^*B_q$ and $X$ that of $(2L^3)^{-1}\sum_qv(q)B_q^*B_{-q}^*$ in the pair basis (Section~\ref{sec:interactions}).

\begin{lemma}[Quadratic Hamiltonian]\label{lem:osc}
$H_{\rm bos}$ has a unique ground state, a centred pure quasi-free state of even pair parity, with energy
\begin{equation}\label{eq:Ebos}
 E_{\rm bos}=\tfrac12\tr\big((h^2+2h^{1/2}Dh^{1/2})^{1/2}-h-D\big)
 =\frac1\pi\sum_q\int_0^\infty f\Big(\frac{v(q)}{L^3}\sum_{x:\,q_x=q}\frac{h_x/2}{(h_x/2)^2+t^2}\Big)\dd t .
\end{equation}
Its covariances $\gamma_{xy}=\av{\beta^*_y\beta_x}$ and $\alpha_{xy}=\av{\beta_x\beta_y}$ satisfy
$\alpha\alpha^*=\gamma(1+\gamma)$, $\norm\gamma+\norm\alpha\le C(1+\norm{h^{-1/2}Dh^{-1/2}})$ and
$E_{\rm bos}=\tr((h+D)\gamma)+\mathrm{Re}\tr(X\alpha)$.
\end{lemma}
\begin{proof}
Change modes with the unitary $V=\frac12(1+U)+\frac i2(1-U)$, writing the old column of annihilators as $V$ times the new one.
Since $V^2=U$, $V^T=V$ and $V$ commutes with $h,D$, the number term keeps $h+D$ and the pairing matrix becomes
$V^*X\overline V=DU^2=D$. In the Schr\"odinger representation of the new modes, $\beta=(x+i\pi)/\sqrt2$ with $\pi=-i\nabla_x$,
the Hamiltonian is $\frac12(\pi^Th\pi+x^T(h+2D)x)-\frac12\tr(h+D)$. Its ground state is the Gaussian
$\exp(-x^T\mathsf Rx/2)$ with $\mathsf R=h^{-1/2}(h^2+2h^{1/2}Dh^{1/2})^{1/2}h^{-1/2}$, which satisfies $\mathsf Rh\mathsf R=h+2D$, and its
energy is $\frac12\tr(h^{1/2}\mathsf Rh^{1/2})-\frac12\tr(h+D)$, the first expression in \eqref{eq:Ebos}. It is even and unique.
For the second expression apply $\int_0^\infty\log\frac{s^2+b^2}{s^2+c^2}\dd s=\pi(b-c)$ to the eigenvalues; on each transfer
block, $\det(s^2+h^2+2h^{1/2}Dh^{1/2})/\det(s^2+h^2)=1+\frac{2v(q)}{L^3}\sum_{q_x=q}\frac{h_x}{s^2+h_x^2}$ by the rank-one
determinant formula, $\int_0^\infty h/(s^2+h^2)\dd s=\pi/2$ accounts for $\tr D$, and $s=2t$.
Since $0\le D\le\norm{h^{-1/2}Dh^{-1/2}}h$, operator monotonicity of the square root gives
$1\le\mathsf R\le(1+2\norm{h^{-1/2}Dh^{-1/2}})^{1/2}$. In an orthonormal eigenbasis of $\mathsf R$ with eigenvalue $b$ the position and
momentum variances are $1/(2b)$ and $b/2$ and the symmetrized mixed covariance vanishes, so the normal and anomalous
entries are $(b+b^{-1}-2)/4$ and $(b^{-1}-b)/4$; the square of the second is $u(1+u)$ for the first, $u$. Returning to the
original modes conjugates $\gamma$ and $\alpha$ by unitaries, which preserves the norms and $\alpha\alpha^*=\gamma(1+\gamma)$.
The last identity is the expectation of $H_{\rm bos}$.
\end{proof}

\subsection{Comparison with the continuum}
\begin{lemma}\label{lem:celllimit}
$\displaystyle\limsup_{L\to\infty}\frac{E_{\rm bos}}{L^3}\le e_{\ring}[v\one_{|q|\le Q}]+C\vartheta\kF^3+o_{\vartheta}(\kF^3)$.
\end{lemma}
\begin{proof}
\emph{Removing tile conditions.} Since $f(0)=0$ and $f$ is decreasing on $[0,\infty)$, restricting the inner sums in
\eqref{eq:Ebos} to $r=|q|\le Q-4\Delta$ and to pairs with both depths at least $\vartheta\kF^{1/2}+4\Delta$ can only raise the energy.
Every such momentum pair meets the tile criteria (moving within a tile changes a depth by at most $\sqrt3\Delta$ and the centre
difference by at most $\sqrt3\Delta$), so only the pairs of discarded groups are missing from the restricted sum.
Restoring them, with their rounded energies, changes the energy per volume by at most
\[
 \frac{C}{\vartheta^2\kF}L^{-6}\kF^{1/2}\Big(\frac Q\Delta\Big)^5m^6=C_\vartheta\kF^{-1/2}\Big(\frac Q\Delta\Big)^5\Big(\frac{\Delta}{2\pi}\Big)^6
 \le C_\vartheta\kF^{5/2}\lkp{5000},
\]
using $|f'|\le1$, $v(q)\le C/(\vartheta^2\kF)$, $\int_0^\infty\frac{h/2}{(h/2)^2+t^2}\dd t=\frac\pi2$, at most $\kF^{1/2}$ discarded tile pairs
per group, and $m^6/L^6=(\Delta/2\pi)^6$.

\emph{Removing the rounding.} Let $\lambda=(|p|^2-|i|^2)/2$. By \eqref{eq:cellround} and $\int_0^\infty|\partial_b\frac b{b^2+t^2}|\dd t\le\frac\pi{2b}$,
\[
 \int_0^\infty\Big|\frac{h_x/2}{(h_x/2)^2+t^2}-\frac{\lambda}{\lambda^2+t^2}\Big|\dd t\le\int_\lambda^{h_x/2}\frac{\pi}{2b}\dd b\le\frac{C\kF\Delta}\lambda .
\]
By \eqref{eq:cellcap} both arguments of $f$ are at most $C\kF/r^2$, and
\[
 |f(x)-f(y)|\le|x-y|\min(1,\max(x,y)).
\]
Again by \eqref{eq:cellcap} the change per volume is at most $C\kF^2\Delta L^{-3}\sum_q|q|^{-2}\min(1,\kF/|q|^2)$, whose upper
limit is at most
$C\kF^2\Delta\int_0^\infty\min(1,\kF/r^2)\dd r=C\kF^{5/2}\Delta=C\kF^3\lkp{-4}$.

\emph{Volume limit and the remaining boundary layers.} No tile condition remains, and the sums converge to the continuum
integrals with the depth threshold $\vartheta\kF^{1/2}+4\Delta$ and $r\le Q-4\Delta$ (the boundaries are null sets, the energy gap is
uniform, and the integrands are dominated by $C_{\vartheta,\kF}(1+t^2)^{-1}$). Restoring the pairs below the depth threshold, which
at fixed $q$ lie in two spherical layers of volume $C\kF^2(\vartheta\kF^{1/2}+4\Delta)$, costs at most
$C\kF^2(\vartheta\kF^{1/2}+4\Delta)\int_0^\infty\min(1,\kF/r^2)\dd r\le C(\vartheta+\lkp{-4})\kF^3$, using $|f'(z)|\le\min(1,z)$ and the bound
$C\kF/r^2$ on the response; the radial measure cancels the factor $r^{-2}$ of $v$. The transfer shell
$Q-4\Delta<r\le Q$ costs $C\kF^2\int_{Q-4\Delta}^Qr\min(1,\kF/r^2)\dd r\le C\kF^3\Delta/Q$. All these bounds are absolute, so the
restricted energy, which dominates $E_{\rm bos}$, is within $C\vartheta\kF^3+o(\kF^3)$ of $e_{\ring}[v\one_{|q|\le Q}]$.
\end{proof}

\subsection{Restriction to cells}
\paragraph{Weighted norms.} By \eqref{eq:cellcap}, the nonzero eigenvalue of each transfer block of $h^{-1/2}Dh^{-1/2}$ is
$L^{-3}v(q)\sum_{q_x=q}h_x^{-1}\le C\kF/r^2\le C_\vartheta$, and
\begin{equation}\label{eq:cellhs}
\begin{split}
 \norm{h^{-1/2}D}_\HS^2=\norm{h^{-1/2}X}_\HS^2&=\sum_q\frac{v(q)^2}{L^6}\#\{x:q_x=q\}\sum_{q_x=q}\frac1{h_x}\\
 &\le C\kF^3\sum_{2\vartheta\kF^{1/2}\le|q|\le Q+4\Delta}v(q)^2|q|\le C_\vartheta L^3\kF^3(1+\log\lk),
\end{split}
\end{equation}
since each dyadic shell of transfers contributes $O(L^3)$. By Lemma~\ref{lem:osc}, $\norm\gamma+\norm\alpha\le C_\vartheta$. Since
the vacuum has energy zero and $D\ge0$,
\[
 \tr(h\gamma)\le|\tr(X\alpha)|\le\norm{h^{-1/2}X}_\HS\norm{h^{1/2}\alpha}_\HS,\qquad
 \norm{h^{1/2}\alpha}_\HS^2=\tr\big(h\gamma(1+\gamma)\big)\le C_\vartheta\tr(h\gamma),
\]
hence $\tr(h\gamma)\le C_\vartheta L^3\kF^3(1+\log\lk)$, and also $\norm{h^{1/2}\gamma}_\HS^2\le C_\vartheta\tr(h\gamma)$.

\paragraph{Partial traces.} In an active tile product use the tensor products of particle and hole packets, and let $P_C$ project
onto the span of those products whose two labels both lie in $C$. The $P_C$ are mutually orthogonal and commute with $h$;
$\sum_CP_C\le1$ (a pair can occupy two cells). For each $C$ the pair space is $\mathrm{ran}P_C\oplus\ker P_C$, the symmetric Fock
space factorizes accordingly, and the partial trace of the ground state over the second factor is a quasi-free state with
covariances $P_C\gamma P_C$ and $P_C\alpha\overline{P_C}$ (the anomalous covariance transforms by congruence). A spatial
translation multiplies a pair mode by the phase of $q_x$; $D$ couples equal and $X$ opposite transfers, so $H_{\rm bos}$ is
translation invariant, and by uniqueness so is its ground state. Translations by $L\Theta/m$ shift both packet labels by
$\Theta$ and permute the cells transitively; hence the reduced states of different cells are translates of each other.

\paragraph{Localization error.} Compress $h,D$ by $P_C$ on both sides and $X$ by $P_C$ and $\overline{P_C}$, and let $H_C^{\rm bos}$ be
the corresponding quadratic Hamiltonian. Since $\sum_CP_ChP_C\le h$, the sum of the cell energies in the reduced states
exceeds $E_{\rm bos}$ by at most $-\tr(D'\gamma)-\mathrm{Re}\tr(X'\alpha)$, with
\[
 D'=D-\sum_CP_CDP_C,\qquad X'=X-\sum_CP_CX\overline{P_C}.
\]
In packet coordinates $D'$ and $X'$ consist of the entries whose four labels do not all lie in one cell. On each ordered product
of four tiles, $D$ is $L^{-3}v(p-i)$ times the conservation indicator of $p-i-p'+i'=0$ with packet signs $(+,-,-,+)$, and $X$ the
same for $p-i+p'-i'=0$ with signs $(+,-,+,-)$; $h^{-1/2}$ is constant there, and $v(p-i)$ has relative oscillation
$O_\vartheta(\Delta/\kF^{1/2})$ since $|p-i|\ge2\vartheta\kF^{1/2}$. Lemma~\ref{lem:packet} on every product and \eqref{eq:cellhs} give
\begin{multline*}
 \norm{h^{-1/2}D'}_\HS^2+\norm{h^{-1/2}X'}_\HS^2\le C_\vartheta\Big(\frac{1+\log\Theta}\Theta+\frac{\Delta^2}{\kF}\Big)L^3\kF^3(1+\log\lk)\\
 \le C_\vartheta\lkp{-5}L^3\kF^3(1+\log\lk),
\end{multline*}
so the localization error is at most
$\norm{h^{-1/2}D'}_\HS\norm{h^{1/2}\gamma}_\HS+\norm{h^{-1/2}X'}_\HS\norm{h^{1/2}\alpha}_\HS\le C_\vartheta\lkp{-5/2}L^3\kF^3(1+\log\lk)$.
By \eqref{eq:ncells}, translation invariance and \eqref{eq:cellround}, each reduced state satisfies
\begin{equation}\label{eq:celllocal}
 \av{\mathrm d\Gamma(h)}\le C_\vartheta\kF^{3/2}\lkp{30}(1+\log\lk),\qquad \av{\cN}\le C_\vartheta\lkp{30}(1+\log\lk),
\end{equation}
where now $\cN$ counts the bosons of one cell.

\subsection{Collective modes, moments and truncation}
\paragraph{Collective modes.} Consider the subspace $\cG$ of arrays on the active pair set that, in every group, take the same value
at corresponding intra-tile positions of all tile pairs of the group. $\cG$ is invariant under $h$ and $U$, and it contains the
range of $D$, since $q_x$ depends only on the group and the intra-tile positions. Hence $\cG^\perp$ is $h$-invariant and annihilated
by $D$ and $X$, $H_{\rm bos}$ acts there as $\mathrm d\Gamma(h)$, and the ground state is the vacuum on $\cG^\perp$. The packet transforms act
identically on all tile pairs of a group, so $P_C$ preserves $\cG$, and the reduced state of a cell is the vacuum on
$\mathrm{ran}P_C\cap\cG^\perp$. An orthonormal basis of $\mathrm{ran}P_C\cap\cG$ is obtained by fixing a group and two packet labels in $C$
and summing the corresponding pair vectors over the tile pairs of the group, divided by the square root of the group size. Viewed
as matrices $C_j$ with particle rows and hole columns, these vectors have disjoint supports; within a group a particle tile is
matched with at most one hole tile, so each $C_j$ is a partial permutation divided by at least $\kF^{1/4}$, and has a definite
$h$-energy. Thus
\begin{equation}\label{eq:cellmode}
 \#\{j\}\le C(Q/\Delta)^5\Theta^6\le C\lkp{5056},\qquad\norm{C_j}_\HS=1,\qquad\norm{C_j}_{\rm op}\le\kF^{-1/4}.
\end{equation}

\paragraph{Moments.} For each fixed $s\in\mathbb N$,
\begin{equation}\label{eq:cellmoment}
 \av{(1+\cN)^s}\le C_{\vartheta,s}\big[\lkp{30}(1+\log\lk)\big]^s .
\end{equation}
Indeed, the reduced state is quasi-free, so expectations of products of fields are sums over pairings. Expand $(1+\cN)^s$ in the
normal-ordered falling factorials $\sum_{j_1,\dots,j_k}\beta^*_{j_1}\cdots\beta^*_{j_k}\beta_{j_k}\cdots\beta_{j_1}$, $k\le s$. Each pairing gives
a union of cycles, and each cycle the trace of a product of the covariances $P_C\gamma P_C$, $P_C\alpha\overline{P_C}$ (possibly transposed
or conjugated). Their operator norms are at most $C_\vartheta$, and
$\norm{P_C\gamma P_C}_\HS^2+\norm{P_C\alpha\overline{P_C}}_\HS^2\le\tr(P_C(\gamma^2+\alpha\alpha^*)P_C)\le C_\vartheta\tr(P_C\gamma P_C)$. Bounding two factors
of each cycle in Hilbert--Schmidt norm and the others in operator norm, each cycle contributes at most $C(1+\av\cN)$, and
\eqref{eq:celllocal} gives \eqref{eq:cellmoment}.

\paragraph{Truncation.} Take a purification $\varphi_0$ of the reduced state of the cell and let $\varphi$ be the normalized projection of $\varphi_0$
onto $\cN\le\lfloor\lkp{32}\rfloor$. By \eqref{eq:cellmoment}, for all fixed $s,d$,
$\av{(1+\cN)^s\one_{\{\cN>\lkp{32}\}}}_{\varphi_0}=O_{\vartheta,s,d}(\lkp{-d})$. On the cell, $\norm h+\norm{P_CDP_C}\le C_\vartheta\kF Q$ and, by
orthogonality of the compressions and translation invariance,
$\norm{P_CX\overline{P_C}}_\HS^2\le C\kF Q\norm{h^{-1/2}X}_\HS^2/(m/\Theta)^3\le C_\vartheta\kF^3\lkp C$. A number-preserving lift has norm at most $n$
times the one-body norm on the $n$-boson sector, and a two-creation operator at most $\sqrt{(n+1)(n+2)}$ times the
Hilbert--Schmidt norm; hence
\begin{equation}\label{eq:cellquad}
 \norm{H^{\rm bos}_C\psi}\le C_\vartheta\kF^{3/2}\lkp C\norm{(\cN+2)\psi}.
\end{equation}
It follows that $\av{H^{\rm bos}_C}_\varphi-\av{H^{\rm bos}_C}_{\varphi_0}=O_{\vartheta,d}(\kF^{3/2}\lkp{-d})$ for every $d$, and the kinetic bound in
\eqref{eq:celllocal} persists for $\varphi$ up to a factor two. The ground state is even, so its reduction commutes with the boson
parity, and so does the truncation.

\subsection{Realizing the bosons by fermion pairs}
Identify the pair vector $e_p\otimes e_i$ in the cell with the exterior two-form $e_p\wedge e_i$, always in the order particle,
hole, with $e_p,e_i$ the packets of the two species. On bosonic polynomials in the collective creators define $S$ by
$S\vac=\vac$ and the substitution
\[
 \beta_j^*\longmapsto L(C_j)=\sum_{p,i}C_j(p,i)\,b_p^*c_i^* .
\]
Even exterior multiplications commute, so $S$ is well defined on unnormalized monomials, and $n$ bosons are mapped to $n$
particles and $n$ holes, so distinct boson numbers have orthogonal images. By the graded product rule, on every monomial
\begin{equation}\label{eq:cellsingle}
 b_pS\psi=\sum_{j,i}C_j(p,i)\,c_i^*S\beta_j\psi,\qquad c_iS\psi=-\sum_{j,p}C_j(p,i)\,b_p^*S\beta_j\psi .
\end{equation}

\begin{lemma}[Gram estimate]\label{lem:gram}
On the sum of the sectors with at most $\lkp{32}$ bosons, $\norm{S^*S-1}\le C\kF^{-1/2}\lkp{5120}$.
\end{lemma}
\begin{proof}
Let $\psi$ have $n\ge1$ bosons. Squaring the first identity of \eqref{eq:cellsingle}, summing over $p$, and using
$c_ic_{i'}^*=\delta_{ii'}-c_{i'}^*c_i$ and $\tr(C_j^*C_k)=\delta_{jk}$,
\[
 n\norm{S\psi}^2=\sum_j\norm{S\beta_j\psi}^2-\sum_{j,k}\Big\langle S\beta_j\psi,\ \sum_{i,i'}(C_j^*C_k)_{ii'}c_{i'}^*c_i\,S\beta_k\psi\Big\rangle .
\]
The one-body operator in the last term has norm at most $(n-1)\norm{C_j}_{\rm op}\norm{C_k}_{\rm op}\le(n-1)\kF^{-1/2}$ on $n-1$ holes, so
by Cauchy--Schwarz $|n\norm{S\psi}^2-\sum_j\norm{S\beta_j\psi}^2|\le x_n\sum_j\norm{S\beta_j\psi}^2$ with $x_n=(n-1)\#\{j\}\kF^{-1/2}$.
Since $\sum_j\norm{\beta_j\psi}^2=n\norm\psi^2$, induction on $n$ shows that $\norm{S\psi}^2/\norm\psi^2$ lies between $\prod_{r\le n}(1-x_r)$ and
$\prod_{r\le n}(1+x_r)$, and $\sum_{r\le\lkp{32}}x_r\le C\lkp{64}\lkp{5056}\kF^{-1/2}$.
\end{proof}

\paragraph{The cell states.} Extend $S$ by the identity on the auxiliary factor of the purification and let $B_C$ be the
partial trace of $S\varphi/\norm{S\varphi}$; it equals $S\varrho S^*/\tr(S\varrho S^*)$ for the truncated reduced density matrix $\varrho$ and
does not depend on the purification. We verify (i)--(v).
\begin{enumerate}[label=(\roman*)]
\item Translation by $L\Theta/m$ moves the labels of each $C_j$ exactly as it moves the collective modes, so it intertwines the two
substitutions, and the reduced states and cutoffs are translates.
\item $S$ maps boson parity to $(-1)^{\cN_+}$ on its range, where $\cN_+=\cN_-$.
\item Every occupied mode lies in a selected tile, hence has depth in $[\vartheta\kF^{1/2},Q+4\Delta]$, and the number cutoff is exact.
\item For a unit particle vector $g$, contracting the first identity of \eqref{eq:cellsingle} with $\overline{g}$ leaves for each $j$ a
single hole creator of norm at most $\norm{C_j}_{\rm op}$. Hence the squared norm of $b(g)S\varphi$ is at most
$\#\{j\}\kF^{-1/2}\sum_j\norm{S\beta_j\varphi}^2\le C\kF^{-1/2}\lkp{5088}$, and likewise for holes. With Lemma~\ref{lem:gram} this gives
(iv).
\item The fermionic kinetic operator with the rounded tile energies acts on the image of a monomial as the sum of the
$h$-energies of its collective modes, since both rounded energies are fixed within a group; so it intertwines $S$ with
$\mathrm d\Gamma(h)$, also for square roots. It dominates $T^+$, hence
$\tr(T^+B_C)\le\norm{S\,\mathrm d\Gamma(h)^{1/2}\varphi}^2/\norm{S\varphi}^2\le(1+C\kF^{-1/2}\lkp C)\av{\mathrm d\Gamma(h)}_\varphi\le C_\vartheta\kF^{3/2}\lkp{30}(1+\log\lk)$,
which is at most $\kF^{3/2}\lkp{31}$ for large $\kF$. The kinetic comparison costs at most $C_\vartheta\kF\lkp C$ per cell.
\end{enumerate}

\subsection{Interactions in a cell}\label{sec:interactions}
It remains to prove (vi). Only modes of tiles occurring in active pairs (\emph{selected} tiles) are occupied in $B_C$, so only
these contribute to normal-ordered monomials. The two modes hit by a particle and a hole annihilation may belong to different
pair factors; therefore we use \emph{all} particle--hole products of selected tiles and the momentum tensors
\[
 L^{-3}v(p-i)\one_{\{p-i=p'-i'\}},\qquad L^{-3}v(p-i)\one_{\{p+p'=i+i'\}}\one_{\mathfrak M^c},
\]
whose compressions to the cell in the packet basis (with conjugate input projection for the second) we denote by
$D_{\rm all}$ and $X_{\rm all}$. For $x=(p,i)$, $y=(p',i')$ the corresponding parts of $\mathbb W_{22,C}$ and of $L(W^<_C)$ are
\begin{equation}\label{eq:cellferm}
 \sum_{x,y}(D_{\rm all})_{xy}b_p^*c_i^*c_{i'}b_{p'},\qquad L(W^<_C)=\tfrac12\sum_{x,y}(X_{\rm all})_{xy}b_p^*c_i^*b_{p'}^*c_{i'}^*,
\end{equation}
using $b_p^*c_i^*b_{p'}^*c_{i'}^*=b_p^*b_{p'}^*c_{i'}^*c_i^*$. The mask of $\mathfrak M$ acts on whole tile products and commutes with the
packet projections; on pairs that are both active the transfer has centre length at most $Q$, so the mask is one, and the
restrictions of $D_{\rm all},X_{\rm all}$ to active pairs are $P_CDP_C$ and $P_CX\overline{P_C}$. For each transfer at most $CL^3\kF^2Q$
pairs of selected tiles occur and $|p-i|\ge2\vartheta\kF^{1/2}$, so by orthogonality and translation invariance of the cell compressions
\begin{equation}\label{eq:cellall}
 \norm{D_{\rm all}}_\HS+\norm{X_{\rm all}}_\HS\le C_\vartheta\kF^{3/2}\lkp C .
\end{equation}

\emph{Remaining number-preserving kernel.} The rest of $\mathbb W_{22,C}$ comes from $\frac1{2L^3}\sum_qv(q){:}D_q^*D_q{:}$. Each input pair and
transfer $q$ determine the output pair and conversely, with coefficient at most $v(q)/(2L^3)$, so absolute row and column sums
are at most $CL^{-3}\sum_{0<|q|\le4\kF}v(q)\le C\kF$. On $2n$ excitations the lift costs a factor $2n(2n-1)$: in total
$O(\kF\lkp{64})$ per cell.

\emph{A residual creation bound.} For a coefficient tensor of degree $s$ with Euclidean norm one, exterior multiplication by the
corresponding product of $s$ creators has norm at most $(2n+s)^{s/2}$ on $2n$ excitations, since
$\sum\norm{f_{i_s}\cdots f_{i_1}\chi}^2=\frac{(2n+s)!}{(2n)!}\norm\chi^2$ on $2n+s$ excitations.

\emph{One particle and one hole annihilation.} By \eqref{eq:cellsingle} the array $(c_ib_pS\varphi)_{(p,i)}$ equals $Z+\sum_{j,k}Y^{jk}$ with
\[
 Z_{pi}=\sum_jC_j(p,i)S\beta_j\varphi,\qquad Y^{jk}_{pi}=\sum_{p',i'}C_j(p,i')C_k(p',i)\,c_{i'}^*b_{p'}^*S\beta_k\beta_j\varphi .
\]
For fixed $j,k$ the coefficients of $D_{\rm all}Y^{jk}$ have squared sum at most
$\norm{D_{\rm all}}_\HS^2\norm{C_j}_{\rm op}^2\norm{C_k}_{\rm op}^2$, so $\norm{D_{\rm all}Y^{jk}}\le C_\vartheta\kF\lkp C$ by \eqref{eq:cellmode},
\eqref{eq:cellall}, the residual creation bound and Lemma~\ref{lem:gram}. Since there are only $\lkp C$ pairs $(j,k)$ and the full
array has norm $O(\lkp{32})$, the expectation of the first operator in \eqref{eq:cellferm} differs from $\av{Z,D_{\rm all}Z}$ by
$O_\vartheta(\kF\lkp C)$. In $\av{Z,D_{\rm all}Z}=\sum_{j,k}\av{C_j,D_{\rm all}C_k}\av{\beta_j\varphi,S^*S\beta_k\varphi}$ both pair vectors are active;
replacing $S^*S$ by one costs $\norm{D_{\rm all}}\norm{S^*S-1}\sum_j\norm{\beta_j\varphi}^2=O_\vartheta(\kF\lkp C)$, and the result is the
expectation of $\mathrm d\Gamma(P_CDP_C)$ in $\varphi$.

\emph{Four annihilations.} Apply $b_p,c_i,b_{p'},c_{i'}$, labelled $1,2,3,4$, to a product of the pair factors $L(C_j)$. The
graded product rule partitions the four annihilations by the factors they hit; a factor is hit at most twice, by opposite
species. The possible patterns are $12|34$, $14|23$, $12|3|4$, $14|2|3$, $1|23|4$, $1|2|34$ and $1|2|3|4$. In the last five
there are at least two single hits; each acts through some $C_j$ or its transpose on one index of $\overline{X_{\rm all}}$, with norm
at most $\kF^{-1/4}$, so the residual creators carry coefficients of Euclidean norm at most $\kF^{-1/2}\norm{X_{\rm all}}_\HS$ and these
patterns contribute $O_\vartheta(\kF\lkp C)$. The double-hit patterns yield
\[
 \tfrac12\sum_{x,y,j,k}\overline{(X_{\rm all})_{xy}}\big[C_j(p,i)C_k(p',i')-C_j(p,i')C_k(p',i)\big]S\beta_k\beta_j\varphi ,
\]
the minus sign coming from block $23$, which applies the hole annihilation first. In the first product both pairs are active,
and after replacing $S^*S$ by one (cost $O_\vartheta(\kF\lkp C)$) it gives exactly the bosonic two-annihilation expectation of
$P_CX\overline{P_C}$. For the crossed product regard $X_{\rm all}$ before compression as a matrix with row $(p,i')$ and column $(p',i)$: in
each row the transfer $q=p-i$ determines $i$ and $p'$, and conversely, so Schur's test gives the operator norm bound
$CL^{-3}\sum_{0<|q|\le4\kF}v(q)\le C\kF$, which survives the packet transforms and the compression since the legs are transformed by
isometries. Each crossed coefficient is thus at most $C\kF\norm{C_j}_\HS\norm{C_k}_\HS=C\kF$, and their sum costs
$O_\vartheta(\kF\lkp C)$. The creation term is the complex conjugate.

\emph{Summing up.} The absolute bosonic expectations are $O_\vartheta(\kF^{3/2}\lkp C)$ per cell by the bounds behind
\eqref{eq:cellquad}, so the normalization $\norm{S\varphi}^2=1+O(\kF^{-1/2}\lkp C)$ costs $O_\vartheta(\kF\lkp C)$. Including the kinetic
comparison and the truncation, for every $d$,
\[
 \tr\big[(T^++\mathbb W_{22,C}+L(W^<_C)+L(W^<_C)^*)B_C\big]\le\av{H^{\rm bos}_C}_{\varphi_0}+C_\vartheta\kF\lkp C+C_{\vartheta,d}\kF^{3/2}\lkp{-d}.
\]
Summing over the at most $CL^3\kF^{3/2}\lkp{-30}$ cells, using the localization error and dividing by $L^3$, the total exceeds $E_{\rm bos}/L^3$ by
at most
\[
 C_\vartheta\kF^3\frac{1+\log\lk}{\lkp{5/2}}+C_\vartheta\kF^{5/2}\lkp C+C_{\vartheta,d}\kF^3\lkp{30-d}=o_\vartheta(\kF^3),
\]
uniformly for large $L$. Lemma~\ref{lem:celllimit} now gives (vi), which completes the proof of Proposition~\ref{prop:H3}.
\hfill$\square$
\section{Upper bound III: the trial state}\label{sec:trial}

\subsection{Attaching four excitations}
Let $B_C$ be given by Proposition~\ref{prop:H3}. Let $P_0$ project onto the vacuum of the high modes of the cell. Identifying the
Fock space over $\Hil_C$ with the tensor product of the Fock spaces over high and remaining modes (all states involved are
even), we replace $B_C$ by
\[
 \Psi_C\ \hat=\ \frac{(1+L(A_C)P_0)B_C(1+L(A_C)P_0)^*}{\tr\big[(1+L(A_C)P_0)B_C(1+L(A_C)P_0)^*\big]} .
\]
For the estimates take any purification $B$ of $B_C$ (a normalized vector in the Fock space tensored with an auxiliary space on
which physical operators act trivially) and put $B_0=P_0B$, $B_1=B-B_0$, $Z=L(A_C)B_0=A_C\wedge B_0$; then $\Psi_C$ is the
partial trace of $(B+Z)/\norm{B+Z}$. Since $A_C$ and $P_0$ transform covariantly, the map commutes with the cell translations, and
since $A_C$ creates two particles and two holes, it preserves (ii) of Proposition~\ref{prop:H3}. Let $n_0=2\lkp{32}+4$, which
bounds the number of excitations in $B$ and in $Z$.

\begin{proposition}[Cell energy]\label{prop:attach}
Uniformly in $C$, for $\kF\ge C_{\vartheta,R}$ and $L\ge L_0$,
\begin{multline*}
 \av{T^++\mathbb W_{22,C}+L(W_C)+L(W_C)^*}_{\Psi_C}\\
 \le\tr\big[(T^++\mathbb W_{22,C}+L(W^<_C)+L(W^<_C)^*)B_C\big]-S_C+C_{\vartheta,R}\kF^{3/2}\lkp{-150}.
\end{multline*}
Moreover $\av{T^+}_{\Psi_C}\le C_{\vartheta,R}\kF^{3/2}\lkp{31}$, $\Psi_C$ has at most $n_0$ excitations and satisfies (i) and (ii) of
Proposition~\ref{prop:H3}, and $\norm{\gamma_\pm(\Psi_C)}\le C_{\vartheta,R}\lkp{-469}$.
\end{proposition}
\begin{proof}
\emph{Preliminary bounds.} High excitations have energy at least $c\kF\Pi$, so by Lemma~\ref{lem:mass}(a) and
Proposition~\ref{prop:H3}(v),
\[
 \norm{B_1}^2\le\frac{\av{T^+}_B}{c\kF\Pi}\le C\lkp{-469},\qquad \norm Z^2=\norm{A_C}^2\norm{B_0}^2\le C\lkp{-469},
\]
\[
 \av{T^+}_Z=S_C\norm{B_0}^2+\norm{A_C}^2\av{T^+}_{B_0},
\]
the last because $T^+$ is additive over high and remaining modes and $\av{A_C,D^+A_C}=S_C$. Here and below quadratic forms of
unnormalized vectors are used, and constants depend on $\vartheta,R$. For vectors $X,X'$ with at most $n_0$ excitations and any
four-form $Y$,
\begin{equation}\label{eq:wcs}
 \big|\av{X,L(Y)X'}\big|\le 2n_0^{3/2}\norm{(D^+)^{-1/2}Y}\,\av{T^+}_X^{1/2}\norm{X'},
\end{equation}
by Cauchy--Schwarz with weight $D^+$ in $\norm{L(Y)^*X}\le\sum|Y_{abij}|\norm{f_jf_if_bf_aX}$ and
$\sum(e^+_a+e^+_b+e^+_i+e^+_j)\norm{f_jf_if_bf_aX}^2\le4n_0^3\av{T^+}_X$ (fix the weighted leg and sum the other three with the number
operator). With Lemma~\ref{lem:mass}(a), the coefficient in \eqref{eq:wcs} is $O(\kF^{3/2}\lkp{80})$ for $X\in\{B,B_1,Z\}$ and
$Y\in\{W_C,W_C^>,W_C^<\}$. On sectors with at most $n_0$ excitations, $\norm{\mathbb W_{22,C}}\le C\kF^{3/2}n_0^2$: the direct
particle--hole kernel at transfer $k$ is $L^{-3}v(k)\one\one^T$ on the pairs with $p-i=k$, whose nonzero eigenvalue
$L^{-3}v(k)\#\{p-i=k\}\le C\kF^2/|k|$ is at most $C\kF^{3/2}/\vartheta$ because $|k|\ge\vartheta\kF^{1/2}$ on used tiles; every other two-body
kernel has absolute row and column sums at most $L^{-3}\sum_{0<|q|\le2(R+2)\kF}v(q)\le C_R\kF$; these bounds survive compression, and
the lift to $n_0$ excitations costs $n_0^2$.

\emph{Expansion.} Write $H_C=T^++\mathbb W_{22,C}+L(W_C)+L(W_C)^*$ and $H_C^<$ for the same with $W^<_C$. Since $L(W^>_C)B$ has at
least four high excitations, $\av{B,L(W_C^>)B}=\av{B_1,L(W_C^>)B_0}+\av{B_1,L(W_C^>)B_1}$. Expanding $\av{H_C}_{B+Z}-\av{H_C^<}_B$ and
bounding by \eqref{eq:wcs} and the norm of $\mathbb W_{22,C}$ every term that contains $B_1$ or $Z$ on the right (after taking adjoints
where needed) and is not listed below, the only terms that can exceed $C\kF^{3/2}\lkp{-150}$ are
\[
 2\mathrm{Re}\big(\av{B_1,L(W_C^>)B_0}+\av{Z,T^+B}+\av{Z,L(W_C)B_0}\big)+\av{T^+}_Z .
\]
Indeed the others are at most $C\kF^{3/2}\lkp{80}(\norm{B_1}+\norm Z)+C\kF^{3/2}n_0^2(2\norm Z+\norm Z^2)$.

\emph{Kinetic cancellation.} Since $T^+$ is additive and $D^+A_C=-W^>_C$, $T^+Z=-L(W^>_C)B_0+A_C\wedge T^+B_0$, and both vectors have
exactly four high excitations, so they are orthogonal to $B_0$. Hence
\[
 \av{Z,T^+B}=-\av{L(W_C^>)B_0,B_1}+\av{A_C\wedge T^+B_0,B_1}.
\]
The first term cancels the real part of $\av{B_1,L(W_C^>)B_0}$ exactly. This cancellation is essential: $\norm{B_1}$ is small, but the
kinetic energy of $B_1$ is not. For the second term split the square root of the kinetic energy of the remaining modes between
the two vectors; it commutes with multiplication by $A_C$, so the term is at most
$\norm{A_C}\av{T^+}_{B_0}^{1/2}\av{T^+}_{B_1}^{1/2}\le C\kF^{3/2}\lkp{-203}$.

\emph{The second-order gain.} Only the part of $W_C$ with all four legs high and in a product of $\mathfrak M$ produces vectors with
four high excitations in the span of such products, so $\av{Z,L(W_C)B_0}=\av{A_C,W^>_C}\norm{B_0}^2=-S_C\norm{B_0}^2$. Together with
$\av{T^+}_Z$ this leaves $-S_C\norm{B_0}^2+\norm{A_C}^2\av{T^+}_{B_0}=-S_C+O(\kF^{3/2}\lkp{-438})$.

\emph{Normalization.} $\norm{B+Z}^2=1+2\mathrm{Re}\av{B_1,Z}+\norm Z^2=1+O(\lkp{-469})$ and $|\av{H_C}_{B+Z}|\le C\kF^{3/2}\lkp{80}$, so
normalizing costs $O(\kF^{3/2}\lkp{-389})$. This proves the energy estimate.

\emph{Further properties.} The kinetic bound follows from the triangle inequality for $(T^+)^{1/2}$. For the one-body matrices,
$\gamma_{B+Z}\le2\gamma_B+2\gamma_Z$ (test an annihilator against both vectors). The high occupancy in $Z$ is exactly four, so $\gamma_Z$ has
no high-to-remaining blocks; its high block has trace at most $4\norm Z^2$ and its other block is at most $\norm{A_C}^2\gamma_{B_0}$.
With Proposition~\ref{prop:H3}(iv) and the normalization this gives $\norm{\gamma_\pm(\Psi_C)}\le C\lkp{-469}$.
\end{proof}

\subsection{The product state}
Let $\mathfrak G$ be the state corresponding, under the particle--hole transformation, to the product of the $\Psi_C$ over all cells,
with all other modes in the excitation vacuum. Since each factor is even and has charge zero, $\mathfrak G$ is an $N$-particle state.
Let $\gamma_\pm$ be its excitation one-body matrices (direct sums over cells), with the convention $\gamma_{pi}=\av{f_i^*f_p}$. On hole
labels the physical one-body matrix has entries $\av{c_ic_p^*}=\delta_{ip}-\av{c_p^*c_i}$, and the particle--hole blocks vanish by pair
parity, so the change of the physical one-body matrix is
\[
 \Gamma=\gamma_+-\overline{\gamma_-}=\sum_C\Gamma_C,
\]
with complex conjugation in the momentum basis; in particular $\rho_{\overline{\gamma_-}}(x)=\rho_{\gamma_-}(-x)$, where $\rho_G(x)=G(x,x)$. Each
$\tr\Gamma_C=0$ by charge balance. Let $n=\tr(\gamma_++\gamma_-)$ and let $t$ be the expectation of $\sum_ie_if_i^*f_i$. For self-adjoint $G$
of finite momentum support define
\begin{gather*}
 \cD(G)=\frac1{2L^3}\sum_{q\ne0}v(q)\big|\tr(Ge^{-iq\cdot x})\big|^2,\qquad
 \cX(G)=\frac1{2L^3}\sum_{q\ne0}v(q)\tr\big(Ge^{iq\cdot x}Ge^{-iq\cdot x}\big),\\
 \cW=\cD-\cX .
\end{gather*}

\begin{proposition}[Energy of the product state]\label{prop:product}
For $\kF\ge C_{\vartheta,R}$ and $L\ge L_0$,
\[
 \tr\big(H_{N,L}\mathfrak G\big)-E_{\FS}\le\sum_C\av{T^++\mathbb W_{22,C}+L(W_C)+L(W_C)^*}_{\Psi_C}+C_{\vartheta,R}L^3\kF^3\lkp{-400}.
\]
\end{proposition}
\begin{proof}
\emph{Counting.} By the bound on the number \eqref{eq:ncells} of cells and Proposition~\ref{prop:attach},
\[
 \frac n{L^3}\le C\kF^{3/2}\lkp2,\qquad \frac t{L^3}\le \frac1{L^3}\sum_C\av{T^+}_{\Psi_C}\le C\kF^3\lk,\qquad \norm{\gamma_\pm}\le C\lkp{-469}.
\]
\emph{Normal-ordered terms.} The kinetic excess is at most $\sum_C\av{T^+}_{\Psi_C}$. The exchange one-body term has multiplier
$|F_v(p)|\le C\kF$ on the occupied modes, so it contributes $O(\kF n)=O(L^3\kF^{5/2}\lkp2)$. The cubic terms change
the number of pairs by one and vanish in expectation by parity. A monomial of $L(W)$ with factors in more than one cell has
vanishing expectation, because each nonempty cell would need equal numbers of particle and hole creators and an even number of
particle creators; so $\av{L(W)}=\sum_C\av{L(W_C)}_{\Psi_C}$. A monomial of $\mathbb W_{22}$ with nonzero expectation lies in one
cell or splits $2+2$ between two cells, and in the latter case only the two-point functions $\av{b^*b}$ and $\av{c^*c}$ of each cell
survive (other pairs violate charge or parity); reordering the fields gives the same sign in every even product state with these
two-point functions.

To identify the two-cell part, consider for $0\le s\le1$ the gauge-invariant quasi-free state with physical one-body matrix
$\one_{\BF}+s\Gamma$ (it exists since the two diagonal blocks $s\gamma_+$ and $1-s\overline{\gamma_-}$ lie between $0$ and $1$). Its interaction
energy is the Hartree--Fock functional of $\one_{\BF}+s\Gamma$, and in excitation coordinates it has one-body matrices $s\gamma_\pm$ and no
anomalous part. In its normal-ordered expectation the coefficient of $s^2$ comes entirely from $\mathbb W_{22}$, so at $s=1$ the
expectation of $\mathbb W_{22}$ is $\cW(\Gamma)$; the same holds for a single cell with $\Gamma_C$. The auxiliary and the actual state agree
on all two-cell expectations above, hence
\[
 \av{\mathbb W_{22}}_{\mathfrak G}=\sum_C\av{\mathbb W_{22,C}}_{\Psi_C}+\cW(\Gamma)-\sum_C\cW(\Gamma_C).
\]
\emph{Exchange-type terms.} The Fourier shifts $e^{\pm iq\cdot x}$ are unitary and only $|q|\le2(R+2)\kF$ contribute, so
$|\cX(\Gamma)|\le C_R\kF\norm\Gamma_\HS^2\le C_R\kF n$. Similarly $|\tr(\Gamma_Ce^{-iq\cdot x})|\le\tr|\Gamma_C|$ gives
$\sum_C|\cW(\Gamma_C)|\le C_R\kF\sum_C(\tr|\Gamma_C|)^2\le C_R\kF n_0\,n=O(L^3\kF^{5/2}\lkp{34})$.

\emph{Direct term.} The state is invariant under the translations by $L\Theta/m$, so $\rho_\Gamma$ has period $L\Theta/m$ in each
coordinate and its nonzero Fourier modes satisfy $|q|\ge\Delta/\Theta$; there $v(q)\le4\pi(\Theta/\Delta)^2\le C\lkp{20}\kF^{-1}$, and by
Parseval $\cD(\Gamma)\le C\lkp{20}\kF^{-1}\sum_\pm\int\rho_{\gamma_\pm}^2$. For $\gamma=\gamma_\pm$ let $P_r$ project onto the modes with depth in
$[r,2r)$, for the $O_\vartheta(\lk)$ dyadic values $r\ge\vartheta\kF^{1/2}/2$. Then $\rho_r(x)=(P_r\gamma P_r)(x,x)\le C_R\kF^2r\norm\gamma$, and
$\sqrt{\rho_\gamma(x)}\le\sum_r\sqrt{\rho_r(x)}$ (decompose the evaluation vector into its shell components and apply $\gamma^{1/2}$). By
H\"older and $e_i\ge\kF d(i)$,
\[
 \int\rho_\gamma^2\le C\lkp3\sum_r\int\rho_r^2\le C\lkp3\kF^2\norm\gamma\sum_rr\,\tr(P_r\gamma)\le C\lkp3\kF\norm\gamma\,t .
\]
Thus $\cD(\Gamma)/L^3\le C\lkp{23}\norm\gamma\,t/L^3\le C\kF^3\lkp{-445}$. Collecting the bounds proves the proposition.
\end{proof}

\subsection{Proof of the upper bound}
\begin{theorem}[Upper bound]\label{thm:upper}
For fixed $\vartheta\in(0,1)$, $R\ge4$ and $\kF\ge C_{\vartheta,R}$,
\[
 \limsup_{L\to\infty}\frac{E_{N,L}-E_{\FS}}{L^3}\le e_{\ring}+e_{\sex}+C(\vartheta+R^{-3})\kF^3+o_{\vartheta,R}(\kF^3).
\]
\end{theorem}
\begin{proof}
By the variational principle, Propositions~\ref{prop:product} and \ref{prop:attach} and the bound on the number \eqref{eq:ncells}
of cells,
\[
 \frac{E_{N,L}-E_{\FS}}{L^3}\le\frac1{L^3}\sum_C\Big[\tr\big((T^++\mathbb W_{22,C}+L(W^<_C)+L(W^<_C)^*)B_C\big)-S_C\Big]+C\kF^3\lkp{-150}.
\]
Take the upper limit of the first part minus the lower limit of $L^{-3}\sum_CS_C$. By Proposition~\ref{prop:H3}(vi), the first is at most
$e_{\ring}[v\one_{|k|\le Q}]+C\vartheta\kF^3+o_{\vartheta,R}(\kF^3)$. By Proposition~\ref{prop:H4} and Lemma~\ref{lem:mass}(b), the second is at least
$-e_{\ring}[v\one_{|k|>Q}]-e_{\sex}-CR^{-3}\kF^3-o_{\vartheta,R}(\kF^3)$. The two ring terms add up to $e_{\ring}$.
\end{proof}

\section{Proof of the main theorem}\label{sec:conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:GMB} and Corollary~\ref{cor:units}]
By Lemma~\ref{lem:EFS}, $E_{\FS}/L^3\to e_{\FS}(\rho)$. Theorem~\ref{thm:lower} gives
$e(\rho)-e_{\FS}(\rho)-e_{\ring}-e_{\sex}\ge-C\kF^3/\lk$. By Theorem~\ref{thm:upper}, for fixed $\vartheta,R$,
\[
 \limsup_{\kF\to\infty}\kF^{-3}\big[e(\rho)-e_{\FS}(\rho)-e_{\ring}-e_{\sex}\big]\le C(\vartheta+R^{-3}),
\]
and letting $\vartheta\downarrow0$ and $R\to\infty$ the left side is at most zero; no uniformity in $\vartheta,R$ is needed. Since
$\rho=\kF^3/(6\pi^2)$, this is \eqref{eq:GMBfunctional}. Theorem~\ref{thm:functionals} gives
$e_{\ring}+e_{\sex}=\rho[-A_1\log\kF+B_{\ring}+B_{\sex}]+o(\rho)$, and \eqref{eq:eFS} gives the first two terms of \eqref{eq:GMB}.
Corollary~\ref{cor:units} follows by substituting $\kF=(6\pi^2\rho)^{1/3}$ and Remark~\ref{rem:hartree}.
\end{proof}

\begin{remark}[Scope]
(1) The lower bound has the explicit rate $O(\rho/\log\rho)$, coming from the loss $\st$ in the high-transfer square; all other
errors in the lower bound are smaller by powers of $\lk$. The upper bound has no rate, because the boundary layer $\vartheta$ and the
momentum cutoff $R$ are removed after $\kF\to\infty$.
(2) The argument is written for spinless fermions. Appendix~\ref{app:spin} states the result for $q$ spin states and lists the
changes in the proof.
(3) The particle numbers $N=\#\BF$ are filled shells. Since the thermodynamic limit exists and depends only on $\rho$, this is no
restriction for $e(\rho)$.
\end{remark}

\appendix
\section{Several spin states}\label{app:spin}
This appendix states the analogue of Theorem~\ref{thm:GMB} for fermions with $q$ spin states and lists the changes
in the proof. The changes were checked step by step, but the estimates are not written out again in full. All
constants may depend on $q$, which is fixed throughout.

\subsection{Model and result}
Fix an integer $q\ge1$. The one-particle space is $L^2(\Lambda_L)\otimes\C^q$, and $H_{N,L}$ is given by
\eqref{eq:H} on $\bigwedge^N(L^2(\Lambda_L)\otimes\C^q)$, acting as the identity on the spin coordinates. An orbital
is a pair $i=(p,s)$ of a momentum $p\in\Lambda^*$ and a spin $s\in\{1,\dots,q\}$. In $|i|$, in momentum conservation
and in the transfers only the momentum enters, while equality of orbitals, as in the CAR, requires equality of
both entries. The Fermi sea $\Phi$ occupies all orbitals $(p,s)$ with $p\in\BF$, so that
\[
 N=q\,\#\BF,\qquad \rho=\frac{q\kF^3}{6\pi^2},\qquad \kF=\Big(\frac{6\pi^2\rho}{q}\Big)^{1/3}.
\]
The ground-state energy $E_{N,L}$ is taken over the whole $N$-particle space, without any constraint on the
numbers of particles of each spin, and $e_q(\rho)=\lim_{L\to\infty}E_{N,L}/L^3$; the limit exists for every $q$
\cite{LiebNarnhofer1975}. With $\cL_k$, $\lambda_{k,p}$, $\QF$ and $f$ as in Definition~\ref{def:functionals}, put
\[
 e^{(q)}_{\ring}=\frac1\pi\int_{\R^3}\dm k\int_0^\infty f\big(q\QF(k,t)\big)\dd t,\qquad
 e^{(q)}_{\sex}=q\,e_{\sex},\qquad
 e^{(q)}_{\FS}(\rho)=\rho\Big(\frac35\kF^2-\frac{3\kF}{4\pi}\Big),
\]
where $e_{\sex}$ is given by \eqref{eq:exchange} with the present $\kF$.

\begin{theorem}[Gell-Mann--Brueckner formula with $q$ spin states]\label{thm:spin}
For fixed $q$, as $\rho\to\infty$,
\[
 e_q(\rho)=e^{(q)}_{\FS}(\rho)+e^{(q)}_{\ring}+e^{(q)}_{\sex}+o(\rho),
\]
and $e_q(\rho)-e^{(q)}_{\FS}(\rho)-e^{(q)}_{\ring}-e^{(q)}_{\sex}\ge-C_q\kF^3/\log\kF$ for $\kF\ge C_q$. Consequently
\[
 \frac{e_q(\rho)}{\rho}=\frac35\kF^2-\frac{3\kF}{4\pi}-qA_1\log\kF+q\big(B_{\ring}+A_1\log q\big)+B_{\sex}+o(1),
\]
with $A_1$, $B_{\ring}$ and $B_{\sex}$ the constants of Theorem~\ref{thm:functionals}.
\end{theorem}

For $q=1$ this is Theorem~\ref{thm:GMB}. For $q=2$ the coefficient of $-\log\kF$ is $2A_1=0.0155453454$ and the
constant is $2(B_{\ring}+A_1\log2)+B_{\sex}=-0.0361911459+0.0120895795=-0.0241015664$. In terms of the density,
\[
 \frac{e_q(\rho)-e^{(q)}_{\FS}(\rho)}{\rho}=-\frac{qA_1}3\log\rho+q\big(B_{\ring}+A_1\log q\big)+B_{\sex}
 -\frac{qA_1}{3}\log\frac{6\pi^2}q+o(1).
\]

\begin{corollary}[Hartree units]\label{cor:spinunits}
In Hartree units (Remark~\ref{rem:hartree}) the correlation energy per particle is
$\lambda_q\log r_s+\eps_q+o(1)$ with
\[
 \lambda_q=\frac{q(1-\log2)}{2\pi^2},\qquad
 \eps_q=2q\Big[B_{\ring}+A_1\log q-A_1\log\Big(\frac{9\pi}{16q}\Big)^{1/3}\Big]+2B_{\sex}.
\]
For $q=1$ and $q=2$:
\begin{center}
\begin{tabular}{llll}
\toprule
 & $\lambda_q$ & ring part of $\eps_q$ & $\eps_q$\\
\midrule
$q=1$ (fully polarized) & $0.0155453454$ & $-0.0499166873$ & $-0.0257375283$\\
$q=2$ (unpolarized) & $0.0310906909$ & $-0.0710994749$ & $-0.0469203160$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
With $y=x/2$ as in Remark~\ref{rem:hartree}, $r_s=\frac12(3/(4\pi\rho))^{1/3}$ and $\rho=q\kF^3/(6\pi^2)$ give
$\log\kF=-\log r_s+\log(9\pi/(16q))^{1/3}$; the correlation energy per particle in Hartree is
$2(e_q-e^{(q)}_{\FS})/\rho$. Insert Theorem~\ref{thm:spin}.
\end{proof}

For $q=2$, $\lambda_2=(1-\log2)/\pi^2$ is the coefficient of Gell-Mann and Brueckner
\cite{GellMannBrueckner1957}, and the ring part $-0.0710995$ and the coefficients $\lambda_1,\lambda_2$ agree with
\cite[Table~I]{LoosGill2011} for the paramagnetic and the ferromagnetic gas. The second-order exchange part
$2B_{\sex}=0.0241791589$ does not depend on $q$.

\subsection{The two spin computations}\label{sec:spinsums}
The spin enters the proof only through two computations, which explain the different powers of $q$ in
Theorem~\ref{thm:spin}.

\emph{(a) The charge response.} At a transfer $k$ the pair space is $\ell^2(\cL_k)\otimes\C^q$, and the endpoint
conditions do not depend on spin. A density fluctuation conserves spin and has the same matrix element for all
spins, so in the spin indices the interaction is the matrix $\mathbf 1\mathbf 1^T$. Its eigenvalues are $q$, on
$w=q^{-1/2}(1,\dots,1)^T$, and $0$, with multiplicity $q-1$. Only the total density (the charge mode) couples, with
strength $q$, and the $q-1$ spin-density modes are free at quadratic order. The rank-one formula of
Lemma~\ref{lem:tracef} then contains $q\QF$ in place of $\QF$, which gives $e^{(q)}_{\ring}$. The screening
momentum becomes $k_s=(q\kF/\pi)^{1/2}$.

\emph{(b) The exchange spin sum.} For particles $a,b$ and holes $i,j$ with $a+b=i+j$ the antisymmetrized matrix
element is $L^{-3}[\delta_{s_as_i}\delta_{s_bs_j}v(a-i)-\delta_{s_as_j}\delta_{s_bs_i}v(a-j)]$. Each squared spin
mask sums to $q^2$ and their product to $q$, because it forces all four spins to agree. Hence the sum over spins
of the squared matrix element is
\[
 q^2\big[v(a-i)^2+v(a-j)^2\big]-2q\,v(a-i)v(a-j)=q\big|v(a-i)-v(a-j)\big|^2+q(q-1)\big[v(a-i)^2+v(a-j)^2\big].
\]
The direct term carries $q^2$ and the exchange term $q$; per particle the second-order exchange energy is
therefore independent of $q$. The identity holds also at coincident momenta: two holes with the same momentum and
different spins are allowed, and then $a-i=a-j$. For this reason the spin sum cannot be replaced by $q^2$ times the
spinless antisymmetrized square.

\subsection{The functionals}
\emph{Fermi sea.} The direct term of $\av{\Phi,H_{N,L}\Phi}$ vanishes because $v(0)=0$, and the exchange term
involves only orbitals of equal spin. Hence $E_{\FS}$ is $q$ times its spinless value at the same $\kF$, and
Lemma~\ref{lem:EFS} gives $e^{(q)}_{\FS}$.

\emph{Ring constant.} By \eqref{eq:ringdim}, the spinless functional is $e_{\ring}=\rho_1G(\kappa)$ with
$\rho_1=\kF^3/(6\pi^2)$, $\kappa=1/(4\pi\kF)$ and
$G(\kappa)=3\pi^{-3}\kappa^{-2}\int_0^\infty\!\int_0^\infty x^3f(\kappa D(x,u)/x^2)\dd x\dd u$. Replacing $\QF$ by
$q\QF$ replaces $\kappa$ by $q\kappa$ inside $f$ only, so $e^{(q)}_{\ring}=\rho_1q^2G(q\kappa)$ and, since
$\rho=q\rho_1$, $e^{(q)}_{\ring}/\rho=qG(q\kappa)$. Lemma~\ref{lem:ringlog} gives
$G(\kappa)=A_1\log\kappa+B_{\ring}+A_1\log(4\pi)+o(1)$, hence
\[
 \frac{e^{(q)}_{\ring}}\rho=-qA_1\log\kF+q\big(B_{\ring}+A_1\log q\big)+o(1).
\]

\emph{Exchange constant.} $e^{(q)}_{\sex}/\rho=q\,e_{\sex}/(q\rho_1)=B_{\sex}$ by Theorem~\ref{thm:functionals}.

\emph{Splitting identity.} Theorem~\ref{thm:split} holds with $e^{(q)}_{\ring}$, $e^{(q)}_{\sex}$ and with the
second-order term summed over spins as in (b), with a constant depending on $q$. Step~1 of its proof uses
$q\QF$, Step~2 the identity in (b), and Step~3 acquires a factor $q$.

\subsection{Changes in the lower bound}
\emph{Excitations and charge.} The particle--hole transformation is made orbitalwise, and $e_i$, $t_i$, $d(i)$
depend only on the momentum of $i$. On the $N$-particle space only the total excitation charge
$\sum_s(\cN^s_+-\cN^s_-)$ vanishes; the charges of the individual spins need not. The spinless proof uses charge
balance in Lemma~\ref{lem:basic}(a),(b), in the one-body terms of Proposition~\ref{prop:apriori} and through
$D_0=\cN_+-\cN_-$. In each case the quantity is a sum over spins with a spin-independent coefficient
($\kF^2$, $F^\infty_w(\kF)$ or $w(0)$), because all spins share the Fermi momentum $\kF$. Only the total charge
enters, so the lower bound holds on the whole $N$-particle space, for every distribution of the particles among
the spins.

\emph{Field estimates and the high square.} Sums over orbitals include the spin, so the constants in
Lemmas~\ref{lem:count} and \ref{lem:fields} acquire factors of $q$. The four-form of Lemma~\ref{lem:fourform}
carries the spin masks of (b), and the exchange one-body term uses the Fock potential of equal spins.
Lemma~\ref{lem:exterior} holds in any one-particle space. In the contraction estimate,
Proposition~\ref{prop:contraction}, each contraction identifies orbitals including their spins, so every free spin
index costs at most a factor $q$. The vacuum term $C_0$ is evaluated with the spin sum (b): Lemma~\ref{lem:C0} holds
with $e^{(q)}_{\ring}[v\one_{|k|>Q}]+e^{(q)}_{\sex}$. The a priori bounds of Proposition~\ref{prop:apriori} control
the total density only, and no bound on the density of an individual spin is used anywhere.

\emph{Low square.} At transfer $k$ the active pairs are $(p,s)$ with $p\in\cA_k$ and $b_{k,(p,s)}=a^*_{(p-k,s)}a_{(p,s)}$.
The commutator $[b_{k,(p,s)},b^*_{k,(r,s')}]=\delta_{pr}\delta_{ss'}(1-f^*_{(p,s)}f_{(p,s)}-f^*_{(p-k,s)}f_{(p-k,s)})$
vanishes at coincident momenta with distinct spins. The kinetic matrix is $h\otimes\one$, and by (a) the coupling
acts as $q\alpha_k$ times the matrix of ones on $\ell^2(\cA_k)\otimes w$ and vanishes on the orthogonal complement.
There $X_k=0$, and $\eta_k$ lies in the $w$-direction. Lemmas~\ref{lem:square} and \ref{lem:tracef} therefore apply
with $\alpha_k$ replaced by $q\alpha_k$, and Proposition~\ref{prop:trace} gives
$e^{(q)}_{\ring}[v\one_{|k|\le Q}]$. This decomposition concerns the index space of the pairs and imposes no condition
on the spin of the many-body state.

\emph{Fermionic corrections.} In Proposition~\ref{prop:bos} the spin sum is kept on the total density, which is the
quantity controlled by the a priori bounds, and the external spin indices are fixed before Parseval is applied to
the restricted shifts. In Proposition~\ref{prop:mix} the two output labels of a contracted four-form may carry
different spins; both spin matchings are kept until the orbital deltas have been used, and in the final one-body
term the two remaining spins agree. Energy bins and Parseval in the transfer variable do not involve spin, and the
bounds of both propositions hold with constants depending on $q$.

\subsection{Changes in the upper bound}
\emph{Cells.} Tiles and packets act on momenta, so the cell spaces become $\Hil_C\otimes\C^q$, and the translations
of Section~\ref{sec:cellsdef} act trivially on spin.

\emph{High four-form (Proposition~\ref{prop:H4} and Lemma~\ref{lem:mass}).} With the spin masks of (b) the
four-form is antisymmetric in each pair of slots, and its norm in the packet basis must include equal momenta with
different spins, in particular two holes in the same tile with the same packet label and different spins. Such
terms do not occur for $q=1$. The packet concentration lemma, Lemma~\ref{lem:packet}, is applied separately to each
of the two spin matchings, and the retained energy is computed with the exact spin sum (b). The loss bound of
Proposition~\ref{prop:H4} holds with a constant depending on $q$.

\emph{Low-transfer cell states (Proposition~\ref{prop:H3}).} By (a) the bosonic auxiliary Hamiltonian couples only
the $w$-direction, with coupling $q\alpha_k$. Its ground state is the Gaussian of the spinless construction with this
coupling in the charge mode and the vacuum in the $q-1$ spin-density modes. The normalized collective pair modes
are $q^{-1/2}\sum_sC^{(s)}_j$, where $C^{(s)}_j$ is the corresponding mode built from pairs of spin $s$; their operator
norms are bounded by $C_q\kF^{-1/4}$. Every pair conserves the number of particles of each spin, so $B_C$ is supported on
the kernel of each spin's excitation charge; this is needed again when the high transfers are attached. Pair modes
of different spins commute, and exchange contractions occur only within one spin, so Lemma~\ref{lem:gram} and the
moment bounds hold with constants depending on $q$.

\emph{Attachment and product (Propositions~\ref{prop:attach} and \ref{prop:product}).} The high four-form is
attached cell by cell as before, with the exact kinetic cancellation. The one-body density matrices of the product
state are block diagonal in spin. The energy of the product state contains direct Coulomb terms between different
spins, which have to be kept, while exchange terms between cells occur only for equal spins. Translation covariance
and the removal of the cutoffs $\vartheta$ and $R$ are unchanged.

\subsection{Spin populations}
\begin{remark}\label{rem:sectors}
For each $N,L$ the ground-state energy over the whole $N$-particle space is attained by a state whose spin
populations differ by at most one; hence Theorem~\ref{thm:spin} holds also when the populations are fixed in such a
balanced way. Indeed, $H_{N,L}$ has compact resolvent and commutes with the spin numbers $N_s$ and with
$S_{ab}=\sum_pa^*_{(p,a)}a_{(p,b)}$, $a\ne b$. By the CAR, $S_{ab}^*=S_{ba}$ and $[S_{ba},S_{ab}]=N_b-N_a$, so for a
ground state $\Psi$ in a joint eigenspace of the $N_s$,
\[
 \norm{S_{ab}\Psi}^2-\norm{S_{ba}\Psi}^2=(N_b-N_a)\norm\Psi^2 .
\]
If $N_b-N_a\ge2$, then $S_{ab}\Psi$ is a nonzero ground state in which one particle has moved from spin $b$ to spin
$a$, and the sum of the squared populations decreases. Iterating gives the claim. The theorem does not cover a
prescribed macroscopic polarization, for which the Fermi momenta of the spins differ.
\end{remark}

\printbibliography[heading=bibintoc,title={References}]
\end{document}